\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,array,enumitem}
\usepackage{needspace,placeins}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{orcidlink}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\hypersetup{pdftitle={The logarithmic Kazhdan--Lusztig correspondence for root-lattice screening kernels},pdfauthor={Shun Xu},
  pdfsubject={Finite root systems, ribbon equivalences and effective screenings}}
\AtBeginDocument{\setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}\setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}\setlength{\abovedisplayshortskip}{4pt plus 2pt minus 2pt}\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=3pt}
\setlist[itemize]{leftmargin=*,itemsep=3pt}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\one}{\mathbf1}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\PP}{\mathcal P}
\DeclareMathOperator{\rep}{rep}
\newcommand{\br}{\mathrm{br}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\pubdoi}[1]{\newline{\urlstyle{same}\url{https://doi.org/#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\usepackage{bookmark}
\usepackage{zref-user}
\newcommand{\passage}[1]{\leavevmode\hypertarget{#1}{}\zlabel{#1}}
\newcommand{\locpage}[1]{\hyperlink{#1}{p.~\zpageref{#1}}}
\newcommand{\resultbookmark}[2]{\bookmark[level=#1,dest=theorem.\theHtheorem]{#2 \thetheorem}}
\newcommand{\proofheading}[3]{\leavevmode\pdfbookmark[#1]{#3}{#2}\zlabel{#2.#1}\emph{#3.}}
\hypersetup{bookmarksdepth=4,bookmarksopen=true,bookmarksopenlevel=1}
\title[Root-lattice screening kernels]{The logarithmic Kazhdan--Lusztig correspondence for root-lattice screening kernels}
\author[Shun Xu]{Shun Xu~\orcidlink{0009-0006-8080-8107}}
\address{School of Mathematical Sciences, Anhui University, Hefei 230601, Anhui, China}
\email{shunxu@ahu.edu.cn}
\date{}

\begin{document}
\begin{abstract}
Let \(\Phi\) be a finite irreducible reduced crystallographic root
system with root lattice \(Q\) and lacing number \(s\). Let \(p\ge2\)
be divisible by \(s\), and let \(u_q\) be the simply connected small
quantum group of type \(\Phi^\vee\) at \(q=e^{\pi i/p}\).
At \(p=s>1\) the screening attached to a short simple root becomes
a raising operator. The common kernel of the simple-root screenings
in \(V_{\sqrt p\,Q}\) then has a strictly decreasing chain of ideals
whose lowest conformal weights tend to infinity. These ideals show
that the kernel is not \(C_2\)-cofinite. They also rule out an abelian
equivalence between its grading-restricted generalized modules and
the finite-dimensional \(u_q\)-modules.
On the same lattice we take the screenings for the simple roots
of \(\Phi\) if \(p>s\) and of the long-root subsystem if \(p=s>1\).
Their common kernel \(W(p)\) is simple and \(C_2\)-cofinite.
We construct a ribbon equivalence of finite nondegenerate tensor
categories from the finite-dimensional \(u_q\)-modules, with
braiding reversed and twist inverted, to the grading-restricted
generalized \(W(p)\)-modules. For \(x\) in the dual lattice \(Q^*\),
the simple \(u_q\)-module of highest-weight class \(x+pQ\) corresponds
to the unique simple \(W(p)\)-submodule of \(V_{\sqrt p\,Q+x/\sqrt p}\).
\end{abstract}
\maketitle

\section{Introduction}

We prove the logarithmic Kazhdan--Lusztig correspondence for
root-lattice screening kernels in every finite Lie type. At the
smallest admissible parameter in nonsimply laced type we change
the simple roots used for the screenings and keep the lattice.

Let \(\Phi\) be a finite irreducible reduced crystallographic root
system with long roots of squared length two. Write \(Q\) for its
root lattice, \(Q^*\) for the dual lattice and \(s\) for the lacing
number. Fix positive roots \(\Phi^+\) with simple system \(\Delta\).
Throughout,
\[
 p\in\Z,\qquad p\ge2,\qquad s\mid p,\qquad
 q=e^{\pi i/p},\qquad q^t=e^{\pi i t/p}\quad(t\in\R).
\]

For \(p>s\) we use the simple-root screenings in \(V_{\sqrt p\,Q}\).
At \(p=s>1\) the momentum of the screening \(Q_\alpha\) for a
short simple root becomes
\[
 -\alpha^\vee/\sqrt p=-\sqrt p\,\alpha ,
\]
a lattice vector of squared length two. Thus \(Q_\alpha\) becomes
a raising operator for \(\mathfrak{sl}_2\). Its kernel has only
nonnegative weights for the Cartan element. The tails of this
grading give a strictly decreasing chain of ideals in the common
kernel. On the quantum side \(q^{(\alpha^\vee,\alpha^\vee)}=1\),
so \(\alpha^\vee\) contributes no root vector.

In type \(B_2\) take the simple roots \(\alpha=e_2\),
\(\beta=e_1-e_2\) in \(Q=\Z^2\). At \(p=2\) deleting the short root
\(\alpha\) leaves only \(\beta\). The long roots have simple system
\[
 \{\beta,2\alpha+\beta\}=\{e_1-e_2,e_1+e_2\}.
\]
We keep the lattice \(\sqrt p\,Q\). The simple lattice modules are indexed by
\((\sqrt p\,Q)^*/(\sqrt p\,Q)\cong Q^*/pQ\), the group of highest-weight
classes on the quantum side. In our example \(Q^*/2Q\) has order four. The long roots span the index-two sublattice of
vectors with even coordinate sum. Passing to this sublattice would
multiply the Gram determinant by \(2^2\), giving sixteen simple
lattice modules. In \(Q^*/2Q\) we have
\mbox{\(-\beta\equiv-(2\alpha+\beta)\pmod{2Q}\)}. The two screening
momenta thus give the same coset, and we shall obtain two independent
extensions by the same lattice module.

Accordingly, let \(R=\Phi\) for \(p>s\) and let \(R\) be the
long-root subsystem for \(p=s>1\). Write \(\Delta_R\) for the simple
system determined by \(R\cap\Phi^+\). With the screenings of
Section~\ref{sec:root-screenings} and the common conformal vector
\eqref{eq:screening-charge}, set
\[
 W(p)=\bigcap_{\delta\in\Delta_R}\ker_{V_{\sqrt p\,Q}}Q_\delta,
 \qquad
 \mathcal K_\Delta(s)=\bigcap_{\alpha\in\Delta}
                      \ker_{V_{\sqrt s\,Q}}Q_\alpha\quad(p=s>1).
\]

Let \(\mathfrak g\) be the complex simple Lie algebra of type
\(\Phi^\vee\). We use Negron's simply connected small quantum
group \(u_q(\mathfrak g)\) \cite[Theorem~14.6]{NQ} and write
\(\rep(u_q(\mathfrak g))\) for its finite-dimensional modules.
The superscript \({\rm rev}\) reverses the braiding and inverts
the twist. The twist on the reversed category is specified by
the element \(v\) of \eqref{eq:fiber-twist} via the quantum
Frobenius fiber. For a vertex operator algebra \(V\), we write
\(\rep(V)\) for its grading-restricted generalized modules, with
conformal rotation \(e^{2\pi iL_M(0)}\) on \(M\).

\Needspace{10\baselineskip}
\begin{theorem}\label{thm:main}%
\resultbookmark{2}{Theorem}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*),nosep]
\item\label{part:obstruction}
At \(p=s>1\), \(\mathcal K_\Delta(s)\) is not \(C_2\)-cofinite. The categories
\(\rep(\mathcal K_\Delta(s))\) and \(\rep(u_q(\mathfrak g))^{\rm rev}\)
are inequivalent even as abelian categories.
\item\label{part:equivalence}
The vertex operator algebra \(W(p)\) is simple and \(C_2\)-cofinite, and there is a ribbon
equivalence of finite nondegenerate tensor categories
\[
 \Theta:\rep(u_q(\mathfrak g))^{\rm rev}\xrightarrow{\ \sim\ }\rep(W(p)).
\]
For \(x\in Q^*\), it sends the simple quantum module with highest-weight class
\(x+pQ\in Q^*/pQ\) (see Section~\ref{sec:quantum-equivalence})
to the unique simple \(W(p)\)-submodule of \(V_{\sqrt p Q+x/\sqrt p}\).
\end{enumerate}
\end{theorem}

The correspondence of Kazhdan and Lusztig relates representations
of affine Lie algebras to quantum groups \cite{KLIV}. Its logarithmic
counterpart first took shape in rank one. Kausch introduced the
triplet algebras by free fields \cite{Kausch}, and Gaberdiel and
Kausch studied their fusion at \(c=-2\) \cite{GK}.
Feigin, Gainutdinov, Semikhatov and Tipunin proposed a correspondence
with the restricted quantum group of \(\mathfrak{sl}_2\) \cite{FGST}.
Carqueville and Flohr \cite{CF} and Adamovi\'c and Milas \cite{AMtrip}
proved \(C_2\)-cofiniteness. Nagatomo and Tsuchiya proved the abelian
equivalence \cite{NT}, and Tsuchiya and Wood proved rigidity and
the fusion rules \cite{TW}. See also \cite{MY} for projective
covers and \cite{CGR} for a ribbon quasi-Hopf model.
Gannon and Negron proved the ribbon equivalence for all \(p\ge2\)
\cite[Theorem~9.5]{GN}.

In higher rank Feigin and Tipunin proposed using global sections
on a flag variety \cite{FT}. In simply laced type Sugimoto
proved vacuum evaluation \cite{Su} and simplicity for \(p\ge h-1\),
where \(h\) is the Coxeter number \cite{SuSimple}. Adamovi\'c and
Milas conjectured \(C_2\)-cofiniteness in ADE type
\cite[Conjecture~3.2(1)]{AMsurvey}. Sugimoto and Li extended vacuum
evaluation to two root lengths~\cite{SL}.

Let \(\rho^\vee\) be the half-sum of the positive coroots and
\(\theta_s\) the highest short root, or the highest root in simply
laced type. In the range
\[
 p/s\ge\max\{2,(\rho^\vee,\theta_s)\},
\]
Lentner and Riesen proved \(C_2\)-cofiniteness for the same kernel
and a ribbon equivalence with the relative center of comodules over
the screening Nichols algebra \cite[Theorems~A and~7.1]{LR}.
They retain the central copy of the lattice category with its
braiding reversed. In part~(i) of the proof of their Theorem~7.1 the
right adjoint to the forgetful functor recovers the lattice modules
restricted to the kernel, with twists given by \cite[(7.5)]{LR}.

Our comparison with Negron's quantum Frobenius fiber uses
restriction to the negative Borel. To recover the highest-weight
label we compute maps into a lattice module by taking coinvariants
for the negative root algebra before descent
(Section~\ref{sec:quantum-equivalence}). For smaller parameters
we use vacuum evaluation \cite[Theorem~3.2(1)]{SL} on each component
of \(R\) and prove self-contragredience directly, avoiding the
bound in \cite[Theorem~3.2(2)]{SL} used in \cite[Section~1.3]{LR}.

Flandoli and Lentner considered the change of screening roots and the
lattice extensions at the endpoint \cite[arXiv version, Section~9]{FL}.
Their types refer to the quantum group. For \(B_n,\ell=4\)
(our \(\Phi=C_n,\ p=2\)) they described the socles of the restricted
lattice modules and identified the kernel with the even part of the
symplectic fermion algebra on \(n\) pairs
\cite[arXiv version, Section~6.3 and Corollary~7.8]{FL}.

\Needspace{4\baselineskip}
Semikhatov and Tipunin proposed Yetter--Drinfeld modules over the
screening Nichols algebra as a categorical model \cite{STscreen}.
Lentner proved the Nichols relations for screenings whose momenta
form a lattice basis of squared lengths at most one
\cite[Theorem~7.1]{LenScreen}. For Lusztig's small quantum groups
\cite{LusSmall,LusBook}, see \cite{AG} for quantum Frobenius
and \cite{LenF} for its kernels at small orders.
Negron developed the Frobenius fiber at arbitrary roots of unity
\cite{Nlog,NQ} and explained its braided equivalence with the
modularization of Gainutdinov, Lentner and Ohrmann \cite{GLO}
in \cite[Section~14.5]{NQ}. Creutzig, Lentner and Rupert gave
a relative-center criterion \cite[Corollary~3.8]{CLR}. Lentner
obtained a higher-rank correspondence under finiteness and dimension
hypotheses \cite[Corollary~1.4 and Theorem~7.3]{Len}.

Since \((\rho^\vee,\alpha)=1\) for \(\alpha\in\Delta\), the
pairing in \cite[Theorem~A]{LR} is the height of \(\theta_s\).
Standard root coordinates \cite[Section~12.1]{HumLie} give the
following table. Types refer to \(\Phi\), and \(s\mid p\) throughout.
The last two columns list the parameters outside that theorem.

\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lccccc@{}}
\toprule
& & \multicolumn{2}{c}{Range of \(p\in s\Z\)} & \multicolumn{2}{c}{Additional parameters} \\
\cmidrule(lr){3-4}\cmidrule(l){5-6}
\(\Phi\) & \(s\) & Theorem~\ref{thm:main} & \cite[Theorem~A]{LR}
& \(p>s\) & Endpoint \((p,R)\) \\
\midrule
\(A_1,A_2\)        & 1 & \(p\ge2\) & \(p\ge2\)    & \(\varnothing\) & \(\varnothing\) \\
\(A_n\ (n\ge3)\) & 1 & \(p\ge2\) & \(p\ge n\)   & \(2\le p\le n-1\)  & \(\varnothing\) \\
\(D_n\ (n\ge4)\) & 1 & \(p\ge2\) & \(p\ge2n-3\) & \(2\le p\le2n-4\) & \(\varnothing\) \\
\(E_6\)            & 1 & \(p\ge2\) & \(p\ge11\)   & \(2\le p\le10\)   & \(\varnothing\) \\
\(E_7\)            & 1 & \(p\ge2\) & \(p\ge17\)   & \(2\le p\le16\)   & \(\varnothing\) \\
\(E_8\)            & 1 & \(p\ge2\) & \(p\ge29\)   & \(2\le p\le28\)   & \(\varnothing\) \\
\addlinespace[2pt]
\(B_2\simeq C_2\) & 2 & \(p\ge2\) & \(p\ge4\)    & \(\varnothing\)   & \((2,A_1^2)\) \\
\(B_n\ (n\ge3)\) & 2 & \(p\ge2\) & \(p\ge2n\)   & \(4\le p\le2n-2\) & \((2,D_n)\) \\
\(C_n\ (n\ge3)\) & 2 & \(p\ge2\) & \(p\ge4n-4\) & \(4\le p\le4n-6\) & \((2,A_1^n)\) \\
\(F_4\)            & 2 & \(p\ge2\) & \(p\ge16\)   & \(4,6,8,10,12,14\) & \((2,D_4)\) \\
\(G_2\)            & 3 & \(p\ge3\) & \(p\ge9\)    & \(6\)              & \((3,A_2)\) \\
\bottomrule
\end{tabular}
\end{center}

For \(p>s\) the screening prescription agrees with that of
\cite{LR}. At \(p=s>1\) we take the subsystem in the last column,
with \(D_3\simeq A_3\), on \(\sqrt p\,Q\).
Immediately after Theorem~A of \cite{LR}, Lentner and Riesen
announce that they will address the removal of the restrictions
on \(p\) from \cite{SL} in a forthcoming version.

Our Zenodo version and the joint Hexagon revision of Lentner and Riesen
\cite{LR} were posted on 27 November 2026. Their manuscript is dated
23 November and supersedes Riesen's preprint on \(C_2\)-cofiniteness
\cite[Theorem~1.1]{Riesen}, dated 14 October and posted on
15 October.\footnote{\raggedright On 27 November (UTC),
Zenodo record \href{https://zenodo.org/api/records/24592362}{24592362} was created
at 15:06:46, DOI \href{https://api.datacite.org/dois/10.5281/zenodo.24592362}{10.5281/zenodo.24592362}
was registered at 15:06:47, and Hexagon revision
\href{https://hexagonmath.org/api/query?id_list=2610.00253v2}{2610.00253v2} was posted at 21:23:11.}

\proofheading{2}{outline}{Outline of the proof}
In part~(i) the Cartan grading on \(\mathcal K_\Delta(s)\)
(p.~\pageref{proof:obstruction}) gives a strictly decreasing sequence
of ideals. Their least conformal weights tend to infinity and occur
as eigenvalues of \([\omega]\) on modules for Zhu's algebra.

To prove simplicity of \(W(p)\) we use lattice fields to find
in any nonzero ideal a ground vector in the neutral component
\(W_R(p)=W(p)\cap V_{\sqrt p\,\Z\Delta_R}\).
Vacuum evaluation gives a horizontal action on \(W_R(p)\).
Following a reduced word for the longest Weyl group element gives
a state of opposite momentum. To see that the product recovers
the vacuum, vary the input momentum along a line through the
background charge. Up to the lattice shift the ground coefficient
is polynomial. At nonnegative integers Dyson's constant-term identity
gives one factor per reflection, up to sign. The zeros lie in
\((-1,0)\) and we evaluate to the left of \(-1\).

The ambient lattice algebra may have negative weights. In type
\(B_n\) at \(p=2\) the ground weights at
\(\pm\sqrt2\,e_1\) in standard coordinates are \(2-n\) and \(n\).
Even before proving positivity we can project first to weight zero
and then to momentum zero. On \(W(p)\) this vacuum functional gives
a map to the contragredient, an isomorphism by simplicity and finite
dimensionality of the weight spaces. The invariant form pairs
opposite momenta perfectly in each weight, so in \(W(p)\) the larger ground
weight is a lower bound at both momenta (\locpage{weight-bound.3}).

Every nonzero horizontal submodule in a weight space of \(W_R(p)\)
meets momentum zero. For the dual of the \(C_2\)-quotient this
reduces finiteness to bounding a space of polynomials. Lattice
fields bound their degrees under certain translations. The opposite
translations would require fields outside the kernel. After a
change of origin the odd Virasoro modes supply the missing bounds
on the lowest nonzero homogeneous term. This gives an injection
into a fixed finite truncation. We then pass to the full lattice
(\locpage{whole-lattice.3}).

Let \(\B\) be the category of \(V_L\)-modules in \(\rep(W(p))\),
where \(L=\sqrt p\,Q\). Free induction realizes \(\rep(W(p))\)
as a centralizer in the Drinfeld center of \(\B\). The local
modules form \(\PP\simeq\rep(V_L)\). Its simples are invertible
under fusion and will be called lattice lines.

Each active screening gives a nonsplit extension of the unit by a
lattice line. Conformal rotation recovers the screening operator.
Testing locality then shows that the lines and extensions generate
\(\B\). Applying \(L(-1)\) to a lift of the vacuum recovers the
screening state modulo translations and distinguishes the classes
(\locpage{possible-momenta.3}, Lemma~\ref{screeningextbasis}).

Projective covers give a functor \(F:\B\to\PP\) recording
composition multiplicities. The extensions split under \(F\).
To make \(F\) monoidal we use a character scaling their classes
by \(t>1\). On the \(m\)-th radical layer of the endomorphism
algebra of the sum of the covers this gives \(t^{-m}\).
Fixed spaces give a unique equivariant lift of the tensor comparisons
on lines (\locpage{equivariant-lifting.3}), hence coherence.
The reconstructed Hopf algebra maps onto the Nichols algebra.
The kernel kills all modules of length at most two and hence,
by generation, the regular module.

Restriction to the negative Borel gives a crossing from the
\(R\)-matrix in a finer grading. With the generators dual to
the screening classes, both \(B_2\) extensions lift but their
Baer sum does not. No basis makes all three lift. Free modules
always lift, and naturality at their quotients forces
\eqref{eq:regular-crossing} on every module.

One algebra character trivializes the transparent lines
multiplicatively, giving descent to the Frobenius fiber
(p.~\pageref{proof:equivalence}). Nondegeneracy of the fiber gives full
faithfulness. Comparing dimensions gives essential surjectivity.
By adjunction the highest-weight line determines the simple socle
of the lattice module (\locpage{socle.4}). The twists agree on
simples. Their ratio is unipotent, and its \(n\)-th power is
polynomial in \(n\) of uniformly bounded degree. By monoidality,
passing to the tensor square doubles this degree.

\section{Preliminaries}

\subsection{Tensor categories and local modules}\label{sec:tensor-local}

We fix the conventions for the two functors into the center used
in Section~4. Free induction uses the ambient braiding, while local
modules enter with the reverse braiding.

All categories are \(\C\)-linear. We use left duals \(X^*\) and write
\(\boxtimes\) for the Deligne product of finite abelian categories.
A finite tensor category is a rigid abelian monoidal category with
bilinear product and simple unit \(\one\), equivalent as a linear
category to the finite-dimensional modules over a finite-dimensional
algebra. Tensor functors are exact strong monoidal functors
\cite[Sections~1.8, 1.11, 2.10 and~4.1--4.2]{EGNO}. We write their
comparisons in the direction
\[
 J^F_{X,Y}:F(X)\otimes F(Y)\xrightarrow{\sim}F(X\otimes Y),
 \qquad J^F_0:\one\xrightarrow{\sim}F(\one).
\]
We usually omit associativity and unit constraints.

For a braiding \(c\) write \(M_{X,Y}=c_{Y,X}c_{X,Y}\). A balancing is a
natural automorphism \(\theta\) of the identity with
\(\theta_{X\otimes Y}=M_{X,Y}(\theta_X\otimes\theta_Y)\).
It is ribbon if \(\theta_{X^*}=(\theta_X)^*\)
\cite[Section~8.10]{EGNO}. Reversal replaces \(c_{X,Y}\) by
\(c^{\rm rev}_{X,Y}=c_{Y,X}^{-1}\) and \(\theta\) by \(\theta^{-1}\).
An object is transparent if its monodromy with every object is trivial.
A braided finite tensor category is nondegenerate if its transparent
objects are precisely the finite sums of units
\cite[Theorem~1.1]{ShNondeg}.

Let \(A\) be a commutative algebra in a braided finite tensor category
\(\D\), with multiplication \(\mu_A\) and unit \(\eta_A\).
We use left modules \(m_X:A\otimes X\to X\) and write
\(\B=\D_A\). To form \(X\otimes_A Y\) we give \(X\) the right action
\(r_X=m_Xc_{X,A}\) and take the coequalizer
\[
 X\otimes A\otimes Y
 \overset{r_X\otimes\id_Y}{\underset{\id_X\otimes m_Y}{\rightrightarrows}}
 X\otimes Y \xrightarrow{\ \pi_{X,Y}\ } X\otimes_A Y
\]
with left action induced by \(m_X\otimes\id_Y\). The tensor unit
is \(A\). Since \(r_Xc^{\rm rev}_{A,X}=m_X\), the two arrows are
the same as for right modules in \(\D^{\rm rev}\)
\cite[Sections~2.2.1--2.2.2]{Gal}. We also obtain this convention
by applying \cite[Definition~2.35 and Proposition~2.38]{CKM}
in \(\D^{\rm rev}\).

\Needspace{6\baselineskip}
\passage{right-action}The right action on a relative product comes from
the second factor. With \(\pi=\pi_{X,Y}\), naturality and the hexagon give
\[
 \begin{aligned}
 r_{X\otimes_A Y}(\pi\otimes\id_A)
 &=\pi(r_X\otimes\id_Y)(\id_X\otimes c_{Y,A})\\
 &=\pi(\id_X\otimes r_Y),
 \end{aligned}
\]
where the last step uses the coequalizer relation.

The free module functor
\[
 F_A:\D\longrightarrow\B,\qquad X\longmapsto
 (A\otimes X,\mu_A\otimes\id_X)
\]
is strong monoidal and left adjoint to the forgetful functor \(U_A\)
\cite[Theorem~2.59 and Lemma~2.61]{CKM}. The adjunction sends
\(f:F_A(X)\to Y\) to \(f j_X\), where
\(j_X=\eta_A\otimes\id_X\). We call \(A\) haploid if
\(\dim\Hom_\D(\one,A)=1\), and exact if \(P\otimes M\) is projective as a right \(A\)-module for
every projective \(P\in\D\) and every right \(A\)-module \(M\)
\cite[Sections~2.3 and~5.1]{SY}.

An \(A\)-module \(S\) is local if \(m_S M_{A,S}=m_S\), or equivalently if
\(m_S c_{S,A}=m_S c_{A,S}^{-1}\). The choice between the two right
actions thus disappears on the full subcategory \(\PP=\B^{\loc}\).
We give \(\PP\) the braiding induced by the original braiding of \(\D\),
so that
\(c^\PP_{S,T}\pi_{S,T}=\pi_{T,S}c_{S,T}\)
\cite[Definition~2.54 and Theorem~2.55]{CKM}.

Suppose \(\D\) has a balancing \(\vartheta\) with
\(\vartheta_A=\id_A\). Naturality at the action gives
\[
 \vartheta_Xm_X=m_X M_{A,X}(\id_A\otimes\vartheta_X).
\]
Thus \(X\) is local precisely when \(\vartheta_X\) is \(A\)-linear
\cite[Lemma~2.81]{CKM}. On local modules these maps again give
a balancing. Indeed, for \(S,T\in\PP\),
\[
 \vartheta_{S\otimes_A T}\pi_{S,T}
   =\pi_{S,T}\vartheta_{S\otimes T}
   =M^\PP_{S,T}(\vartheta_S\otimes_A\vartheta_T)\pi_{S,T},
\]
by the formula for the induced braiding. This will let us test locality by
conformal rotation in Section~4 and descend a balancing to the
quantum Frobenius fiber in Section~6.

The left center \(\mathcal Z^l(\B)\) consists of objects \(X\) equipped
with natural isomorphisms \(h^X_Y:X\otimes_A Y\to Y\otimes_A X\)
satisfying \(h^X_A=\id_X\) and
\[
 h^X_{Y\otimes_A Z}
 =(\id_Y\otimes_A h^X_Z)(h^X_Y\otimes_A\id_Z).
\]
Morphisms intertwine these half-braidings. The braiding in the
center is \(h^X_Y\) \cite[Section~2.1]{SY}.

For the inclusion \(\iota:\PP\hookrightarrow\B\) to lift to the
center we must cross a local \(S\) with an arbitrary \(Y\in\B\).
With our choice \(r_Y=m_Yc_{Y,A}\) we apply
\cite[Remark~2.5, (9)]{CLR} in \(\D^{\rm rev}\). Only the first
input needs to be local, and the crossing is given by
\begin{equation}\label{eq:marked-crossing}
 h^{\iota(S)}_Y\circ\pi_{S,Y}=\pi_{Y,S}\circ c_{Y,S}^{-1}.
\end{equation}
For instance, to check balancing of the right side, move \(m_Y\)
through \(c_{Y,S}^{-1}\) by naturality. The hexagon and the
coequalizer relation give
\[
 \begin{aligned}
 \pi_{Y,S}c_{Y,S}^{-1}(\id_S\otimes m_Y)
 &=\pi_{Y,S}(r_Y\otimes\id_S)c_{Y,A\otimes S}^{-1}
                         (c_{A,S}^{-1}\otimes\id_Y)\\
 &=\pi_{Y,S}c_{Y,S}^{-1}(m_Sc_{A,S}^{-1}\otimes\id_Y).
 \end{aligned}
\]
It is here that we use \(m_Sc_{A,S}^{-1}=r_S\).
The half-braiding and tensor identities follow from the hexagons
after precomposition with the quotient maps. For local \(Y\) the
crossing is \((c^\PP_{Y,S})^{-1}\). We call this fully faithful
braided lift \(\PP^{\rm rev}\to\mathcal Z^l(\B)\) the \emph{marking}.
Its M\"uger centralizer, the relative center \(\mathcal E_c\), consists
of the pairs \((X,h^X)\) for which
\(h^{\iota(S)}_X h^X_{\iota(S)}=\id\) for all \(S\in\PP\)
\cite[Definition~3.2]{CLR}.

The reverse crossing in \eqref{eq:marked-crossing} will give the
\emph{original} braiding \(c^\PP\) on the Hopf algebra reconstructed
in Proposition~\ref{borelresult}. We take Nichols algebras for this
braiding. In nonnegatively graded objects the tensor algebra \(T(X)\) has \(T(X)_0=A\),
\(T(X)_n=X^{\otimes_A n}\) and primitive generators \(X\) in degree
one. Then \(\mathfrak B_\PP(X)=T(X)/\mathcal J\), where \(\mathcal J\)
is the largest homogeneous Hopf ideal vanishing in degrees zero and one
\cite[Definition~2.23 and the ensuing discussion]{BGHall}. We work
degree by degree, so no infinite direct sum in \(\PP\) is required.

\subsection{Lattice vertex operator algebras}\label{sec:lattice-voa}

For a vertex operator algebra (VOA) \(V\) with vacuum \(\one\) and
conformal vector \(\omega\), we write
\[
 Y(v,z)=\sum_{n\in\Z}v_{(n)}z^{-n-1},\qquad
 Y_M(\omega,z)=\sum_{n\in\Z}L_M(n)z^{-n-2}.
\]
On \(V\) we omit the subscript. A conformal sub-VOA contains
\(\omega\). We say that \(V\) is of CFT type if \(V_{<0}=0\) and
\(V_0=\C\one\). Put \(C_2(V)=\Span\{a_{(-2)}b:a,b\in V\}\)
as in \cite[Section~4.4]{Zhu}. By \(C_2\)-cofiniteness we mean
only that \(V/C_2(V)\) is finite dimensional
\cite[Section~1]{DLMmod}.

A weak module need not be graded. By \(\rep(V)\) we mean
the category of grading-restricted generalized modules. Thus
\(M=\bigoplus_{h\in\C}M_{[h]}\) is a sum of finite-dimensional
generalized \(L_M(0)\)-eigenspaces, and for fixed \(h\) we have
\(M_{[h+n]}=0\) for integers \(n\ll0\)
\cite[Definition~2.6, with trivial auxiliary grading]{ALSW}. The contragredient
module \(M'\) is carried by the restricted dual
\(\bigoplus_h M_{[h]}^*\) \cite[Theorem~2.34]{HLZI}. We call \(V\)
self-contragredient if \(V\cong V'\).

\passage{lowest-weights}We will use Zhu's algebra \(A(V)\) to compare
the lowest weights of different modules. Let \(M\in\rep(V)\), and
let \(h_0\) be the lowest weight in any one of the cosets of \(\Z\)
occurring in \(M\). For \(a\in V_d\), the mode \(a_{(d-1+j)}\)
lowers weight by \(j\). Thus \(M_{[h_0]}\) lies in \(\Omega(M)\)
and is stable under the zero modes. By
\cite[Theorem~3.4(a), \(g=1\)]{DLMmod} it is an \(A(V)\)-module
with \([a]\) acting by \(a_{(d-1)}\). In particular \([\omega]\)
acts by \(L_M(0)\).

If \(V\) is \(C_2\)-cofinite, \(A(V)\) is finite dimensional
\cite[Proposition~3.6, \(g=1\)]{DLMmod}. A nonzero polynomial
annihilating \([\omega]\) must vanish at every such \(h_0\), for
all \(M\). Hence only finitely many cosets occur and the real parts
of all weights are bounded below uniformly in \(M\). In this case
our grading restriction agrees with that of \cite[Section~4]{McR}.

\passage{vacuum-map}A map out of the vacuum module is determined by the image of
\(\one\). We will use Li's vacuum-like vector criterion
\cite[Propositions~3.3 and~3.4]{Li} both to construct an invariant
form and to split extensions. If \(w\) in a \(V\)-module \(M\) satisfies
\(L_M(-1)w=0\), then
\[
 V\longrightarrow M,\qquad a\longmapsto a_{(-1)}w
\]
is a module map. The proof works for weak modules.
Indeed, \(\partial_zY_M(a,z)w=L_M(-1)Y_M(a,z)w\)
precludes a negative lowest power of \(z\). Apply weak associativity
to \(Y_M(a,z_0+z_2)Y_M(b,z_2)w\) and
\(Y_M(Y(a,z_0)b,z_2)w\), with the usual common factor
\((z_0+z_2)^k\). Both sides are regular in \(z_2\), so setting
\(z_2=0\) and cancelling \(z_0^k\) gives
\(Y_M(a,z_0)b_{(-1)}w=(Y(a,z_0)b)_{(-1)}w\), as required.

When the Huang--Lepowsky--Zhang (HLZ) vertex tensor structure
is available, we use its \(P(1)\)-product \(\boxtimes_V\) and braiding
\cite[Section~12.2 and Theorem~12.15]{HLZVIII}. Write
\(\overline M=\prod_h M_{[h]}\) for the weight completion and
\(\overline f\) for the extension of a module map. On the branch
\(\log 1=0\), a logarithmic intertwining operator \(\mathcal Y\) of
type \(\binom{Z}{X\;Y}\) corresponds to the unique module map
\(f:X\boxtimes_V Y\to Z\) such that
\[
 \overline f(x\boxtimes_{P(1)}y)=\mathcal Y(x,1)y .
\]
Here \(x\boxtimes_{P(1)}y\) is the value of the universal intertwining
map in \(\overline{X\boxtimes_V Y}\)
\cite[Definition~4.2, Proposition~4.8 and Definition~4.15]{HLZIII}.

Let \(K\) be a positive-definite even lattice with dual \(K^*\) in
\(K_\R=K\otimes_\Z\R\), and extend its form bilinearly to
\(\mathfrak h=K\otimes_\Z\C\). The level-one Heisenberg relations and
Fock spaces are
\[
 [x(m),y(n)]=m(x,y)\delta_{m,-n}\id,\qquad
 \mathcal H_t=\mathscr S e^t,\qquad
 \mathscr S=\operatorname{Sym}\!\left(\bigoplus_{n\ge1}\mathfrak h(-n)\right).
\]
Here \(t\in K_\R\), \(x(0)e^t=(x,t)e^t\), and \(x(n)e^t=0\) for
\(n>0\). The negative modes act by multiplication. Give \(x(-n)\)
oscillator degree \(n\) and write \(\deg_{\rm osc}P\) for the largest
degree occurring in \(0\ne P\in\mathscr S\).

Choose a normalized sign \(2\)-cocycle \(\varepsilon\) on \(K\) with
commutator \((-1)^{(v,w)}\) \cite[(3.1)--(3.2)]{ALSW}. The lattice
VOA and its simple modules have state spaces
\[
 V_K=\mathscr S\otimes\C_\varepsilon[K],\qquad
 V_{K+u}=\bigoplus_{t\in K+u}\mathcal H_t\qquad(u+K\in K^*/K),
\]
where \(e^v e^w=\varepsilon(v,w)e^{v+w}\) and \(\one=e^0\)
\cite{DongLat}, \cite[Theorem~3.3]{DongIntro}. Fix one representative \(u\) in each
coset, taking \(0\) for \(K\). We distinguish the state \(e^v\) from
the shift \(e_v\) for \(v\in K\), given on \(V_{K+u}\) by
\[
 e_v(Pe^{u+\beta})=\varepsilon(v,\beta)P e^{u+\beta+v}
 \qquad(\beta\in K).
\]
For \(v\in K_\R\) put
\[
 E_v^-(z)=\exp\!\left(\sum_{n>0}\frac{v(-n)}n z^n\right),\qquad
 E_v^+(z)=\exp\!\left(-\sum_{n>0}\frac{v(n)}n z^{-n}\right).
\]
On \(M=V_{K+u}\) the field of \(e^v\), \(v\in K\), is
\(E_v^-(z)E_v^+(z)e_v z^{v(0)}\)
\cite[(3.24)--(3.25), (3.27) and (3.30)]{ALSW}.
For \(x(z)=\sum_m x(m)z^{-m-1}\) we use the normal ordering
\[
 Y_M\bigl(x_1(-n_1)\cdots x_k(-n_k)e^v,z\bigr)
 =\mathopen{:}\left(\prod_{j=1}^k
     \frac{\partial_z^{\,n_j-1}x_j(z)}{(n_j-1)!}\right)Y_M(e^v,z)\mathclose{:}.
\]
The negative current modes stand to the left of the exponential
field and the nonnegative modes to its right
\cite[(3.25)--(3.28)]{DongIntro}.

Commuting \(E_v^+(z)\) past \(P\) translates the oscillators.
For \(v\in K_\R\) write \(P_v(T)\) for the result of substituting
\(x(-n)-(v,x)T^n\) for \(x(-n)\) in \(P\). As \(E_v^+(z)e^t=e^t\),
for \(v\in K\) and \(t=u+\beta\) we get
\begin{equation}\label{eq:lattice-exponential}
 Y_{V_{K+u}}(e^v,z)(Pe^t)
   =\varepsilon(v,\beta)\,z^{(v,t)}E_v^-(z)P_v(z^{-1})e^{v+t}.
\end{equation}
If \(P\ne0\), put \(w=\deg_T P_v(T)\) and
\(P_{v,j}=[T^j]P_v(T)\). As \(P_{v,0}=P\) and \(E_v^-(0)=1\), the
lowest power of \(z\) is exactly \((v,t)-w\), with coefficient
\(P_{v,w}e_v e^t\). Giving \(T\) degree one shows that
\(\deg_{\rm osc}P_{v,j}\le\deg_{\rm osc}P-j\) whenever \(P_{v,j}\ne0\).

For a background charge \(\xi\in K^*\) take
\(\omega_\xi=\omega_{\rm std}+\xi(-2)\one\), where
\(\omega_{\rm std}=\tfrac12\sum_j a_j(-1)^2\one\) for an orthonormal
basis \((a_j)\). Then \(L_\xi(j)=L_{\rm std}(j)-(j+1)\xi(j)\).
By \cite[Propositions~3.6 and~3.8]{ALSW}, the ground vector \(e^t\)
is primary. For \(P\) homogeneous of oscillator degree \(n\),
\(Pe^t\) has weight \(h_\xi(t)+n\), where
\begin{equation}\label{eq:fock-weight}
 h_\xi(t)=\tfrac12(t,t)-(\xi,t)=\tfrac12\|t-\xi\|^2-\tfrac12\|\xi\|^2 .
\end{equation}
The grading of \(V_K\) is integral. In any coset, an upper
bound on the weight bounds both
\(\|t-\xi\|\) and \(n\). Each oscillator degree is finite dimensional,
so every \(V_{K+u}\) is grading-restricted.

The shift leaves the vertex algebra and \(L(-1)\) unchanged. Hence
regularity for the standard conformal vector
\cite[Theorem~3.16]{DLMreg} decomposes every weak module into copies
of these same coset modules. In a grading-restricted module there
are only finitely many copies of each \(V_{K+u}\), since their ground
vectors \(e^u\) lie in a single finite-dimensional weight space. As
\(K^*/K\) is finite, \(\rep(V_K)\) consists precisely of finite sums
of the coset modules, also for \(\omega_\xi\).

\subsection{Root systems and screening operators}\label{sec:root-screenings}

We now specialize to \(L=\sqrt p\,Q\). Each active simple root
will give two primary states of weight one. One defines a
screening on \(V_L\). The other gives a lowering operator for the
horizontal action constructed in Section~\ref{sec:active-kernels}
(\locpage{horizontal-action.3}). Write
\(\Delta=\{\alpha_1,\ldots,\alpha_r\}\), \(Q=\Z\Delta\), and for
\(\gamma\in\Phi\) put
\[
 d_\gamma=\frac{2}{(\gamma,\gamma)},\qquad
 \gamma^\vee=d_\gamma\gamma,\qquad
 N_\gamma=\frac p{d_\gamma}.
\]
Thus \(d_\gamma=1\) on long roots and \(d_\gamma=s\) on short roots,
and \(N_\gamma\) is integral. We write
\(\sigma_\gamma(x)=x-(x,\gamma^\vee)\gamma\) for the reflection
\cite[Sections~9--13]{HumLie}.

The active subsystem \(R=\{\gamma:N_\gamma>1\}\) is all of \(\Phi\)
for \(p>s\) and consists of the long roots for \(p=s>1\). In the
latter case its span is a nonzero Weyl-invariant subspace, hence the
whole reflection representation \cite[Section~10.4, Lemma~B]{HumLie}.
Write \(R^+=R\cap\Phi^+\). Its simple system \(\Delta_R\) consists
of the roots indecomposable in \(R^+\). In particular, at the endpoint
one must add further positive long roots to the long members of
\(\Delta\) to obtain all \(r\) simple roots of \(R\). Put
\[
 Q_R=\Z\Delta_R,\quad Q_R^\vee=\sum_{\delta\in\Delta_R}\Z\delta^\vee,
 \qquad L_R=\sqrt p\,Q_R\subseteq L=\sqrt p\,Q .
\]
Both lattices have full rank, and \(L\) is even since
\(p(\alpha,\beta)=N_\alpha(\alpha^\vee,\beta)\in\Z\) and
\(p(\alpha,\alpha)=2N_\alpha\) for \(\alpha,\beta\in\Delta\).

Let \(\rho_R,\rho_R^\vee\) be the half-sums of the positive
roots of \(R\) and their coroots. For \(\Phi\) we omit the
subscript. Both root systems give the same background charge.
Indeed, every inactive term vanishes in
\[
 2\eta:=2p\rho-2\rho^\vee
    =\sum_{\gamma\in\Phi^+}(p-d_\gamma)\gamma .
\]
The Weyl vector identities for
\(\Phi\) and \(R\) \cite[Section~13.3, Lemma~A]{HumLie} give
\((\eta,\delta)=N_\delta-1\) for \(\delta\in\Delta\cup\Delta_R\).
Consequently \(\xi=\eta/\sqrt p\) lies in \(L^*\), and we use
\begin{equation}\label{eq:screening-charge}
 \omega=\omega_{\rm std}+\tfrac1{\sqrt p}\eta(-2)\one,\qquad
 \eta=p\rho_R-\rho_R^\vee,\qquad (\eta,\delta^\vee)=p-d_\delta .
\end{equation}
Write \(h=h_\xi\) and \(L(j)=L_\xi(j)\). For each such \(\delta\) the
two momenta
\[
 b_\delta=\sqrt p\,\delta\in L,\qquad
 s_\delta=-\delta^\vee/\sqrt p=-b_\delta/N_\delta\in L^*
\]
have weight one. Indeed \((s_\delta,L)=-(\delta^\vee,Q)\subseteq\Z\),
and \eqref{eq:fock-weight} gives
\(h(b_\delta)=N_\delta-(\eta,\delta)=1\) and
\(h(s_\delta)=(d_\delta+(\eta,\delta^\vee))/p=1\).

Let \(M_\delta=V_{L+s_\delta}\). The right unit intertwiner is
\(\mathcal Y^r_\delta(w,z)a=e^{zL_{M_\delta}(-1)}Y_{M_\delta}(a,-z)w\)
for \(w\in M_\delta\) and \(a\in V_L\) \cite[(2.26)]{ALSW}.
For \(\lambda\in L\) it gives
\begin{equation}\label{eq:screening-field}
 \mathcal Y^r_\delta(e^{s_\delta},z)(Pe^\lambda)
 =(-1)^{(s_\delta,\lambda)}z^{(s_\delta,\lambda)}
   E_{s_\delta}^-(z)P_{s_\delta}(z^{-1})\,e_\lambda e^{s_\delta}.
\end{equation}
Indeed, on \(e^\lambda\) the ground term follows from the right
unit formula and \eqref{eq:lattice-exponential}, since \(L(-1)\)
raises oscillator degree at fixed momentum. The current commutator
\[
 [y(n),\mathcal Y^r_\delta(e^{s_\delta},z)]
    =(y,s_\delta)z^n\mathcal Y^r_\delta(e^{s_\delta},z)
\]
determines the rest. For \(n>0\) it says that, after removal of
\(E_{s_\delta}^-(z)\), the value on \(e^\lambda\) is killed by
all positive modes and hence is just its ground term. Commuting
the negative modes of \(P\) to the left gives \(P_{s_\delta}(z^{-1})\).
Writing \(s_\delta=u+\beta\), we recover the phase of the Fock
intertwiner \cite[(3.24)--(3.25) and (3.33)]{ALSW},
\[
 (-1)^{(s_\delta,\lambda)}\varepsilon(\lambda,\beta)
 =(-1)^{(u,\lambda)}\varepsilon(\beta,\lambda).
\]

The integral pairings \((s_\delta,L)\) allow us to take the residue
\[
 Q_\delta=\Res_z\mathcal Y^r_\delta(e^{s_\delta},z):
 V_L\longrightarrow M_\delta
\]
\cite[Definition~3.15]{LenScreen}. Since \(e^{s_\delta}\) is primary
of weight one, the Virasoro commutator is a total derivative under the
residue. Hence \(Q_\delta\) commutes with the Virasoro action and kills
both \(\one\) and \(\omega=L(-2)\one\).

To use the zero-mode commutator we realize \(e^{s_\delta}\) as a
state of a larger VOA. Since \(h(s_\delta)=1\), \(s_\delta,\xi\in L^*\) and
\(L\) is even, \(M_\delta\) is integrally graded. Thus we may form
the split square-zero extension \(V_L\ltimes M_\delta\)
\cite[Proposition~2.10]{Li}, \cite[Proposition~4.8.1]{LepLi}
with the same conformal vector. The fields of \(V_L\) act
diagonally. The field of \(w\in M_\delta\) is
\(\mathcal Y^r_\delta(w,z)\) on \(V_L\) and zero on \(M_\delta\).

Indeed, the right unit formula gives creation and translation
covariance. Mixed locality on \(V_L\) is weak associativity on
\(M=M_\delta\). For \(a,b\in V_L\), multiply
\[
 (z-u)^k Y_M(a,z-u)Y_M(b,-u)w
   =(z-u)^k Y_M(Y(a,z)b,-u)w
\]
by \(e^{uL_M(-1)}\) on the left and use translation.
Here \(k\) depends only on \(a,w\). Two fields from \(V_L\)
are local on each summand and products of two fields from
\(M_\delta\) vanish.

\passage{screening-derivation}The zero-mode commutator in this extension gives, for \(a,b\in V_L\),
\[
 Q_\delta Y(a,z)b
 =\mathcal Y^r_\delta(Q_\delta a,z)b+Y_{M_\delta}(a,z)Q_\delta b .
\]
Thus \(\ker Q_\delta\) is a conformal sub-VOA
\cite[discussion of (3.1) and Lemma~3.2]{BVWscreen}.

For \(W(p)\) we take the screenings indexed by \(\Delta_R\).
At \(p=s>1\) we also keep track of the original kernel. Thus
\[
 W(p)=\bigcap_{\delta\in\Delta_R}\ker_{V_L}Q_\delta,\qquad
 \mathcal K_\Delta(s)=\bigcap_{\alpha\in\Delta}\ker_{V_L}Q_\alpha
 \quad(p=s>1).
\]
By \eqref{eq:screening-field}, \(Q_\delta\) sends \(\mathcal H_t\)
to \(\mathcal H_{t+s_\delta}\) \cite[Lemma~3.17(a)]{LenScreen}.
Distinct momenta have distinct translates. Thus both kernels split
by momentum.

Group the momenta in \(W(p)\) modulo \(L_R\).
The restricted cocycle gives a conformal embedding
\(V_{L_R}\subseteq V_L\) with the same Heisenberg space, and
\[
 V_L=\bigoplus_{\lambda+L_R\in L/L_R}V_{L_R+\lambda},\qquad
 W(p)=\bigoplus_{\lambda+L_R\in L/L_R}
             \bigl(W(p)\cap V_{L_R+\lambda}\bigr).
\]
On \(V_{L_R}\) the right unit formula restricts to the one with
target \(V_{L_R+s_\delta}\). Thus the neutral component
\(W_R(p):=W(p)\cap V_{L_R}\) is the screening kernel for the
root lattice of \(R\) itself. For \(p>s\) it is all of \(W(p)\).

For a ground vector on the full lattice, \eqref{eq:screening-field} gives
\begin{equation*}
 \tag{\getrefnumber{eq:screening-field}a}\label{eq:ground-vector}
 Q_\delta e^{-\sqrt p\,\nu}=0
 \quad\Longleftrightarrow\quad
 (\delta^\vee,\nu)\ge0
 \qquad(\nu\in Q,\ \delta\in\Delta\cup\Delta_R).
\end{equation*}
Indeed the pairing is the initial exponent. A negative exponent
\(-m\) gives a nonzero residue, since it contains the monomial
\(s_\delta(-1)^{m-1}/(m-1)!\) times the shifted ground vector,
up to sign.

Since the simple coroots of \(\Phi^\vee\) are the \(\alpha_i\), its
weight lattice is the metric dual \(Q^*\). We use the identification
\[
 \Gamma=Q^*/pQ\xrightarrow{\sim} L^*/L,\qquad
 [x]=x+pQ\longmapsto x/\sqrt p+L,\qquad S_{[x]}=V_{L+x/\sqrt p}.
\]
In particular \(M_\delta=S_{[-\delta^\vee]}\). The subgroup generated by
the active labels \([-\delta^\vee]\) will control extensions of
lattice modules. It is \(Q_R^\vee/pQ\). To see the inclusion
\(pQ\subseteq Q_R^\vee\), use
\(p\alpha=N_\alpha\alpha^\vee\) when \(R=\Phi\). At the endpoint,
\(Q_R^\vee=Q_R\), and for adjacent short and long simple roots
\(\alpha,\beta\) we have
\(s\alpha=\sigma_\alpha\beta-\beta\in Q_R\). The Weyl group preserves
\(Q_R\) and acts transitively on the short roots
\cite[Section~10.4, Lemma~C]{HumLie}, proving \(sQ\subseteq Q_R\).

Every object of \(\rep(V_L)\) is a finite sum of coset modules,
hence belongs to the category of
\cite[Definition~3.9 and Proposition~3.10]{ALSW}. Its momentum
grading is respected by every intertwining operator.
Indeed the zero-mode commutator for \(y\in\mathfrak h\) gives
\[
 y(0)\mathcal Y(v,z)w
 =\mathcal Y(y(0)v,z)w+\mathcal Y(v,z)y(0)w .
\]
Each coefficient has momentum equal to the sum of the input
momenta, and module maps preserve momentum. Thus forgetting the
momentum grading loses no intertwiners.
The formulas of \cite[Proposition~3.11]{ALSW} apply to the full category
\(\rep(V_L)\). It is a pointed braided fusion category with
\(S_a\boxtimes_{V_L}S_b\cong S_{a+b}\) and unit \(S_0=V_L\).
Thus each \(S_a\) is a lattice line, with inverse \(S_{-a}\).
For \(a=[x]\), the self-braiding and the scalar \(\theta_a\) of
conformal rotation are, respectively,
\begin{equation}\label{forms}
 c_{S_a,S_a}=q^{(x,x)}\,\id_{S_a\boxtimes_{V_L}S_a},\qquad
 \theta_a=e^{2\pi i h(x/\sqrt p)}=q^{(x,x)-2(\eta,x)} .
\end{equation}
Both are independent of the lift \(x\), since for \(\lambda\in Q\)
we have \(2(x,\lambda)+p(\lambda,\lambda)\in2\Z\) and
\((\eta,\lambda)\in\Z\). Only the second scalar involves the
background charge.

\Needspace{6\baselineskip}
\section{The endpoint obstruction and the active kernels}\label{sec:active-kernels}

\Needspace{3\baselineskip}
\phantomsection\label{proof:obstruction}%
\pdfbookmark[2]{Proof of Theorem \getrefnumber{thm:main}\getrefnumber{part:obstruction}}{obstruction-bookmark}%
\begin{proof}[Proof of Theorem~\ref{thm:main}\ref{part:obstruction}]
Put \(V=\mathcal K_\Delta(s)\) and fix a short \(\alpha\in\Delta\).
Since \(p=s=d_\alpha\), the screening momentum \(b=s_\alpha
=-\sqrt s\,\alpha\) belongs to \(L\) and has squared length two.
Both \(e^{\pm b}\) have weight one. By skew symmetry
\(Q_\alpha=(e^b)_{(0)}\), and
\[
 E=Q_\alpha,\qquad F=\varepsilon(b,-b)^{-1}(e^{-b})_{(0)},
 \qquad H=b(0)
\]
form an \(\mathfrak{sl}_2\)-triple on \(V_L\). Indeed
\((e^b)_{(0)}e^{-b}=\varepsilon(b,-b)b(-1)\one\) by
\eqref{eq:lattice-exponential}, and \(He^{\pm b}=\pm2e^{\pm b}\).
The relations follow by the zero-mode commutator \cite[(2.36)]{DongIntro}.

On each finite-dimensional conformal weight space of \(V_L\),
\(\ker E\) is a sum of highest-weight lines
\cite[Sections~6.3 and~7.2]{HumLie}. Thus only nonnegative integral
\(H\)-weights occur in \(V\subseteq\ker E\). Since \(H\) acts on
\(\mathcal H_t\) by \((b,t)\), the momentum decomposition gives
\[
 V=\bigoplus_{m\ge0}K_m,\qquad K_m=\{a\in V:Ha=ma\}.
\]
For \(a\in K_m\) we have \([H,a_{(n)}]=m a_{(n)}\), so
\(a_{(n)}K_\ell\subseteq K_{m+\ell}\). Hence the ideals
\[
 J_k=\bigoplus_{m\ge 2k}K_m\qquad(k\ge0)
\]
are subobjects of the regular module in \(\rep(V)\), with the
conformal grading inherited from \(V_L\).

To see that \(J_k\supsetneq J_{k+1}\), put
\(t_k=-2k\sqrt s\,\rho\in L\), since \(2\rho\in Q\).
We have \((s_\beta,t_k)=2k\) for every \(\beta\in\Delta\).
Thus \(e^{t_k}\in V\) by \eqref{eq:ground-vector}, and its
\(H\)-weight is exactly \(2k\). The regular module in \(\rep(V)\)
therefore has infinite length, whereas every finite-dimensional
quantum group module has finite length. This rules out even an
abelian equivalence.

Now let \(d_k\) be the least conformal weight of \(J_k\).
Every momentum \(t\) occurring in \(J_k\) satisfies
\[
 2k\le (b,t)=(b,t-\xi)\le\sqrt2\,\|t-\xi\|,
\]
since \((b,\xi)=0\) by \eqref{eq:screening-charge}.
By \eqref{eq:fock-weight}, \(d_k\ge k^2-\|\xi\|^2/2\).
The lowest-weight space
\((J_k)_{d_k}\) is a nonzero \(A(V)\)-module on which \([\omega]\)
acts by \(d_k\) (\locpage{lowest-weights}). If \(P([\omega])=0\),
then \(P(d_k)=0\) for all \(k\). Since \(d_k\to\infty\), \(P=0\).
Thus \([\omega]\) generates a polynomial algebra in \(A(V)\) and
\(V\) cannot be \(C_2\)-cofinite.
\end{proof}

For the active screenings write
\(\Delta_R=\{\delta_1,\ldots,\delta_r\}\) and abbreviate
\[
 b_i=\sqrt p\,\delta_i,\qquad N_i=p/d_{\delta_i}\ge2,\qquad
 s_i=-b_i/N_i,\qquad Q_i=Q_{\delta_i},\qquad f_i=(e^{b_i})_{(0)} .
\]

Put \(u_\nu=e^{-\sqrt p\,\nu}\)
for \(\nu\in Q\). By \eqref{eq:ground-vector}, \(u_\nu\in W(p)\)
precisely when \(\nu\) is dominant for \(R\).

To translate one block of oscillators at a time, use the fundamental
weights \(\omega_i\) of \(R\). Choose \(m_R\in\Z_{>0}\) with
\(m_R\omega_i\in Q_R\) for all \(i\) \cite[Section~13.1]{HumLie}
and put
\begin{equation}\label{eq:oscillator-coordinates}
 v_i=-m_R\sqrt p\,\omega_i,\qquad e^{v_i}=u_{m_R\omega_i}\in W_R(p),\qquad
 x_{i,n}=\bigl(\delta_i^\vee/(m_R\sqrt p)\bigr)(-n)\quad(n\ge1).
\end{equation}
Then \(\mathscr S=\C[x_{j,n}:1\le j\le r,\ n\ge1]\).
Write \(([T]_i)_{j,n}=\delta_{ij}T^n\). Since
\((v_i,\delta_j^\vee/(m_R\sqrt p))=-\delta_{ij}\), we have
\(P_{v_i}(T)=P(x+[T]_i)\). For either sign we can detect dependence
on block \(i\). If \(n\) is the least index for which \(P\) depends
on \(x_{i,n}\), then
\[
 [T^n]P(x\pm[T]_i)=\pm\partial_{x_{i,n}}P\ne0 .
\]
Indeed, only the linear term in the increment of \(x_{i,n}\)
can contribute to this coefficient.

\begin{proposition}\label[proposition]{socleprop}%
\resultbookmark{2}{Proposition}
The active kernels \(W_R(p)\subseteq V_{L_R}\) and \(W(p)\subseteq V_L\) are simple.
\end{proposition}
\begin{proof}
Let \(I\) be a nonzero ideal of \(U=W(p)\cap V_K\), where
\(K=L_R\) or \(L\). We shall find a ground vector in \(I\) and
recover the vacuum by acting on it with a state of opposite momentum.

We cannot assume that \(I\) splits by momentum. Take
\(0\ne\sum_{t\in S}P^{(t)}e^t\in I\) and put
\(D=\max_{t\in S}\deg_{\rm osc}P^{(t)}\), with \(S\) the support.
Choose a strictly dominant \(\nu\in Q_R\) such that
\(v=-\sqrt p\,\nu\) satisfies
\[
 |(v,t-t')|>D\qquad(t,t'\in S,\ t\ne t').
\]
It suffices to take a rational point of the open chamber off the
finitely many hyperplanes perpendicular to \(t-t'\) and scale it.
By \eqref{eq:lattice-exponential} the lowest power of \(z\) in
\(Y(e^v,z)P^{(t)}e^t\) lies in \([(v,t)-D,(v,t)]\).
These intervals are disjoint. Hence the lowest coefficient for the
sum has a single momentum, and belongs to \(I\) since \(e^v\in W_R(p)\).

Among the nonzero \(Pe^{t_0}\in I\) of a single momentum minimize \(\deg_{\rm osc}P\).
If \(P\) depends on block \(i\), then \(j=\deg_T P_{v_i}(T)>0\)
by the calculation after \eqref{eq:oscillator-coordinates}.
The lowest coefficient of \(Y(e^{v_i},z)Pe^{t_0}\) again lies
in \(I\), with oscillator degree at most \(\deg_{\rm osc}P-j\).
Thus \(P\) is constant and \(e^{t_0}\in I\).

We can move \(t_0\) into \(L_R\), even onto the line through
\(\xi\). Put
\(\mu=2k\eta\), \(\lambda=\sqrt p\,\mu\) and
\(\gamma=-\lambda-t_0\in K\). Since \(2\eta\in Q_R\) is strictly
dominant by \eqref{eq:screening-charge}, for large \(k\in\Z_{>0}\) we have
\[
 (s_i,\gamma)=(\delta_i^\vee,\mu+t_0/\sqrt p)\ge0\qquad(1\le i\le r).
\]
Thus \(e^\gamma\in U\) by \eqref{eq:ground-vector}. Its lowest
product with \(e^{t_0}\) is a nonzero multiple of
\(u_\mu=e^{-\lambda}\), so \(u_\mu\in I\cap W_R(p)\).

\proofheading{3}{horizontal-action}{The horizontal action on the neutral component}
The longest Weyl group element takes \(-\lambda\) to \(\lambda\).
To follow this orbit by root strings we need the \(f_i\) to extend
to an action of the full Lie algebra on \(W_R(p)\). No such action
on \(I\) is needed.

For each irreducible component \(R_a\) of \(R\) put
\(L_a=\sqrt p\,Q_{R_a}\). The orthogonal decomposition of \(L_R\)
induces
\[
 V_{L_R}\cong\bigotimes_a V_{L_a},\qquad
 W_R(p)\cong\bigotimes_a W_{R_a}(p).
\]
Indeed, ground vectors from distinct components commute in the
twisted group algebra, so their product identifies the tensor product
of the lattice spaces with \(V_{L_R}\). The background charges add.
For \(\delta_i\in R_a\), identify the target by sending \(e^{s_i}\)
to the corresponding ground vector in the \(a\)-th factor tensored
with the other vacua. The right unit formula makes \(Q_i\) the
screening in that factor tensored with the identity elsewhere.
Taking kernels gives the second isomorphism.

Let \(G_a\) be the simply connected complex simple group of type
\(R_a\) and \(B_a\) its negative Borel. We use the vacuum evaluation
of Sugimoto and Li \cite[arXiv v4, Theorems~2.13(1) and~3.2(1)]{SL},
\[
 H^0(G_a/B_a,G_a\times_{B_a}V_{L_a})
       \xrightarrow{\ \sim\ }W_{R_a}(p),\qquad
 \varphi\longmapsto\varphi(1).
\]
Here the lacing number of \(R_a\) divides \(p\) and \(N_i\ge2\)
for each simple root of \(R_a\). The additional bound for duality
in \cite[Theorem~3.2(2)]{SL} does not enter this VOA isomorphism.

To check the screenings, rescale \(L_a^*/L_a\) by \(1/\sqrt p\)
to \((p^{-1}Q_{R_a}^*)/Q_{R_a}\). In \cite[(2.12)--(2.14)]{SL}
the shifted action is
\(w\star x=w(x+\rho_{R_a}^\vee/p)-\rho_{R_a}^\vee/p\) modulo
\(Q_{R_a}\). Thus \(\sigma_{\delta_i}\star0\) is represented by
\(-\delta_i^\vee/p=-\delta_i/N_i\), a nonzero class.
The multiplicity is \((\rho_{R_a}^\vee,\delta_i)=1\).
As \((s_i,L_a)\subseteq\Z\), the integral of this single field is
its residue up to normalization. On each momentum space this is
\(Q_i\) up to a nonzero scalar by \eqref{eq:screening-field}.
The target momenta are distinct, so the kernels agree.

Left translation on sections supplies the positive root operators.
Indeed, \(\varphi(gb)=b^{-1}\varphi(g)\) makes evaluation
\(B_a\)-equivariant. With \eqref{eq:screening-charge} on this
component the Borel action of \cite[(2.7)--(2.8) and (2.11)]{SL}
is given by \(h_i=-\delta_i^\vee(0)/\sqrt p\) and \(f_i\) as
above, since the Cartan eigenvalues are integral on \(V_{L_a}\).
The conformal vector has Cartan weight zero and is killed by the
\(f_i\) since \(e^{b_i}\) is primary of weight one. It gives a
constant section. Left translation fixes it and preserves the
pointwise vertex products.

It follows that \(G_R=\prod_a G_a\) acts by conformal automorphisms
on \(W_R(p)\). Each finite-dimensional conformal weight space carries
the resulting horizontal action of \(\mathfrak g_R=\operatorname{Lie}(G_R)\).
For any horizontal submodule \(E\) the weight spaces are
\[
 E[\nu]=E\cap\mathcal H_{-\sqrt p\,\nu}\qquad(\nu\in Q_R),
\]
by the formula for \(h_i\). The operator \(f_i\) lowers horizontal
weight by \(\delta_i\).

\proofheading{3}{opposite-momentum}{The opposite momentum}
In \(W_R(p)_d\), \(d=h(-\lambda)\), the vector \(u_\mu\)
has horizontal weight \(\mu\). It is highest since
\[
 h(-\sqrt p(\mu+\delta_i))-d
 =p(\mu,\delta_i)+2N_i-1>0 .
\]
Thus the horizontal module \(M\) it generates has all its weights in
\(\mu-\sum_i\Z_{\ge0}\delta_i\)
\cite[Section~20.2]{HumLie}.

Fix a reduced word for the longest element \(w_0\) of the Weyl group
of \(R\), read as successive steps \(w\mapsto\sigma_i w\) from the
identity, with \(\sigma_i=\sigma_{\delta_i}\). At such a step
\(\beta=w^{-1}\delta_i\) is positive and
\(m=m_{w,i}:=(w\mu,\delta_i^\vee)=(\mu,\beta^\vee)>0\).
By Weyl invariance of weight multiplicities,
\(M[w\mu+\delta_i]=0\) since \(M[\mu+\beta]=0\)
\cite[Sections~10.3 and~21.2]{HumLie}.
Starting at \(a_{\id}=u_\mu\), use the
\(\mathfrak{sl}_2\)-string through \(0\ne a_w\in M[w\mu]\)
\cite[Section~7.2]{HumLie}. With \(f_i^{(j)}=f_i^j/j!\) this gives
\[
 a_{\sigma_i w}:=f_i^{(m)}a_w\ne0,\qquad
 a_{\sigma_i w}\in M[\sigma_i w\mu],\qquad f_i^{(m+1)}a_w=0 .
\]
As \(w_0\) negates both Weyl vectors,
\(w_0\mu=-\mu\), so \(a_{w_0}\) has momentum~\(\lambda\).

\Needspace{9\baselineskip}
\proofheading{3}{vacuum-coefficient}{The vacuum coefficient}
For \(a_{\id}=e^{-\lambda}\) we know all ground coefficients
by \eqref{eq:lattice-exponential}. For \(a_{w_0}\) we must show that
the vacuum coefficient in \(Y(a_{w_0},z)e^{-\lambda}\) is nonzero.
By \eqref{eq:fock-weight}, reflections fixing \(\xi\) preserve
ground weights. We use them on both momenta. Since \(a_w\)
has momentum \(-w\lambda\), take
\[
 t_w(x)=\xi-xw\lambda,\qquad t_w(x+1)=t_w(x)-w\lambda
\]
as input and output momenta. At \(w_0\) we want
\(\xi+x\lambda=-\lambda\). Here we use the choice
\(\lambda=2kp\,\xi\), which gives
\[
 x_*=-1-\frac1{2kp}<-1 .
\]

For \(t=t_w(x)\in L_R^*\) write \(Y_t\) for the field map on
\(V_{L_R+t}\). Put
\[
 A_w(x)=[z^{b(x)}]Y_t(a_w,z),\qquad
 b(x)=h(t_w(x+1))-h(t)-d=x(\lambda,\lambda)-(\xi,\lambda).
\]
Thus \(A_w(x)e^t=G_w(x)e_{-w\lambda}e^t\) for some scalar \(G_w(x)\),
and \(G_{\id}=1\). The lattice shift accounts for the choice
of representative. The remaining factor is polynomial in \(x\). Indeed, writing
\(a_w=H_we^{-w\lambda}\) with \(H_w\) homogeneous of oscillator
degree \(d-h(-w\lambda)\), we have
\[
 G_w(X)=\left.H_w\right|_{y(-j)\,\mapsto\,(-1)^{j-1}(y,\xi-Xw\lambda)}.
\]
In the normally ordered field positive current modes kill \(e^t\)
and negative modes disappear on projection to the ground line.
Thus each \(y(-j)\) contributes
\(\partial_z^{j-1}((y,t)z^{-1})/(j-1)!=(-1)^{j-1}(y,t)z^{-j}\).

We may therefore compute at \(x=n\in\Z_{\ge0}\), where all momenta
lie in \(L_R+\xi\), although we need a coefficient in \(V_{L_R}\).
Fix one step \(w\mapsto w'=\sigma_iw\) and write \(m=m_{w,i}\),
\(N=N_i\). Put \(t=t_w(n)\), \(j=nm\).
Then
\[
 t_{w'}(n)=t+jb_i,\qquad (t-\xi,b_i)=-Nj,\qquad
 h(t)-h(t+ab_i)=Na(j-a).
\]
On \(V_{L_R+\xi}\) put \(f_{i,\xi}=\Res_zY_\xi(e^{b_i},z)\).
Since it preserves conformal weight, the last expression is the
required oscillator degree after \(a\) applications. It vanishes
at \(a=j\) and is negative beyond. Hence for some \(c(n)\),
\[
 f_{i,\xi}^{(nm)}e^{t_w(n)}=c(n)e^{t_{w'}(n)},\qquad
 f_{i,\xi}^{(nm+1)}e^{t_w(n)}=0 .
\]

On the output line \(n\) is replaced by \(n+1\). We claim that
\[
 \begin{tikzpicture}[baseline=(current bounding box.center),>=Stealth]
   \node (tl) at (0,0) {\(\C e^{t_w(n)}\)};
   \node (tr) at (4.8,0) {\(\C e^{t_w(n+1)}\)};
   \node (bl) at (0,-1.45) {\(\C e^{t_{w'}(n)}\)};
   \node (br) at (4.8,-1.45) {\(\C e^{t_{w'}(n+1)}\)};
   \draw[->] (tl)--node[above]{\(A_w(n)\)} (tr);
   \draw[->] (tl)--node[left]{\(f_{i,\xi}^{(nm)}\)} (bl);
   \draw[->] (tr)--node[right]{\(f_{i,\xi}^{((n+1)m)}\)} (br);
   \draw[->] (bl)--node[below]{\(A_{w'}(n)\)} (br);
 \end{tikzpicture}
\]
commutes. Indeed, by the zero-mode commutator
\([f_{i,\xi},Y_\xi(a,z)]=Y_\xi(f_i a,z)\)
\cite[Remark~2.3, (2.36)]{DongIntro},
\[
 f_{i,\xi}^{((n+1)m)}Y_\xi(a_w,z)e^{t_w(n)}
  =\sum_{r+s=(n+1)m}Y_\xi(f_i^{(r)}a_w,z)f_{i,\xi}^{(s)}e^{t_w(n)}.
\]
Only \(r=m,\ s=nm\) can contribute, since \(r\le m\) and \(s\le nm\).
Taking the coefficient at \(z^{b(n)}\) proves commutativity.
The lattice shifts contribute only signs, so
\[
 c(n+1)G_w(n)=\pm c(n)G_{w'}(n).
\]

\Needspace{6\baselineskip}
It remains to compute \(c(n)\) for this one reflection.
For \(j=nm>0\), project the product of the \(j\) fields to the
ground line before taking residues.
For each pair \(a<b\) the annihilation and creation parts
contribute \((1-z_b/z_a)^{2N}\), while moving the zero modes
through the shifts supplies \(z_a^{2N}\). The lattice factor is
a sign. Since
\((b_i,t)+1=-N(j-1)\), we find
\[
 \begin{aligned}
 j!\,c(n)
 &=\pm\Res_{z_1}\cdots\Res_{z_j}
       \prod_{a=1}^j z_a^{(b_i,t)}
       \prod_{a<b}(z_a-z_b)^{2N}\\
 &=\pm\operatorname{CT}_{z_1,\ldots,z_j}
       \prod_{a<b}\frac{(z_a-z_b)^{2N}}{(z_a z_b)^N}.
 \end{aligned}
\]
Up to sign the last product is \(\prod_{a\ne b}(1-z_a/z_b)^N\).
Dyson's constant-term identity \cite{Good} therefore gives
\[
 c(n)=\pm C_N(j),\qquad C_N(j)=\frac{(Nj)!}{j!\,(N!)^j}>0 ,
\]
also for \(j=0\), when the operator is the identity.
Thus \(C_N(j+1)/C_N(j)=\prod_{a=1}^{N-1}(1+Nj/a)\). Put
\[
 B_{N,m}(X)=\prod_{u=0}^{m-1}\prod_{a=1}^{N-1}
                  \left(1+\frac{N(mX+u)}a\right).
\]
We have \(c(n+1)/c(n)=\pm B_{N,m}(n)\). Squaring removes all
signs, even if they vary with \(n\). Thus
\(G_{w'}(n)^2=B_{N,m}(n)^2G_w(n)^2\) for every \(n\ge0\),
hence identically. Starting with \(G_{\id}=1\), we obtain
\[
 G_{w_0}(X)=\pm\prod_{\beta\in R^+}B_{N_\beta,(\mu,\beta^\vee)}(X).
\]

Indeed, each step adds exactly \(\beta=w^{-1}\delta_i\) to
\(R^+\cap w^{-1}(-R^+)\), since \(\sigma_i\) permutes
\(R^+\setminus\{\delta_i\}\). Thus the \(\beta\) run through \(R^+\)
once, with \(N_\beta=N_i\). All the zeros \(-(u+a/N)/m\) of
each factor \(B_{N,m}\) lie in \((-1,0)\), so the product is
nonzero at \(x_*\).

At \(w=w_0\) and \(x=x_*\) the input is \(e^{-\lambda}\in V_{L_R}\).
The output has momentum zero and \(b(x_*)=-2d\).
Consequently
\[
 (a_{w_0})_{(2d-1)}u_\mu
 =\varepsilon(\lambda,-\lambda)G_{w_0}(x_*)\one\ne0 .
\]
Since \(a_{w_0}\in W_R(p)\subseteq U\) and \(u_\mu\in I\), this
places the vacuum in \(I\) and proves \(I=U\).
\end{proof}

\Needspace{4\baselineskip}
\begin{theorem}\label{sparsevacuumquotient}%
\resultbookmark{2}{Theorem}
The full-lattice kernel \(W(p)\) is self-contragredient and \(C_2\)-cofinite.
The category \(\rep(W_R(p))\) with its \(P(1)\)-product is a nondegenerate
finite braided tensor category.
\end{theorem}
\begin{proof}
We first obtain an invariant form and a weight bound
(\locpage{weight-bound.3}) on both lattices. For \(C_2\)-cofiniteness
we will need the horizontal action and so start with \(W_R(p)\).

\proofheading{3}{invariant-form}{The invariant form}
Let \(U=W_R(p)\) or \(W(p)\). We do not yet know that
\(U_0=\C\one\), but its momentum-zero component is just \(\C\one\).
Project first to weight zero and then to momentum zero to obtain
\(\ell_U\in U'\) with \(\ell_U(\one)=1\). Following
\cite[Theorem~3.1]{Li}, we check that \(\ell_U\) kills \(L(1)U_1\).

Since \(L(1)\) preserves momentum, only the momentum-zero component
of \(U_1\) matters. A vector there has the form \(y(-1)\one\).
By~\eqref{eq:screening-field},
\[
 0=Q_i y(-1)\one=-(s_i,y)e^{s_i}\qquad(1\le i\le r).
\]
The \(s_i\) span \(\mathfrak h\), so \(y=0\). Thus \(\ell_U\)
vanishes on \(L(1)U_1\), or equivalently
\(L_{U'}(-1)\ell_U=0\) by the contragredient action.

By Li's vacuum-like vector criterion (\locpage{vacuum-map})
we obtain a module map
\[
 \phi_U:U\longrightarrow U',\qquad a\longmapsto a_{(-1)}\ell_U .
\]
It sends \(\one\) to \(\ell_U\ne0\), so simplicity gives injectivity.
Since corresponding weight spaces have the same finite dimension,
\(\phi_U\) is an isomorphism. In particular \(U\) is self-contragredient.

Put \(B_U(x,y)=\langle\phi_U(x),y\rangle\). Module linearity gives
the invariance identity
\cite[Remark~5.3.3, (5.3.7)]{FHL}, \cite[(2.57), (2.73)]{HLZI}
\[
 B_U(Y(a,z)x,y)
 =B_U\bigl(x,Y(e^{zL(1)}(-z^{-2})^{L(0)}a,z^{-1})y\bigr).
\]
Take \(x=\one\) and compare constant terms. The left side gives
\(B_U(a,y)\). On the right \(B_U(\one,-)=\ell_U\) sees only
momentum zero, and the operators applied to \(a\) preserve its
momentum. Thus for \(a\) and \(y\) of definite momenta,
\(B_U(a,y)\) vanishes unless those momenta add to zero.

\proofheading{3}{weight-bound}{The weight bound on both lattices}
The ground weights \(h(t)\) and \(h(-t)\) can differ. Since
\(B_U\) is nondegenerate on each weight space, it pairs
\(U_d\cap\mathcal H_t\) perfectly with \(U_d\cap\mathcal H_{-t}\).
If either is nonzero, \eqref{eq:fock-weight} gives
\[
 d\ge\max\{h(t),h(-t)\}=\tfrac12\|t\|^2+|(\xi,t)|.
\]
Only momentum zero can occur in degree zero, and there the degree
is the oscillator degree. Thus both kernels are of CFT type.

For \(t=\sqrt p\,\nu\) in the lattice of \(U\), choose the sign
with \((\xi,t)\ge0\). At the bound \(d=h(-t)\) the space at
\(-t\) must lie in \(\C e^{-t}\). By \eqref{eq:ground-vector}
this line belongs to \(U\) precisely when \(\nu\) is dominant for
\(R\). Thus equality occurs precisely in this case, and then both
spaces are one-dimensional.

For instance, in type \(B_n\) at \(p=2\), take
\(R^+=\{e_i\pm e_j:i<j\}\) in orthonormal coordinates. Then
\(\eta=\rho_R=\sum_i(n-i)e_i\) and \(e_1\) is dominant for \(R\).
At \(t=\sqrt2\,e_1\in L\setminus L_R\) the least weight therefore
rises from \(h(t)=2-n\) in \(V_L\) to \(h(-t)=n\) in \(W(2)\).

\proofheading{3}{momentum-zero}{Reduction to momentum zero}
Put \(V=W_R(p)\). Now \(B=B_V\) is the unique invariant form
with \(B(\one,\one)=1\), since a module map \(V\to V'\) is
determined by its value on \(\one\) and \(\dim(V')_0=1\).
Thus the horizontal group \(G_R\)
(\locpage{horizontal-action.3}) preserves both \(B\) and \(C_2(V)\). Via \(B\) we realize the
graded dual of \(V/C_2(V)\) inside \(V\) as a horizontal module,
\[
 Z=\{w\in V:B(C_2(V),w)=0\},\qquad
 Z_d=Z\cap V_d\cong\bigl(V_d/(C_2(V)\cap V_d)\bigr)^* .
\]

It suffices to bound the dimension of \(Z\cap\mathcal H_0\).
Indeed, every nonzero horizontal submodule \(E\subseteq V_d\)
meets \(\mathcal H_0\). Choose a weight \(\nu=\sum_i n_i\delta_i\)
of \(E\) minimizing \(\sum_i|n_i|\). Here we use \(L_R\), so that
the \(n_i\) are integers. If \(\nu\ne0\), then
\[
 0<(\nu,\nu)=\sum_i n_i(\nu,\delta_i).
\]
For some \(i\), \(n_i\) and \((\nu,\delta_i^\vee)\) have the same
nonzero sign. The \(\mathfrak{sl}_2\)-string in that direction
contains \(\nu-\operatorname{sgn}(n_i)\delta_i\), contradicting
minimality \cite[Sections~7.2 and~21]{HumLie}. This includes
reducible~\(R\).

Thus each nonzero \(Z_d\) meets \(\mathcal H_0\). If \(Z\cap\mathcal H_0\)
is finite dimensional, this happens for only finitely many \(d\).

\proofheading{3}{bounded-degree}{Degrees under translation}
Identify \(\mathcal H_0\) with \(\mathscr S\) by \(P\mapsto P\one\).

Write \(\dagger\) for the adjoint with respect to \(B\), so
\(L(k)^\dagger=L(-k)\). For \(j\ge2\), the identity
\((j-1)!\,a_{(-j)}b=(L(-1)^{j-2}a)_{(-2)}b\) shows that
\((a_{(-j)})^\dagger Z=0\). If \(a\) has integral weight \(h\) and \(L(1)a=0\),
invariance gives \((a_{(n)})^\dagger=(-1)^h a_{(2h-n-2)}\).
Apply this to \(\omega\) and the primary states \(e^{v_i}\) of
\eqref{eq:oscillator-coordinates}. Also \(L(-1)V\subseteq C_2(V)\)
because \(L(-1)a=a_{(-2)}\one\). Hence
\[
 L(1)Z=0,\qquad L(k)Z=0\ (k\ge3),\qquad
 (e^{v_i})_{(n)}Z=0\ (n\ge m_i:=2h(v_i)).
\]
Since \(V\) is of CFT type, all \(m_i\) are positive integers.

In the coordinates of \eqref{eq:oscillator-coordinates} put
\[
 d_i^\pm(H)=\deg_T H(x\pm[T]_i)\qquad(0\ne H\in\mathscr S).
\]
Take any \(0\ne P\in Z\cap\mathcal H_0\). The lowest power of \(z\) in
\(Y(e^{v_i},z)P\one\) is \(-d_i^+(P)\) by \eqref{eq:lattice-exponential}.
The mode \(d_i^+(P)-1\) therefore acts nontrivially, whence
\[
 d_i^+(P)\le m_i .
\]
This alone gives no bound on oscillator degree. For instance the
coefficient of \(z^d\) in \(\exp(-\sum_{n\ge1}x_{i,n}z^n/n)\)
has degree \(d\), but adding \([T]_i\) multiplies the series
by \(1-Tz\).

\proofheading{3}{translated-origin}{A change of origin}
The two shift degrees together will bound the oscillator degree.
For \(d_i^-\) we cannot use \(e^{-v_i}\), since \((s_i,-v_i)=-m_R<0\)
puts it outside \(V\). Replacing \(T\) by \(-T\) gives \([-T]_i\), which agrees with
\(-[T]_i\) only in the odd coordinates. We will use the odd
Virasoro modes to correct the even coordinates.

Put \(u=-\sum_j v_j\), so \(u(n)=n\sum_j\partial_{x_{j,n}}\) for
\(n>0\). For \(k=2h-1>0\) we have
\[
 L(k)P=0,\qquad [u(1),L(k)]=u(k+1)=2h\sum_j\partial_{x_{j,2h}},
\]
since the background-charge term vanishes \cite[(3.21)]{ALSW}.
Set \(\tau=\exp(u(1))\), which adds one to each \(x_{j,1}\).
As \([u(1),u(k+1)]=0\),
\[
 0=\tau L(k)P=(L(k)+u(k+1))\tau P.
\]
The second operator lowers degree by one more than the first.
Thus for the lowest nonzero homogeneous part \(H\) of \(\tau P\),
of degree \(d\), taking degree \(d-k-1\) gives
\[
 \sum_j\partial_{x_{j,2h}}H=0\qquad(h\ge1).
\]
Also \(d_i^+(H)\le m_i\). Indeed translations commute, and on giving
\(T\) weight one, \(H(x+[T]_i)\) is the degree \(d\) part of
\(\tau(P(x+[T]_i))\).

\proofheading{3}{opposite-translation}{The opposite translation}
The vanishing derivatives allow us to add \(2T^{2h}\) to the
\(x_{j,2h}\) simultaneously in all blocks \(j\), for each \(h\).
Only finitely many \(h\) enter \(H\). Adding
\(\sum_j([T]_j+[-T]_j)\) to the argument gives
\[
 H(x-[T]_i)
 =H\!\left(x+[-T]_i+\sum_{j\ne i}([T]_j+[-T]_j)\right).
\]
Give the shifts on the right independent parameters. The degree
in each parameter for block \(j\) is at most \(d_j^+(H)\), since the
other shifts only translate the coefficients. Specializing the
parameters to \(T\) and \(-T\) gives
\[
 d_i^-(H)\le d_i^+(H)+2\sum_{j\ne i}d_j^+(H)
 \le m_i+2\sum_{j\ne i}m_j=:c_i .
\]

To bound \(d\) we take successive leading coefficients, starting
with \(A=H\). If \(A\) is nonconstant, choose a block \(i\) on
which it depends. Then \(a=d_i^+(A)\) and \(b=d_i^-(A)\) are
positive by the calculation after \eqref{eq:oscillator-coordinates}.
The leading coefficient \(A'=[S^a]A(x+[S]_i)\) is homogeneous
of degree \(\deg_{\rm osc}A-a\). No shift degree increases,
since an independent shift only translates the coefficients.

The point is that \(d_i^-(A')<b\). Indeed, \(F(S,T)=A(x+[S]_i-[T]_i)\) has degrees at most \(a,b\)
in \(S,T\), respectively. Since \(F(T,T)=A(x)\),
\[
 [T^b]A'(x-[T]_i)=[S^aT^b]F(S,T)=[T^{a+b}]F(T,T)=0 .
\]
Replace \(A\) by \(A'\) and repeat. The degree strictly decreases,
so we end with a nonzero constant. We use block \(i\) at most
\(d_i^-(H)\) times, each time lowering the degree by at most
\(d_i^+(H)\). Thus by the opposite shift bound
(\locpage{opposite-translation.3}),
\[
 d\le\sum_i d_i^+(H)d_i^-(H)\le\sum_i m_i c_i=:d_* .
\]
This bounds the degree of the lowest nonzero homogeneous part
of \(\tau P\) for every nonzero \(P\in Z\cap\mathcal H_0\), even
when the lowest terms of its translated summands cancel. Thus the linear map
\[
 Z\cap\mathcal H_0\longrightarrow\bigoplus_{j=0}^{d_*}\mathscr S_j,
 \qquad P\longmapsto\sum_{j=0}^{d_*}\operatorname{pr}_j(\tau P)
\]
is injective, where \(\operatorname{pr}_j\) projects to oscillator
degree \(j\). The target is finite dimensional. By the reduction
to momentum zero, \(V\) is \(C_2\)-cofinite.

\proofheading{3}{whole-lattice}{Passage to the full lattice}
For \(p>s\) we already have \(W(p)=V\). At \(p=s>1\) the conformal
inclusions \(V\subseteq W(s)\subseteq V_L\) make \(W(s)\) a
grading-restricted \(V\)-module. Since \(V\) is nonnegatively graded
and \(C_2\)-cofinite, the proof of \cite[Theorem~3.21]{HuangModInv}
gives finite codimension in \(W(s)\) for
\[
 C_2^V(W(s))=\Span\{a_{(-2)}b:a\in V,\ b\in W(s)\}\subseteq C_2(W(s)).
\]
This proves \(C_2\)-cofiniteness on the full lattice.

Both kernels are now simple, self-contragredient and \(C_2\)-cofinite,
and both are of CFT type. By \cite[Corollary~3.40]{CKM} their module
categories have the HLZ vertex tensor structure. In view of the
uniform lower bound in Section~\ref{sec:lattice-voa}
(\locpage{lowest-weights}), McRae's theorem
\cite[Theorem~4.5]{McR} applies to these categories and makes them
nondegenerate finite braided tensor categories.
\end{proof}

\section{The lattice extension and its screening classes}

Put \(\D=\rep(W(p))\) and \(A=V_L\). At the endpoint we have used
\(W_R(p)\subseteq W(p)\) for \(C_2\)-cofiniteness. We now use
\(W(p)\subseteq A\) to realize \(\D\) in a Drinfeld center.
We need to identify the functor after forgetting the half-braiding,
since its adjunction will determine the simple labels.

For the algebra \(A\) in \(\D\) constructed below put
\(\B=\D_A\), \(\PP=\B^{\loc}\) as in Section~\ref{sec:tensor-local}.
Write \(\mathcal E_c\subseteq\mathcal Z^l(\B)\) for the centralizer
of the marking \eqref{eq:marked-crossing}, \(U_{\rm cen}\) for the
forgetful functor to \(\B\) and \(\simeq_{\br}\) for braided tensor
equivalence.

\Needspace{4\baselineskip}
\begin{proposition}\label[proposition]{prop:lattice-extension}%
\resultbookmark{2}{Proposition}
\(\D\) is a nondegenerate braided finite tensor category, \(\B\) is a finite
tensor category, and \(\PP\simeq_{\br}\rep(V_L)\). Free induction lifts to
a braided equivalence
\begin{equation}\label{eq:lattice-center}
 \widehat F_{V_L}:\rep(W(p))\xrightarrow{\ \sim\ }\mathcal E_c,\qquad U_{\rm cen}\widehat F_{V_L}\cong F_{V_L}.
\end{equation}
The displayed natural isomorphism is monoidal.
\end{proposition}
\begin{proof}
For \(\D\) we use the full-lattice conclusion at the end of the proof of
Theorem~\hyperlink{whole-lattice.3}{\ref*{sparsevacuumquotient}}. Conformal rotation
\(\vartheta^{\rm VOA}_X=e^{2\pi iL_X(0)}\) is a balancing on \(\D\)
\cite[Proposition~2.10 and Theorem~2.12]{ALSW}. Indeed, the HLZ
structure supplies the universal products, convergence and
associativity required there, and \(\D\) is closed under graded
contragredients.

The inclusion \(W(p)\subseteq A\) is conformal. Thus every
object of \(\rep(A)\), including \(A\), lies in \(\D\) on
restriction, with unchanged generalized weight spaces. The product
\(\mu_A:A\boxtimes_{W(p)}A\to A\) is determined by
\(\overline{\mu_A}(u\boxtimes_{P(1)}v)=Y_A(u,1)v\).
With the inclusion as unit it makes \(A\) a commutative algebra
\cite[Theorem~3.2 and Remark~3.3]{HKL},
\cite[Theorem~3.42]{CKM}. We use only the algebra assertion here.
The twist is trivial by integrality of the grading.

It follows from \cite[Theorem~3.65]{CKM} that the full category
\(\rep(A)\) inherits the vertex tensor structure and identifies
as a braided category with \(\PP\). The two choices of right action
agree on local modules. Under this equivalence
\(\mathsf K:\rep(V_L)\to\PP\) the action of \(A\) corresponds to
the lattice module vertex operator. We identify \(S_a\) with
\(\mathsf K(S_a)\), so \(S_0=A\) and
\(S_a\otimes_A S_b\cong S_{a+b}\).

In fact \(A\) is simple even in \(\B\). Any submodule \(I\subseteq A\)
has trivial rotation by naturality and is therefore local by
Section~\ref{sec:tensor-local}. Thus \(I\) corresponds to a submodule
of the simple lattice module \(V_L\). It follows that \(A\) is exact
by \cite[Theorem~7.1]{CSZ}. It is also haploid, since
\[
 \Hom_\D(W(p),A)\cong\End_\B(A)=\C
\]
by free induction. We may now apply
\cite[Theorem~5.5 and Corollary~5.14(b)]{SY} to right modules
in \(\D^{\rm rev}\), as in Section~\ref{sec:tensor-local}.
Reversal preserves exactness, haploidity and locality and inverts
monodromy. Hence \(\B\) is a finite tensor category and \(\PP\)
is nondegenerate and finite.

At the endpoint the same argument for \(W_R(s)\subseteq W(s)\)
realizes \(\D\) as the local \(W(s)\)-modules in \(\rep(W_R(s))\)
by Proposition~\ref{socleprop} and Theorem~\ref{sparsevacuumquotient}.

\passage{lattice-adjunction}Forgetting the \(A\)-action on \(S_a\)
gives \(U_A(S_a)=S_a|_{W(p)}\). Thus for \(X\in\D\),
\[
 \Hom_\D(X,S_a|_{W(p)})\cong\Hom_\B(F_A(X),\iota S_a).
\]

\proofheading{3}{central-lift}{The central lift of induction}
Write \(\otimes=\boxtimes_{W(p)}\) and suppress \(U_A\).
The map \(j_X=\eta_A\otimes\id_X\) exhibits \(F_A(X)\) as free
on \(X\) both on the left and on the right.

Indeed, naturality and the unit law give the right module isomorphism
\[
 r_{F_A(X)}(j_X\otimes\id_A)
   =(\mu_A\otimes\id_X)(\id_A\otimes j_X)c_{X,A}
   =c_{X,A}:X\otimes A\xrightarrow{\sim}A\otimes X .
\]
Hence for \(Y\in\B\) we have isomorphisms in \(\D\)
\[
 \begin{aligned}
 p_{X,Y}&=\pi_{F_A(X),Y}(j_X\otimes\id_Y):
 X\otimes Y\xrightarrow{\sim} F_A(X)\otimes_A Y,\\
 q_{Y,X}&=\pi_{Y,F_A(X)}(\id_Y\otimes j_X):
 Y\otimes X\xrightarrow{\sim} Y\otimes_A F_A(X).
 \end{aligned}
\]
Their inverses are induced by
\((\id_X\otimes m_Y)(c_{X,A}^{-1}\otimes\id_Y)\)
and \(r_Y\otimes\id_X\), respectively.

For \(S\in\PP\), the marking \eqref{eq:marked-crossing} satisfies
\[
 h^{\iota(S)}_{F_A(X)}q_{S,X}
 =\pi_{F_A(X),S}\,c_{F_A(X),S}^{-1}(\id_S\otimes j_X)
 =p_{X,S}c_{X,S}^{-1}.
\]
To centralize the marking we must therefore use \(c_{X,S}\)
in these coordinates whenever \(S\) is local. For arbitrary
\(Y\in\B\) put
\[
 h^X_Y p_{X,Y}=q_{Y,X}c_{X,Y}.
\]
To check linearity, use the right actions, which come from the
second factors (\locpage{right-action}). In the two coordinates
they are \(\id_X\otimes r_Y\) and
\((r_Y\otimes\id_X)(\id_Y\otimes c_{X,A})\), respectively.
Naturality at \(r_Y\) and the hexagon give
\[
 c_{X,Y}(\id_X\otimes r_Y)
   =(r_Y\otimes\id_X)(\id_Y\otimes c_{X,A})(c_{X,Y}\otimes\id_A).
\]
Thus \(h^X_Y\) is right linear, hence also left linear since
\(m_Z=r_Z c_{Z,A}^{-1}\). It is natural, and its half-braiding
identity follows from the hexagon for \(c_{X,Y\otimes Z}\) after
precomposition with \(p_{X,Y\otimes_A Z}(\id_X\otimes\pi_{Y,Z})\).
At the unit it is the identity under the unit constraints.

The tensor comparison \(J^A\) of free induction satisfies
\[
 J^A_{X,X'}\pi_{F_A(X),F_A(X')}(j_X\otimes j_{X'})
 =j_{X\otimes X'}
\]
by the unit law \cite[proof of Theorem~2.59]{CKM}. To check that
\(J^A\) intertwines the half-braidings, use \(p\) twice to identify
\(F_A(X)\otimes_A F_A(X')\otimes_A Y\) with \(X\otimes X'\otimes Y\)
in \(\D\). In the target coordinate \(q_{Y,X\otimes X'}\)
the required equality is the other hexagon,
\[
 c_{X\otimes X',Y}
 = (c_{X,Y}\otimes\id_{X'})(\id_X\otimes c_{X',Y}).
\]
Likewise, on the free generators naturality at \(j_{X'}\) gives
\(J^A_{X',X}h^X_{F_A(X')}=F_A(c_{X,X'})J^A_{X,X'}\).
Thus we have a braided lift \(\widehat F_A\) with
\(U_{\rm cen}\widehat F_A=F_A\) as monoidal functors.

The lift is exact since \(A\otimes-\) is exact and the forgetful
functors for modules and for the center detect exactness. Indeed,
actions and half-braidings pass to kernels and cokernels by exactness
of tensor products, as does the condition of centralizing the marking.

By construction \(h^{\iota(S)}_{F_A(X)}h^X_S=\id\) for \(S\in\PP\).
\passage{center-product}Tensoring the two mutually centralizing images gives a braided functor
\[
 \Xi:\PP^{\rm rev}\boxtimes\D\longrightarrow\mathcal Z^l(\B),\qquad
 S\boxtimes X\longmapsto(\iota(S),h^{\iota(S)})\otimes_A\widehat F_A(X).
\]
On \((S\boxtimes X,T\boxtimes Y)\) the tensor comparison crosses
the two middle factors by \(h^X_T\), then uses the comparisons of
the two lifts. The hexagons give coherence and mutual centrality
gives braidedness.
As \(\PP\) is semisimple, the source is a direct sum of copies
of \(\D\) as an abelian category, one for each \(S_a\). On that
copy \(\Xi\) is the exact functor \(\widehat F_A\) followed by
tensoring with the marked line.

For \(a=[x]\), \(b=[y]\)
the monodromy of \(S_a,S_b\) in \(\PP^{\rm rev}\) is
\(\theta_a\theta_b/\theta_{a+b}=e^{-2\pi i(x,y)/p}\) by
\eqref{forms}. This is one for every \(b\) precisely when
\(x/p\in(Q^*)^*=Q\). Hence the centralizer of the first
factor in the source of \(\Xi\) is the copy of \(\D\) at \(a=0\). Since \(\D\) is nondegenerate,
so is the source. By \cite[Lemma~5.11]{SY}, \(\Xi\)
is fully faithful. For equality of Frobenius--Perron dimensions
we use \cite[Theorem~5.13 and Corollary~5.14(a)]{SY} in
\(\D^{\rm rev}\), whose local right modules form \(\PP^{\rm rev}\).
Thus \(\Xi\) is an equivalence \cite[Proposition~6.3.3]{EGNO}.
Its restriction to the copy \(a=0\) gives \eqref{eq:lattice-center}.
\end{proof}

\proofheading{2}{screening-extensions}{Screening extensions}
Every extension of lattice lines in \(\PP\) splits. To obtain a
nonsplit extension in \(\B\), we deform the fields on a direct sum
so that conformal rotation recovers the screening \(Q_i\).

Fix \(i\), write
\(g_i=[-\delta_i^\vee]\), and put \(y_i=e^{s_i}\in S_{g_i}\).
This is a primary vector of weight one. The split square-zero
extension \(U_i=A\ltimes S_{g_i}\) of
Section~\ref{sec:root-screenings} has field
\[
 Y_{U_i}((a,u),z)(b,v)=
 \bigl(Y_A(a,z)b,\ Y_{S_{g_i}}(a,z)v+\mathcal Y^r_{\delta_i}(u,z)b\bigr).
\]
Regard \(y_i\) as \((0,y_i)\) and extend \(Q_i=(y_i)_{(0)}\)
by zero on \(S_{g_i}\). Every mode of \(y_i\) maps \(U_i\) into
\(S_{g_i}\) and kills this ideal.

Replace \(a\) in \(Y_{U_i}(a,z)\) by \(\Delta(z)a\), where
\(\Delta(z)=\id+\sum_{n\ge0}c_n(z)(y_i)_{(n)}\) and \(c_0(z)=\log z\).
For associativity we need Li's identity
\cite[(3.2)]{LiTwistedPseudo}
\[
 \Delta(z)Y_{U_i}(a,x)b
   =Y_{U_i}(\Delta(z+x)a,x)\Delta(z)b .
\]
The product of two corrections vanishes, so we need
\([\Delta(z),Y_{U_i}(a,x)]=Y_{U_i}((\Delta(z+x)-\id)a,x)\).
By the mode commutator it suffices that
\[
 \sum_{n\ge j}\binom nj c_n(z)x^{n-j}=c_j(z+x)\qquad(j\ge0).
\]
At \(j=0\) this prescribes the Taylor coefficients of \(\log(z+x)\).
Differentiating \(j\) times in \(x\) and dividing by \(j!\)
gives all the other identities. This recovers Li's pseudo-endomorphism
\cite[Corollary~3.20]{LiTwistedPseudo},
\begin{equation}\label{eq:screening-deformation}
 \begin{aligned}
 \Delta_{y_i}(z)
 &=\exp\bigl((\log z)Q_i\bigr)
   \exp\!\left(\sum_{j\ge1}\frac{(-1)^{j-1}}j z^{-j}(y_i)_{(j)}\right)\\
 &=\id+(\log z)Q_i+\sum_{j\ge1}\frac{(-1)^{j-1}}j z^{-j}(y_i)_{(j)} .
 \end{aligned}
\end{equation}
Each sum is finite on a fixed vector.

Put \(\mathcal Y_i(a,z)=Y_{U_i}(\Delta_{y_i}(z)a,z)\), extending
\(Y_{U_i}\) linearly over \(\C[z^{-1},\log z]\). On \(W(p)\)
the logarithm disappears since \(Q_iW(p)=0\). The modes of
\(y_i\) commute and \(y_i\) is primary of weight one. Thus
\cite[Theorem~2.1]{AM} applied to the regular \(U_i\)-module
gives a weak \(W(p)\)-module \(E_i\) on \(U_i\) with fields
\(\mathcal Y_i|_{W(p)}\). By skew symmetry the singular part of
\(Y_{U_i}(y_i,z)\omega\) is \(z^{-2}y_i\), the two terms
involving \(z^{-1}L(-1)y_i\) cancelling. Hence
\[
 \Delta_{y_i}(z)\omega=\omega+z^{-1}y_i,\qquad
 L_{E_i}(n)=L_{U_i}(n)+(y_i)_{(n)} .
\]
As \(Q_i^2=0\) and \(Q_i\) commutes with \(L_{U_i}(0)\), we have
\((E_i)_{[d]}=(U_i)_d\). Hence \(E_i\in\D\), and \(E_i'\) and
\(U_i'\) are the same graded vector space.

To give \(E_i\) its \(A\)-action we now let \(a\) range over
all of \(A\), retaining the logarithm. Since \(Q_i^2=0\),
\cite[Theorem~9.1]{AM} gives a logarithmic intertwining operator
\(\mathcal Y_i\) of type \(\binom{E_i}{U_i|_{W(p)}\; E_i}\).
Its first input is undeformed, so we can restrict that input to
\(A\). At \(\log1=0\) we obtain
\(m_{E_i}:A\boxtimes_{W(p)}E_i\to E_i\), with the unit property
since \(\Delta_{y_i}(z)\one=\one\).

For associativity take \(0<z_0<z_2\), \(z_1=z_2+z_0\), with real
logarithms. For \(a,b\in A\), \(w\in E_i\) and \(w'\in E_i'\),
we have
\[
 \begin{aligned}
 \langle w',\mathcal Y_i(a,z_1)\mathcal Y_i(b,z_2)w\rangle
 &=\big\langle w',Y_{U_i}\big(Y_{U_i}(\Delta_{y_i}(z_1)a,z_0)
                        \Delta_{y_i}(z_2)b,z_2\big)w\big\rangle\\
 &=\big\langle w',\mathcal Y_i(Y_A(a,z_0)b,z_2)w\big\rangle .
 \end{aligned}
\]
The first equality is ordinary associativity
\cite[Corollary~2.42]{HLZI} for a finite sum of products with Laurent
and logarithmic coefficients. The second is Li's identity at
\(z=z_2,\ x=z_0\), where the Taylor series converge and
\(\log z_1=\log z_2+\log(1+z_0/z_2)\).
Since \(z_1>z_2>z_1-z_2>0\), \cite[Proposition~3.18]{CKM}
extends the equality to the branches required by
\cite[Proposition~3.46]{CKM}. Thus \(E_i\) belongs to \(\B\).

All corrections in \eqref{eq:screening-deformation} take values
in the square-zero ideal. Hence \(\mathcal Y_i(a,z)\) induces
the ordinary fields on the subspace \(S_{g_i}\) and the quotient
\(A\). Thus \(j_i(u)=(0,u)\) and \(\pi_i(a,u)=a\) are \(A\)-linear.
Since \(A\boxtimes_{W(p)}-\) is exact, kernels and cokernels in
\(\B\) are computed in \(\D\) with the induced actions
\cite[proof of Theorem~2.9 and Lemma~2.62]{CKM}. We obtain in \(\B\)
\begin{equation}\label{extseq}
 0\longrightarrow S_{g_i}\xrightarrow{\,j_i\,} E_i
 \xrightarrow{\,\pi_i\,} S_0\longrightarrow0,\qquad S_0=V_L .
\end{equation}

Since \(U_i\) is integrally graded and \(Q_i^2=0\), we have
\[
 \vartheta^{\rm VOA}_{E_i}=\id_{E_i}+2\pi i\,j_iQ_i\pi_i,\qquad
 L_{E_i}(-1)\one_{U_i}=j_i(y_i).
\]
Here \(Q_i:A\to S_{g_i}\) is \(W(p)\)-linear by the zero-mode
commutator. It is nonzero since
\(Q_i s_i(-1)\one=-(s_i,s_i)e^{s_i}\) by \eqref{eq:screening-field}.
Thus rotation is trivial on both ends of \eqref{extseq} and
nontrivial on \(E_i\). The sequence does not split even in \(\D\),
so \(E_i\) cannot be local. We use rotation first to prove
generation. In Lemma~\ref{screeningextbasis} the second formula,
applied to the weight-zero lift \(\one_{U_i}\) of \(\one\),
will distinguish the extension classes.

\Needspace{6\baselineskip}
\begin{proposition}\label[proposition]{gen}%
\resultbookmark{2}{Proposition}
The lattice lines \(S_a\), \(a\in\Gamma\), and the extensions \(E_i\)
in \eqref{extseq} generate \(\B\) under finite direct sums, subquotients,
tensor products and duals. Each \(S_a\) is simple, and every simple object
of \(\B\) is isomorphic to \(S_a\) for a unique \(a\in\Gamma\).
\end{proposition}
\begin{proof}
Let \(\mathcal T\) be the tensor subcategory generated as in the
statement \cite[Section~2.1]{Gal}. It contains \(\PP\), since every
local module is a sum of lattice lines. By the Galois correspondence
\cite[Theorem~4.12 and Lemma~4.4]{Gal} for the simple commutative
algebra \(A\) in \(\D^{\rm rev}\), there is a unital subalgebra
\(j:\widetilde W\hookrightarrow A\) such that
\[
 X\in\mathcal T\quad\Longleftrightarrow\quad
 X|_{\widetilde W}\ \text{is local}.
\]
Indeed, for restricted left action \(m\) the right action is
\(m c_{X,\widetilde W}\), so right locality in \(\D^{\rm rev}\)
reads \(m c_{\widetilde W,X}^{-1}=m c_{X,\widetilde W}\).

For \(X=E_i\) we claim that
\[
 E_i|_{\widetilde W}\ \text{is local}
    \quad\Longleftrightarrow\quad Q_i j=0 .
\]
Since \(\widetilde W\subseteq A\) has trivial rotation, locality
amounts by Section~\ref{sec:tensor-local} to
\(\widetilde W\)-linearity of \(j_iQ_i\pi_i\). The outer two
maps are already linear. Cancel the monomorphism \(j_i\) and the
epimorphism \(\id_{\widetilde W}\otimes\pi_i\) in the action
identity. Writing \(\otimes=\boxtimes_{W(p)}\), we are left with
\(\widetilde W\)-linearity of \(Q_i\),
\[
 Q_i\mu_A(j\otimes\id_A)=m_{S_{g_i}}(j\otimes Q_i).
\]
Inserting the unit of \(A\) gives \(Q_i j=0\), since \(Q_i\)
kills \(W(p)\). Conversely, if \(Q_i j=0\), the zero-mode
commutator on \locpage{screening-derivation} gives
\[
 Q_iY_A(j(u),z)b=Y_{S_{g_i}}(j(u),z)Q_i b
        \qquad(u\in\widetilde W,\ b\in A).
\]
This is the required identity of actions by the universal
property of the \(P(1)\)-product.

As all \(E_i\) belong to \(\mathcal T\), we obtain
\[
 W(p)\subseteq j(\widetilde W)\subseteq
         \bigcap_i\ker_{V_L} Q_i=W(p),
\]
the first inclusion coming from the unit. Hence \(\widetilde W\)
is the tensor unit, over which every module is local. This proves
\(\mathcal T=\B\).

Tensoring by \(S_a\) is an autoequivalence of \(\B\) carrying the
simple unit to \(S_a\). These simples are pairwise nonisomorphic,
since \(\PP\) is full in \(\B\).

\passage{short-generators}Every object of \(\B\) is a subquotient
of a finite sum of tensor products of the lines, the \(E_i\)
and their iterated duals. Indeed, this class is closed under tensor
products by exactness in both variables, and under duals since
duality is exact and reverses tensor products
\cite[Propositions~4.2.1 and~4.2.9]{EGNO}. Thus the factors in
these tensor products can all be taken of length at most two.

Each factor has a filtration by lines, by \eqref{extseq} and
\(S_a^*\cong S_{-a}\). If \(X,Y\) have such filtrations, tensor
the filtration of \(X\) with \(Y\) and refine each quotient
\(S_b\otimes_A Y\) using the filtration of \(Y\). This gives
one factor \(S_{b+c}\) for each pair of occurrences of
\(S_b,S_c\). By Jordan--H\"older \cite[Theorem~1.5.4]{EGNO},
only lines can occur in a subquotient of a sum of these products.
This proves the assertion on simples, and for all \(X,Y\in\B\)
we have the multiplicity formula
\begin{equation}\label{eq:multiplicities}
 [X\otimes_A Y:S_a]=\sum_{b+c=a}[X:S_b][Y:S_c].\qedhere
\end{equation}
\end{proof}

\proofheading{2}{screening-scaling}{Scaling the screenings}
Fix \(t>1\). We shall separate the radical layers of a projective
cover by scaling all the extension classes \([E_i]\) by \(t\).
To do this with a single character, recall that the screening
momenta are \(-\delta_i^\vee/\sqrt p\).

On every lattice module let \(\mathsf D_t\) act on
\(\mathcal H_v\), \(v\in L^*\), by the character
\[
 \chi_t(v)=t^{(-\sqrt p\,\rho_R,v)} .
\]
Choose lattice intertwiners \(\mathcal I_{a,b}\) realizing fusion
of \(S_a,S_b\), normalized by the unit constraints when one label is
zero. In particular \(\mathcal I_{0,b}=Y_{S_b}\). Since intertwining
operators add momenta,
\[
 \mathsf D_t\mathcal I_{a,b}(u,z)w
   =\mathcal I_{a,b}(\mathsf D_tu,z)\mathsf D_tw .
\]
Thus \(\mathsf D_t|_A\) is a conformal automorphism, as \(\one,\omega\)
have momentum zero. Our choice of character gives
\[
 \chi_t(s_i)=t^{(\rho_R,\delta_i^\vee)}=t,\qquad
 \mathsf D_t Q_i=t Q_i\mathsf D_t .
\]
In particular \(\mathsf D_t\) preserves \(W(p)\).

For \(X\in\D\) let \(T_tX\) be the pullback along \(\mathsf D_t^{-1}\),
so \(Y_{T_tX}(v,z)=Y_X(\mathsf D_t^{-1}v,z)\). The functor is the
identity on underlying linear maps and fixes all Virasoro modes.
Simultaneous pullback of the three modules preserves the space of
\(P(z)\)-intertwining maps, since the Jacobi identity at \(v\) becomes
the old one at \(\mathsf D_t^{-1}v\) and the weight completions are
unchanged \cite[Definition~4.2]{HLZIII}. For
\(\otimes=\boxtimes_{W(p)}\) this gives
\[
 J^{t,\D}_{X,Y}:T_tX\otimes T_tY\xrightarrow{\sim}T_t(X\otimes Y),
 \qquad
 \overline{J^{t,\D}_{X,Y}}(x\boxtimes_{P(1)}y)
       =x\boxtimes_{P(1)}y ,
\]
with the respective actions understood. The unit comparison is
\(\mathsf D_t^{-1}|_{W(p)}\). The corresponding intertwining operators
on any fixed branch are unchanged, so products, iterates and parallel
transport give the same associativity and braiding diagrams before
and after pullback \cite[Proposition~4.8]{HLZIII},
\cite[Sections~12.2--12.3]{HLZVIII}. This makes \(T_t\) a braided
tensor autoequivalence of \(\D\).

The identity for \(\mathcal I_{0,0}\) makes
\(\lambda_0=\mathsf D_t|_A:T_tA\to A\) an algebra isomorphism,
by specialization at \(\log1=0\). We use the same notation \(T_t\)
for the induced autoequivalence of \(\B\). Its left and right actions
are
\[
 \begin{aligned}
 m_{T_tM}&=T_t(m_M)J^{t,\D}_{A,M}(\lambda_0^{-1}\otimes\id),\\
 r_{T_tM}&=T_t(r_M)J^{t,\D}_{M,A}(\id\otimes\lambda_0^{-1}),
 \end{aligned}
\]
the second formula following by braidedness. In terms of the field
of \(m_M\), this replaces \(\mathcal Y_M(u,z)\) by
\(\mathcal Y_M(\mathsf D_t^{-1}u,z)\).
These actions identify the two arrows defining
\(T_tM\otimes_A T_tN\) with the images of those for \(M\otimes_A N\).
Preservation of coequalizers therefore gives
\[
 \begin{aligned}
 J^t_{M,N}&:T_tM\otimes_A T_tN\xrightarrow{\sim}T_t(M\otimes_A N),\\
 J^t_{M,N}\pi_{T_tM,T_tN}&=T_t(\pi_{M,N})J^{t,\D}_{M,N},
 \qquad J^t_0=\lambda_0^{-1}.
 \end{aligned}
\]
Coherence follows from the diagrams in \(\D\) by precomposing with
the quotient maps. Inverse pullback with the inverse algebra
identification undoes the construction.

To act on extension classes we must identify both ends of
\eqref{extseq} with their pullbacks. In fact all
\(\lambda_a=\mathsf D_t|_{S_a}:T_tS_a\to S_a\) are \(A\)-linear
by the identity for \(\mathcal I_{0,a}\). Let
\(\mu_{a,b}:S_a\otimes_A S_b\xrightarrow{\sim}S_{a+b}\)
be the product corresponding under \(\mathsf K\) to
\(\mathcal I_{a,b}\) at \(\log1=0\). The same identity for
\(\mathcal I_{a,b}\) says
\[
 \lambda_{a+b}T_t(\mu_{a,b})J^t_{S_a,S_b}
   =\mu_{a,b}(\lambda_a\otimes_A\lambda_b).
\]
By additivity the \(\lambda_a\) extend uniquely to a natural
isomorphism \(\lambda:T_t\iota\to\iota\) on \(\PP\), since all
maps between lattice lines are scalars or zero. The product and
unit identities make \(\lambda\) monoidal.

\passage{marked-dilation}We also need this identification to preserve the marking. For
\(S\in\PP\) and \(Y\in\B\), writing \(h_Y=h^{\iota(S)}_Y\), we have
\[
 (\id_{T_tY}\otimes_A\lambda_S)(J^t_{Y,S})^{-1}T_t(h_Y)J^t_{S,Y}
 =h_{T_tY}(\lambda_S\otimes_A\id_{T_tY}).
\]
Indeed, before identifying \(T_t S\) with \(S\), both
\(T_t(h_Y)J^t_{S,Y}\) and \(J^t_{Y,S}h^{\iota(T_t S)}_{T_tY}\)
give \(T_t(\pi_{Y,S})J^{t,\D}_{Y,S}c_{T_tY,T_tS}^{-1}\) after
precomposition with \(\pi_{T_tS,T_tY}\), by
\eqref{eq:marked-crossing}. Cancel this epimorphism and use
naturality at \(\lambda_S\).

In \(\operatorname{Ext}^1_\B(X,Y)\) we fix the quotient \(X\) and the subobject \(Y\).

\Needspace{4\baselineskip}
\begin{lemma}\label[lemma]{screeningextbasis}%
\resultbookmark{2}{Lemma}
For \(a\in\Gamma\), the classes \([E_i]\) of the extensions \eqref{extseq}
with \(g_i=a\) form a basis of \(\operatorname{Ext}^1_{\B}(S_0,S_a)\).
With the quotient identified by \(\lambda_0\) and the subobject by
\(\lambda_a\), the induced action satisfies \(T_t[\xi]=t[\xi]\) on this space.
\end{lemma}
\begin{proof}
Consider an extension
\[
 \xi:\quad 0\longrightarrow S_a\xrightarrow{j}E
                  \xrightarrow{\pi}S_0\longrightarrow0 .
\]
We will read off its class from \(L_E(-1)\) on a lift of \(\one\).
We first restrict the possible labels \(a\).

Each \(\delta_i\) is primitive in \(Q\), being Weyl-conjugate to a
simple root of \(\Phi\). Thus \(\delta_i^\vee/p=\delta_i/N_i\notin Q\)
as \(N_i\ge2\), so \(g_i\ne0\). For \(a=0\) the assertion follows
from \(\operatorname{Ext}^1_\B(\one,\one)=0\) in characteristic zero
\cite[Theorem~2.17]{EO}.

Put \(H=\langle g_i\rangle=Q_R^\vee/pQ\subseteq\Gamma\) and write
\(\operatorname{supp}X=\{b:[X:S_b]>0\}\), where \([X:S_b]\) denotes
composition multiplicity. All terms in the multiplicity formula
\eqref{eq:multiplicities} are nonnegative, so
\[
 \operatorname{supp}(X\otimes_A Y)=
 \operatorname{supp}X+\operatorname{supp}Y,\qquad
 \operatorname{supp}(X^*)=-\operatorname{supp}X.
\]
Every object of \(\B\) is a direct sum of objects supported on
individual cosets of \(H\). Indeed, each generator in
Proposition~\ref{gen} is supported on one coset, and the same holds
for tensor products of the generators and their duals. To pass to
subquotients, suppose \(X,Y\)
have disjoint supports and \(U\subseteq X\oplus Y\). The quotient
\[
 U\big/\big((U\cap X)\oplus(U\cap Y)\big)
\]
embeds by projection in both \(X/(U\cap X)\) and \(Y/(U\cap Y)\),
so it is zero. Thus subobjects split along the cosets, and so
do quotients.

If \(a\notin H\), the summand of \(E\) supported on \(H\) maps
isomorphically to \(S_0\), so \(\xi\) splits. We may therefore
assume \(0\ne a\in H\). Since \(pQ\subseteq Q_R^\vee\), every momentum \(u\) of
\(S_a\) satisfies \(-\sqrt p\,u\in Q_R^\vee\setminus\{0\}\).

\proofheading{3}{boundary-map}{The boundary map}
Since \(S_0=F_A(W(p))\), a section of \(\pi\) in \(\B\)
amounts by adjunction to a lift of \(W(p)\hookrightarrow S_0\)
to \(U_AE\). By the vacuum-like vector criterion
(\locpage{vacuum-map}) we need a lift of \(\one\) killed by
translation.

Write \(D=L(-1)\) on each module. Take \(w\in E_{[0]}\) with
\(\pi(w)=\one\). Such a lift exists since forgetting the action
and taking generalized weight spaces are exact
\cite[Lemma~2.62]{CKM}. Now \(Dw\) projects to zero and has
generalized weight one. Thus \(Dw=j(c)\) for a unique
\(c\in(S_a)_1\), giving a linear map
\[
 \partial_a:\operatorname{Ext}^1_\B(S_0,S_a)
   \longrightarrow (S_a)_1/L_{S_a}(-1)(S_a)_0,\qquad
 [\xi]\longmapsto[c].
\]
Indeed, replacing \(w\) by \(w+j(v)\) adds \(Dv\) to \(c\),
and equivalent extensions give the same class. In a Baer sum
the pair of lifts in the pullback maps to a lift in the pushout
with boundary \(c_1+c_2\). Pushing out along \(b\,\id_{S_a}\)
multiplies \(c\) by \(b\).

If \([c]=0\), we can therefore choose \(w\) with \(Dw=0\).
Then \(v\mapsto v_{(-1)}w\) is a \(W(p)\)-module map whose
composite with \(U_A\pi\) is the unit \(\eta_A\). Its adjoint
splits \(\pi\), so \(\partial_a\) is injective.

In \(T_t[\xi]\) the maps at the endpoints are
\(j_t=T_t(j)\lambda_a^{-1}\) and \(\pi_t=\lambda_0T_t(\pi)\).
The same \(w\) lifts \(\one\) because \(\lambda_0\one=\one\).
The Virasoro modes are unchanged, so
\[
 L_{T_tE}(-1)w=j_t(\lambda_a c),\qquad
 \partial_a(T_t[\xi])=[\lambda_a c].
\]
Here \(\lambda_a\) commutes with translation on the underlying
vector space. For \eqref{extseq} take \(w=\one_{U_i}\), so that
\(L_{E_i}(-1)w=j_i(e^{s_i})\). As \(\chi_t(s_i)=t\), we obtain
\[
 \partial_{g_i}[E_i]=[e^{s_i}],\qquad T_t[E_i]=t[E_i].
\]

\Needspace{7\baselineskip}
\proofheading{3}{possible-momenta}{The zero mode of a boundary}
For \(c\in(S_a)_1\) the right unit formula of
Section~\ref{sec:root-screenings} gives
\[
 c_{(0)}b=-\Res_z e^{-zD}Y_{S_a}(b,z)c\qquad (b\in V_L),
\]
with the sign coming from \(z\mapsto-z\). This depends only on
\([c]\), since \(Dc'\) gives a derivative.
For \(0\ne a\in H\) we claim that
\[
 \bigoplus_{i:g_i=a}\C[e^{s_i}]
 \ \subseteq\ \operatorname{im}\partial_a
 \ \subseteq\ \{[c]:c_{(0)}e^{v_i}=0\text{ for all }i\},
\]
with equality throughout. Here the \(v_i\) are the multiples of
the fundamental weights in \eqref{eq:oscillator-coordinates}.

The first inclusion follows from \eqref{extseq}. At momentum
\(s_i\) the ground weight is one, so \((\mathcal H_{s_i})_1=\C e^{s_i}\)
and \((\mathcal H_{s_i})_0=0\). Since \(D\) preserves momentum,
these lines survive independently in the quotient. In particular
the two screenings in type \(B_2\) at \(p=2\) give distinct
momenta in the same \(S_a\).

For the second inclusion take \(j(c)=Dw\). For \(b\in W(p)\)
the translation commutator gives
\[
 j\bigl(e^{-zD}Y_{S_a}(b,z)c\bigr)
       =-\partial_z\bigl(e^{-zD}Y_E(b,z)w\bigr).
\]
Lower truncation makes the products well defined. Taking residues,
we get \(c_{(0)}b=0\) for all \(b\in W(p)\), in particular for
\(b=e^{v_i}\).

It remains to see why these particular tests suffice. Assume
\(c_{(0)}e^{v_i}=0\) for every \(i\). Only \(S_a\) needs to be
decomposed by momentum. For a nonzero component \(c_u=Pe^u\)
write
\[
 \gamma=-\sqrt p\,u=\sum_i n_i\delta_i^\vee\in Q_R^\vee\setminus\{0\}.
\]
By \eqref{eq:oscillator-coordinates}, \((u,v_i)=m_R n_i\).
If all \(n_i\ge0\), then \(N_i\ge2\) and \(\wt c_u=1\) give
\[
 \frac12\sum_i n_i
 <\frac{\|\gamma\|^2}{2p}+
   \sum_i\left(1-\frac1{N_i}\right)n_i
 =h(u)\le1 .
\]
Since \(\gamma\ne0\), we get \(\sum_i n_i=1\). Thus
\(c_u\in\C e^{s_i}\) for some \(i\) with \(g_i=a\).

Suppose now that \(n_i<0\). Put \(v=v_i\) and \((u,v)=-m\).
By \eqref{eq:lattice-exponential}, \(Y_{S_a}(e^v,z)c_u\) has
a pole of order at least \(m\ge1\). Only \(c_u\) contributes
at momentum \(u+v\), so
\((c_u)_{(0)}e^v=0\). To see that this forces \(c_u\in D(\mathcal H_u)_0\),
first remove the creation factor using
\[
 e^{-zD} E_v^-(z)e_v=e_v e^{-zD}.
\]
Indeed, \(De^t=t(-1)e^t\) gives \([D,e_v]=v(-1)e_v\)
on ground vectors. This holds throughout \(S_a\), since
\([D,y(-n)]=ny(-n-1)\) and \(e_v\) commutes with the negative
modes. Hence
\[
 [D,E_v^-(z)e_v]
   =\left(v(-1)+\sum_{n\ge1}v(-n-1)z^n\right) E_v^-(z)e_v
   =\partial_z(E_v^-(z)e_v),
\]
so \(e^{-zD}E_v^-(z)e_v e^{zD}\) is constant with value \(e_v\).

Cancelling \(e_v\) in the vanishing residue now gives
\[
 \begin{aligned}
 0&=\Res_z z^{-m}e^{-zD}\bigl(P_v(z^{-1})e^u\bigr)\\
  &=(-D)^{m-1}\left(\frac{c_u}{(m-1)!}
     +\sum_{j\ge1}\frac{(-D)^j}{(m+j-1)!}\bigl(P_{v,j}e^u\bigr)\right).
 \end{aligned}
\]
Here \(D\) is injective on \(S_a\). Otherwise the vacuum-like
vector criterion (\locpage{vacuum-map}), applied now to \(V_L\),
would give a nonzero module map \(S_0\to S_a\), contrary to \(a\ne0\).
Thus the expression in parentheses vanishes. Each \(P_{v,j}e^u\)
has weight \(1-j\) when nonzero, so \(c_u\in D(\mathcal H_u)_0\).

This proves equality throughout. By injectivity of \(\partial_a\),
the \([E_i]\) with \(g_i=a\) form a basis, and on each of them
\(T_t\) acts by \(t\).
\end{proof}

\section{Reconstruction of the negative Borel}

We seek a tensor functor \(F:\B\to\PP\) which is the identity
on lattice lines up to isomorphism. By exactness \(FX\) must
contain \(S_a\) with multiplicity \([X:S_a]\). Projective covers
give these multiplicities functorially. By \eqref{eq:multiplicities}
we will then have \(FX\otimes_A FY\cong F(X\otimes_A Y)\) for
each pair \(X,Y\). We have to choose the isomorphisms naturally
and prove coherence.

Choose projective covers \(p_a:P_a\twoheadrightarrow S_a\) in \(\B\)
\cite[Sections~1.6 and~1.8]{EGNO}. Their heads are the \(S_a\), so
\(\Hom_\B(P_a,S_b)\) is spanned by \(p_a\) for \(a=b\) and zero
otherwise. Exactness along a composition series gives
\[
 \dim\Hom_\B(P_a,X)=[X:S_a].
\]
By Proposition~\ref{gen} these multiplicities detect every nonzero
object, hence also the image of every nonzero morphism.
Thus \(P=\bigoplus_a P_a\) is a projective generator. We use the
linear equivalence
\[
 \B\simeq\Lambda\text{-}\mathrm{mod},\qquad
 X\longmapsto\Hom_\B(P,X),\qquad \Lambda=\End_\B(P)^{\rm op}
\]
of \cite[Section~1.8]{EGNO}, with left action \(z\cdot f=f\circ z\).

Write \(i_a,r_a\) for the summand inclusions and projections of \(P\)
and \(\mathbf e_a=i_a r_a\). In this model \(P_a\) is
\(\Lambda\mathbf e_a\), and the simple \(S_b\) is spanned by
\(\eta_b=p_b r_b\) with \(\mathbf e_a\eta_b=\delta_{ab}\eta_b\).
The joint action on the simples identifies
\[
 \Lambda/J\cong D:=\bigoplus_{a\in\Gamma}\C\mathbf e_a
               \cong\C^\Gamma,\qquad J=\operatorname{rad}\Lambda .
\]
Indeed, the kernel is the common annihilator of the simples and the
orthogonal idempotents lift the coordinate functions. Thus \(D\)
is also a subalgebra of \(\Lambda\).

As linear categories we identify \(D\)-modules with \(\PP\) by
sending \(V\) to
\(\bigoplus_a(\mathbf e_a V)\otimes_\C S_a\), using the indicated
vector spaces as multiplicity spaces. Restriction of scalars becomes
the exact faithful functor
\[
 F:\B\longrightarrow\PP,\qquad
 F(X)=\bigoplus_a\Hom_\B(P_a,X)\otimes_\C S_a .
\]
For \(Y\in\PP\) every map \(P_a\to\iota Y\) factors uniquely through
\(p_a\). Evaluation therefore gives
\[
 \epsilon_Y:F(\iota Y)\xrightarrow{\sim}Y,\qquad
 (g p_a)\otimes s\longmapsto g(s).
\]

For instance \(F\) splits \eqref{extseq}, with
\(F(E_i)\cong S_{g_i}\oplus S_0\). The splitting is unique since
\(g_i\ne0\). Thus the two independent extensions in type \(B_2\)
at \(p=2\) give isomorphic sequences under \(F\).

We shall use the action of \(T_t\) on the extension classes to
fix the tensor comparisons. Since \(T_t\) preserves projective
covers, choose isomorphisms
\(\varphi_a:T_tP_a\xrightarrow{\sim}P_a\) lifting \(\lambda_a\),
so \(p_a\varphi_a=\lambda_a T_t(p_a)\). Write
\(\varphi=\bigoplus_a\varphi_a\). We obtain a natural isomorphism
and an algebra automorphism
\[
 \begin{aligned}
 \tau_X:F(X)&\xrightarrow{\sim}F(T_tX),
 & f\otimes s&\longmapsto(T_t(f)\varphi_a^{-1})\otimes s,\\
 \alpha:\Lambda&\xrightarrow{\sim}\Lambda,
 & z&\longmapsto\varphi T_t(z)\varphi^{-1}.
 \end{aligned}
\]
Here \(\alpha\) fixes \(D\) pointwise. On the multiplicity spaces,
\[
 \tau_X(z\cdot f)=\alpha(z)\cdot\tau_X(f),\qquad
 F(\lambda_a)\tau_{S_a}=\id_{F(S_a)} .
\]
The second identity follows by evaluating on \(p_a\). By additivity
and naturality it holds with \(\lambda_Y\) for all \(Y\in\PP\).

\Needspace{4\baselineskip}
\begin{proposition}\label[proposition]{prop:tensor-retraction}%
\resultbookmark{2}{Proposition}
The functor \(F\) admits a strong monoidal structure with comparisons
\(J^F_{X,Y}:FX\otimes_A FY\xrightarrow{\sim}F(X\otimes_A Y)\) and
\(J^F_0:S_0\xrightarrow{\sim}F(S_0)\) for which evaluation
\(\epsilon:F\iota\xrightarrow{\sim}\id_{\PP}\) and
\(\tau:F\xrightarrow{\sim}FT_t\) are monoidal natural isomorphisms.
We suppress the inclusion \(\iota\) on local inputs of \(F\) and \(J^F\).
For each lattice line \(S=S_a\) and \(X\in\B\), the marked crossing satisfies
\[
 (\id_{FX}\otimes_A\epsilon_S)(J^F_{X,S})^{-1}F(h^{\iota(S)}_X)
 J^F_{S,X}(\epsilon_S^{-1}\otimes_A\id_{FX})=(c^{\PP}_{FX,S})^{-1}.
\]
\end{proposition}
\begin{proof}
Evaluation prescribes \(J^F\) on pairs of lattice lines.
To extend it to all pairs we lift along projective covers.
We use the scaling of the screening classes to make the lift unique.

\proofheading{3}{radical-layers}{The radical layers}
In the linear model the cover sequence is
\(0\to J\mathbf e_a\to\Lambda\mathbf e_a\to S_a\to0\).
Every map \(\Lambda\mathbf e_a\to S_b\) kills \(J\mathbf e_a\),
and every map \(J\mathbf e_a\to S_b\) kills \(J^2\mathbf e_a\).
Thus the connecting map gives a perfect pairing
\begin{equation}\label{eq:cover-pairing}
 \mathbf e_b(J/J^2)\mathbf e_a\cong\operatorname{Ext}^1_\B(S_a,S_b)^* .
\end{equation}
Indeed, \(\operatorname{Ext}^1_\B(S_a,S_b)\) is identified with
\(\Hom_\Lambda((J/J^2)\mathbf e_a,S_b)\), and a map to
\(S_b=\C\eta_b\) is a linear functional on the \(\mathbf e_b\)-component.

To track the direction of the action, write
\(\xi:0\to S_b\xrightarrow{j}E\xrightarrow{\pi}S_a\to0\).
Choose \(w_a\in\mathbf e_a E\) lifting \(\eta_a\) and put
\(v_b=j(\eta_b)\). Lifting \(p_a\) through \(\pi\) by
\(\mathbf e_a\mapsto w_a\) gives the functional \(\ell_{[\xi]}\)
in the preceding identification. \passage{extension-functional}Explicitly,
\[
 z w_a=\ell_{[\xi]}(\bar z)v_b
 \quad(z\in\mathbf e_b J\mathbf e_a,\ \bar z=z+J^2).
\]
This is independent of the lift because \(J\) kills both endpoints
and \(J^2 E=0\). Under the endpoint identifications \(\lambda_a,\lambda_b\)
the corresponding vectors for \(T_t[\xi]\) are
\(\tau_E(w_a),\tau_E(v_b)\), by naturality and
\(F(\lambda_d)\tau_{S_d}=\id\). Consequently
\[
 z\,\tau_E(w_a)=\tau_E(\alpha^{-1}(z)w_a),\qquad
 \ell_{T_t[\xi]}=\ell_{[\xi]}\circ\operatorname{gr}_1(\alpha)^{-1},
\]
where \(\operatorname{gr}_m\) refers to \(J^m/J^{m+1}\).

To apply Lemma~\ref{screeningextbasis}, tensor on the right by
\(S_{-a}\), using \(\mu_{a,-a}\) and \(\mu_{b,-a}\) at the endpoints.
The resulting identification with
\(\operatorname{Ext}^1_\B(S_0,S_{b-a})\) intertwines \(T_t\), since
\[
 T_t(X\otimes_A S_{-a})
 \xrightarrow{(J^t_{X,S_{-a}})^{-1}} T_t X\otimes_A T_t S_{-a}
 \xrightarrow{\id\otimes_A\lambda_{-a}} T_t X\otimes_A S_{-a}
\]
respects both endpoint products by monoidality of \(\lambda\).
Hence \(T_t[\xi]=t[\xi]\) for all \(a,b\). By \eqref{eq:cover-pairing}
the functionals \(\ell_{[\xi]}\) exhaust the dual of each block,
so \(\operatorname{gr}_1(\alpha)=t^{-1}\id\).
Multiplication maps \((J/J^2)^{\otimes_D m}\) onto \(J^m/J^{m+1}\)
for \(m\ge1\), since products span and a factor in \(J^2\) raises
the filtration. Together with \(\alpha|_D=\id\) this gives
\begin{equation}\label{eq:radical-layers}
 \operatorname{gr}_m(\alpha)=t^{-m}\id_{J^m/J^{m+1}}
 \qquad(m\ge0,\ J^0=\Lambda).
\end{equation}

\proofheading{3}{equivariant-lifting}{Equivariant lifting}
By \eqref{eq:multiplicities} the source and target of \(J^F_{X,Y}\)
have the same multiplicities. We lift evaluation in two variables
and use uniqueness in three to prove associativity.

Let \(G:\B^n\to\PP\) be multilinear and exact in each variable,
with a natural isomorphism
\[
 d_{\boldsymbol X}:G(\boldsymbol X)\xrightarrow{\sim}
                     G(T_t\boldsymbol X)
\]
where \(T_t\) acts on all entries. For
\(\boldsymbol a=(a_1,\ldots,a_n)\) write
\(\boldsymbol S=(S_{a_j})_j\), \(\boldsymbol P=(P_{a_j})_j\),
and similarly \(\boldsymbol p,\boldsymbol\lambda,\boldsymbol\varphi\).
Assume \(G(\boldsymbol\lambda)d_{\boldsymbol S}=\id\), which
by additivity gives the same normalization on all local tuples.

For two such functors \(G,G'\), any family of maps
\(G(\boldsymbol S)\to G'(\boldsymbol S)\) in \(\PP\) extends
uniquely to a natural transformation \(a:G\to G'\) satisfying
\[
 d'_{\boldsymbol X}a_{\boldsymbol X}=a_{T_t\boldsymbol X}d_{\boldsymbol X}.
\]
To prove this, put
\(C=G(\boldsymbol\varphi)d_{\boldsymbol P}\in\End_\PP G(\boldsymbol P)\).
Since \(p_a\varphi_a=\lambda_a T_t(p_a)\), normalization gives
\(G(\boldsymbol p)C=G(\boldsymbol p)\). We claim that
\[
 G(\boldsymbol p):\ker(1-C)\xrightarrow{\sim}G(\boldsymbol S).
\]

Filter \(G(\boldsymbol P)\) by total radical degree. Put
\(D_{a,m}=J^mP_a/J^{m+1}P_a\) and
\[
 E^m=\sum_{m_1+\cdots+m_n=m}
        G(J^{m_1}P_{a_1},\ldots,J^{m_n}P_{a_n}).
\]
Increasing any \(m_j\) by one gives zero in \(E^m/E^{m+1}\).
By exactness in each variable we obtain an epimorphism
\[
 \bigoplus_{\sum m_j=m}G(D_{a_1,m_1},\ldots,D_{a_n,m_n})
      \longrightarrow E^m/E^{m+1}.
\]
On either side the lengths sum to the length of \(G(\boldsymbol P)\),
on the left by exactness in one variable at a time and on the right
by the filtration. Thus each epimorphism is an isomorphism.
In degree zero its inverse is induced by \(G(\boldsymbol p)\).

The isomorphism \(\varphi_a\) identifies \(T_t(J^mP_a)\) with
\(J^mP_a\), since equivalences preserve radicals. On each layer
\[
 \operatorname{gr}_m(\varphi_a)=t^{-m}\lambda_{D_{a,m}}:
        T_tD_{a,m}\longrightarrow D_{a,m}.
\]
Indeed, \(F(\varphi_a)\tau_{P_a}\) sends \(f:P\to P_a\) to
\(\varphi_a T_t(f)\varphi^{-1}\), the restriction of \(\alpha\)
to \(\Lambda\mathbf e_a\). Apply \(F\) to the proposed equality
and precompose with \(\tau_{D_{a,m}}\). Both sides give
\(t^{-m}\id\) by \eqref{eq:radical-layers} and normalization on
the semisimple object \(D_{a,m}\). Now use faithfulness of \(F\).

By naturality of \(d\), \(C\) preserves the filtration. On the
summand for \(\boldsymbol D=(D_{a_j,m_j})_j\) it induces
\[
 G\bigl((t^{-m_j}\lambda_{D_{a_j,m_j}})_j\bigr)d_{\boldsymbol D}
   =t^{-m}\id_{G(\boldsymbol D)}
\]
by multilinearity and normalization on local tuples.

\passage{split-filtration}We use the following observation here and again in
Proposition~\ref{borelresult}. If \(b\) preserves a finite filtration
\(E=E^0\supseteq\cdots\supseteq E^{d+1}=0\) and acts on its layers
by pairwise distinct scalars \(\lambda_m\), then
\[
 E^m=\bigoplus_{j\ge m}\ker(b-\lambda_j\id),\qquad
 \ker(b-\lambda_m\id)\xrightarrow{\sim}E^m/E^{m+1}.
\]
Indeed, on each multiplicity space \(\prod_{j=0}^d(b-\lambda_j\id)\)
vanishes. Thus \(b\) is diagonalizable, and an eigenvector in
\(E^j\setminus E^{j+1}\) has eigenvalue \(\lambda_j\).

For \(C\) the scalars \(t^{-m}\) are distinct since \(t>1\).
At \(m=0\) we obtain the claimed isomorphism. Its inverse is the
unique section \(s_{\boldsymbol a}\) of \(G(\boldsymbol p)\) with
\(Cs_{\boldsymbol a}=s_{\boldsymbol a}\).

These sections give a natural isomorphism
\[
 G(\iota F\boldsymbol X)
  \cong\bigoplus_{\boldsymbol a}
 \left(\bigotimes_{j=1}^n\Hom_\B(P_{a_j},X_j)\right)
     \otimes_\C G(\boldsymbol S)
  \xrightarrow{\sim}G(\boldsymbol X).
\]
The first identification is multilinearity. On the summand for
\(\boldsymbol a\) the last arrow acts on \(G(\boldsymbol S)\) by
\(G(\boldsymbol f)s_{\boldsymbol a}\) for each \(\bigotimes_j f_j\). On a tuple of lines
this is evaluation, since only \(\boldsymbol p\) contributes. Exactness and induction on length in
each variable give invertibility on all tuples. Moreover
\[
 d_{\boldsymbol X}G(\boldsymbol f)s_{\boldsymbol a}
   =G(T_t\boldsymbol f)d_{\boldsymbol P}s_{\boldsymbol a}
   =G(T_t\boldsymbol f\,\boldsymbol\varphi^{-1})s_{\boldsymbol a}.
\]
This is equivariance for \(G(\iota\tau_{\boldsymbol X})\) on
the source, since \(\tau\) takes \(\boldsymbol f\) to
\(T_t\boldsymbol f\,\boldsymbol\varphi^{-1}\) on multiplicity spaces.
Conversely, taking \(\boldsymbol f=\id_{\boldsymbol P}\) forces
the section to be fixed.

In these coordinates use the prescribed maps on \(G(\boldsymbol S)\)
and the identity on multiplicity spaces. This gives the required
equivariant transformation. Any such transformation commutes with
the projections \(G(\boldsymbol p),G'(\boldsymbol p)\) and
intertwines the operators \(C,C'\). It must therefore preserve the
fixed sections. Naturality at \(\boldsymbol f\) forces the formula
on each summand. In particular isomorphisms lift to isomorphisms.

If the functors come from exact functors on \(\B^{\boxtimes n}\),
the lift extends uniquely to the Deligne product. Indeed, pure tensors span
the endomorphisms of \(P^{\boxtimes n}\), the regular module
over \(\Lambda^{\otimes_\C n}\)
\cite[Proposition~1.11.2(iii)--(iv)]{EGNO}. By naturality on
these endomorphisms the map extends to finite free presentations,
and passage to cokernels gives the unique extension. Equivariance
passes to the same cokernels.

\proofheading{3}{tensor-comparison}{The tensor comparison}
For \(G(X,Y)=FX\otimes_A FY\) and \(G'(X,Y)=F(X\otimes_A Y)\)
use the equivariance maps
\[
 d_G=\tau_X\otimes_A\tau_Y,\qquad
 d_{G'}=F((J^t_{X,Y})^{-1})\tau_{X\otimes_A Y}.
\]
The first is normalized because \(F(\lambda_a)\tau_{S_a}=\id\).
For the second, on \(S_a,S_b\) use
\((\lambda_a\otimes_A\lambda_b)(J^t_{S_a,S_b})^{-1}
=\lambda_{S_a\otimes_A S_b}\). The same normalization then follows
on the local object \(S_a\otimes_A S_b\). Both functors are exact in
each variable because \(F\) and both tensor products are exact.

We thus obtain a unique equivariant isomorphism
\(J^F:G\xrightarrow{\sim}G'\) with
\[
 J^F_{S_a,S_b}=\epsilon_{S_a\otimes_A S_b}^{-1}
       (\epsilon_{S_a}\otimes_A\epsilon_{S_b}).
\]
Equivariance is precisely the tensor identity for \(\tau\),
\[
 \tau_{X\otimes_A Y}J^F_{X,Y}
   = F(J^t_{X,Y})J^F_{T_tX,T_tY}(\tau_X\otimes_A\tau_Y).
\]
By additivity and naturality the prescribed formula holds on all
local pairs. Set \(J^F_0=\epsilon_{S_0}^{-1}\). Since
\(J^t_0=\lambda_0^{-1}\), we have
\(\tau_{S_0}J^F_0=F(J^t_0)J^F_0\).

\Needspace{7\baselineskip}
\proofheading{3}{coherence}{Coherence}
We show that the two sides of each coherence diagram are
equivariant lifts of the same map on lines. For the unit constraints
and the marked crossing we keep one line fixed.

Let \(W(\boldsymbol X)\) be a parenthesized tensor product in
which each variable occurs once, with fixed local factors allowed.
The iterated comparisons are
\[
 J^t_W:W(T_t\boldsymbol X)\longrightarrow T_t W(\boldsymbol X),
 \qquad
 J^F_W:W(F\boldsymbol X)\longrightarrow F(W(\boldsymbol X)).
\]
Use the identity at a variable and the binary comparison at a
product. At a fixed \(S\) use \(\lambda_S^{-1}\) and
\(\epsilon_S^{-1}\), respectively. For instance,
\(J^t_{S\otimes_A X}=J^t_{S,X}(\lambda_S^{-1}\otimes_A\id)\).
The equivariance of \(J^F_W\) reads
\[
 F((J^t_W)^{-1})\tau_{W(\boldsymbol X)}J^F_W(\boldsymbol X)
   = J^F_W(T_t\boldsymbol X)W(\tau_{\boldsymbol X}).
\]
At a fixed factor this is \(F(\lambda_S)\tau_S=\id\).
At a product it follows by binary equivariance and naturality of
\(J^F\) at the two inner comparisons \(J^t\). Both equivariance
maps are normalized on tuples of lines, since
\(W(\boldsymbol\lambda)(J^t_W)^{-1}=\lambda_{W(\boldsymbol S)}\)
there by monoidality of \(\lambda\).

\Needspace{8\baselineskip}
Let \(b:W\to W'\) be a natural transformation in \(\B\) with
\[
 T_t(b_{\boldsymbol X})J^t_W=J^t_{W'}b_{T_t\boldsymbol X}.
\]
We claim that the same identity holds for \(F\),
\[
 F(b_{\boldsymbol X})J^F_W(\boldsymbol X)
       =J^F_{W'}(\boldsymbol X)b_{F\boldsymbol X}.
\]
Indeed, the hypothesis and naturality of \(\tau\) make
\(F(b_{\boldsymbol X})\) equivariant, and \(b_{F\boldsymbol X}\)
is equivariant by naturality at \(\tau_{\boldsymbol X}\).
Here \(b_{F\boldsymbol X}\) lies in \(\PP\) by fullness. On local inputs
\(\boldsymbol S\) we have
\(J^F_W(\boldsymbol S)=\epsilon_{W(\boldsymbol S)}^{-1}
 W(\boldsymbol\epsilon)\) by construction. Thus evaluation
identifies both sides with the same map on tuples of lines, and
uniqueness of the equivariant lift (\locpage{equivariant-lifting.3})
gives the equality.

For the two bracketings of \(X\otimes_A Y\otimes_A Z\) take
\(b\) to be the associator. We obtain the associativity axiom
for \(F\) from that for \(T_t\).
Likewise, for the left and right unit constraints take \(S_0\)
as the fixed factor. Here \(\lambda_0^{-1}=J^t_0\) and
\(\epsilon_{S_0}^{-1}=J^F_0\), so we obtain both unit axioms.
This makes \(F\) strong monoidal, with \(\tau\) and \(\epsilon\)
monoidal by construction.

\proofheading{3}{marking}{The marking}
Finally take \(b_X=h^{\iota(S)}_X:S\otimes_A X\to X\otimes_A S\)
for \(S=S_a\). The hypothesis is precisely the compatibility
proved just before Lemma~\hyperlink{marked-dilation}{\ref*{screeningextbasis}},
\[
 T_t(b_X)J^t_{S,X}(\lambda_S^{-1}\otimes_A\id)
      =J^t_{X,S}(\id\otimes_A\lambda_S^{-1})b_{T_tX}.
\]
As \(FX\) is local, \(b_{FX}=(c^\PP_{FX,S})^{-1}\)
by \eqref{eq:marked-crossing}. Substituting in the conclusion
gives the formula in the proposition.
\end{proof}

\Needspace{11\baselineskip}
\begin{proposition}\label[proposition]{borelresult}%
\resultbookmark{2}{Proposition}
Let \(N=\mathfrak B_{\PP}(\bigoplus_i S_{g_i})\) be the graded Nichols algebra
for \(c^\PP\), with one summand for each active node. Only finitely many
homogeneous components \(N_m\) are nonzero, so \(N=\bigoplus_{m\ge0}N_m\)
is a Hopf algebra in \((\PP,c^\PP)\). Write \(N\text{-}\mathrm{mod}(\PP)\)
for its category of internal left modules, with actions \(N\otimes_A Y\to Y\).
There is a tensor equivalence \(G:\B\xrightarrow{\sim}N\text{-}\mathrm{mod}(\PP)\)
with \(U_N G\cong F\) monoidally, where \(U_N\) forgets the left
\(N\)-action. With \(\varepsilon_N:N\to S_0\) the counit, evaluation
\(\epsilon_{S_a}\) identifies \(G(\iota(S_a))\) with
\((S_a,l^\PP_{S_a}(\varepsilon_N\otimes_A\id_{S_a}))\) for each \(a\in\Gamma\).
Under this identification and the tensor comparisons, the marked crossing
\(G(h^{\iota(S_a)}_X)\) has underlying map
\((c^\PP_{FX,S_a})^{-1}:S_a\otimes_A FX\to FX\otimes_A S_a\).
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:tensor-retraction}, \(F\) is a tensor functor
with a monoidal section \(\iota\). We first reconstruct the Hopf algebra
acting on \(FX\). Its underlying object will be \(F(P_0)\).

In our linear models \(F\) is restriction to \(D\), with left adjoint
\(L_F=\Lambda\otimes_D-\). The monad \(M=F L_F\) on \(\PP\) is
\[
 M(V)=\Lambda\otimes_D V,\qquad
 \eta^M_V(v)=1\otimes_D v,\qquad
 \mu^M_V(r\otimes_D s\otimes_D v)=rs\otimes_D v .
\]
An \(M\)-action \(a\) on \(V\) is a left \(\Lambda\)-action extending
the \(D\)-action, by \(rv=a(r\otimes_D v)\), with the same morphisms.
Thus the comparison \(\B\to\PP^M\) is an equivalence. Since \(F\) is
strong monoidal and both categories are rigid, \(M\) is a Hopf monad
and the comparison is monoidal over \(\PP\)
\cite[arXiv version, Theorem~9.1]{BVHopf}.

Write \(\otimes=\otimes_A\) and suppress the coherence isomorphisms.
The comonoidal structure
\[
 M_2(V,W):M(V\otimes W)\longrightarrow M(V)\otimes M(W),\qquad
 M_0:M(S_0)\longrightarrow S_0
\]
encodes the tensor product of modules. For actions \(a:M(V)\to V\)
and \(b:M(W)\to W\), the action on \(V\otimes W\) is
\((a\otimes b)M_2(V,W)\), and the action on the unit is \(M_0\).

Under evaluation, the action on \(\iota V\) is
\[
 e_V:M(V)\longrightarrow V,\qquad
 r\otimes_D v\longmapsto\pi_D(r)v,\qquad
 \pi_D:\Lambda\twoheadrightarrow\Lambda/J\cong D,
\]
since \(J\) kills all lattice lines. This natural action is an
augmentation. Indeed, monoidality of evaluation gives
\(e_{V\otimes W}=(e_V\otimes e_W)M_2(V,W)\) and \(e_{S_0}=M_0\).

By \cite[Theorem~5.7 and Lemmas~5.15--5.16]{BLVHopf}, the augmented
Hopf monad is isomorphic to left tensoring by a Hopf algebra
\((H,\sigma)\) in \(\mathcal Z^l(\PP)\). Explicitly,
\[
 \begin{aligned}
 H&=M(S_0),&
 \Psi_V&=(\id_H\otimes e_V)M_2(S_0,V):M(V)\xrightarrow{\sim}H\otimes V,\\
 \varepsilon_H&=M_0,&
 \sigma_V\Psi_V&=(e_V\otimes\id_H)M_2(V,S_0).
 \end{aligned}
\]
The unit and coproduct are \(\eta^M_{S_0}\) and \(M_2(S_0,S_0)\).
An action \(a\) becomes \(a\Psi_V^{-1}\). In particular \(\iota V\)
has the counit action, since
\((\varepsilon_H\otimes\id_V)\Psi_V=e_V\).
\passage{regular-cover}The free module on \(S_0\) becomes the regular module \((H,\mu_H)\).
In \(\B\) it is \(P_0\), as
\(\Lambda\otimes_D D\mathbf e_0\cong\Lambda\mathbf e_0\).
Thus \(H=F(P_0)\) under this identification.

It remains to determine which half-braiding of \(H\) we have obtained.
For a lattice line \(Y\), Proposition~\ref{prop:tensor-retraction}
identifies the inverse marked crossing at \(P_0\) with the \(H\)-linear
map
\[
 c^\PP_{H,Y}:H\otimes Y\longrightarrow Y\otimes H.
\]
The source is free on \(Y\), and the target has action
\((\id_Y\otimes\mu_H)(\sigma_Y\otimes\id_H)\). Indeed, in the tensor
action the second output of \(\Delta_H\) crosses the first module
by \(\sigma\). On \(H\otimes Y\) the counit removes this crossing
since \((\id_H\otimes\varepsilon_H)\sigma_H=\varepsilon_H\otimes\id_H\). On \(Y\otimes H\)
the counit on the first output leaves \(\sigma_Y\).
Now \(c^\PP_{H,Y}\) takes \(u_H\otimes\id_Y\) to \(\id_Y\otimes u_H\)
by naturality. Extending the latter by the target action gives
\[
 c^\PP_{H,Y}
 =(\id_Y\otimes\mu_H)(\sigma_Y\otimes\id_H)
   (\id_H\otimes\id_Y\otimes u_H)=\sigma_Y.
\]
By additivity this determines \(\sigma\) on all of \(\PP\).
Thus \(H\) is a Hopf algebra in \((\PP,c^\PP)\).

\leavevmode\pdfbookmark[3]{The Hopf grading}{hopf-grading}%
The grading of \(H\) comes from \(T_t\). To find the eigenvalues,
transport the action on \(F(T_tX)\) back to \(FX\). On multiplicity spaces
\[
 \tau_X^{-1}\bigl(r\cdot_{T_tX}\tau_X(x)\bigr)
     =\alpha^{-1}(r)\cdot_X x.
\]
Since \(\alpha\) fixes \(D\) pointwise, \(\theta_V=\alpha^{-1}\otimes_D\id_V\)
is a monad automorphism. Its pullback \((V,a)\mapsto(V,a\theta_V)\)
is \(T_t\) under \(\tau\), by the displayed identity. Monoidality
of \(\tau\) makes the transported comparisons identities over \(\PP\).
Thus pullback is strictly monoidal and \(\theta\) is comonoidal
\cite[arXiv version, Lemma~2.7]{BVHopf}. It preserves \(e\) since
\(\pi_D\alpha=\pi_D\).

In particular, for \(\beta=\theta_{S_0}\) we have
\[
 \Psi_V\theta_V=(\id_H\otimes e_V)(\beta\otimes\theta_V)M_2(S_0,V)
               =(\beta\otimes\id_V)\Psi_V.
\]
Thus the automorphism of the augmented Hopf monad is tensoring
by the Hopf automorphism
\(\beta=\alpha^{-1}|_{\Lambda\mathbf e_0}\) of \(H\)
\cite[Theorem~5.7 and proof of Theorem~5.17]{BLVHopf}.

To read off its action on the radical layers of \(P_0\), let
\(I=\ker\varepsilon_H\). For any \(H\)-module \(X\) the image \(IX\)
of \(I\otimes X\) is the radical of \(X\). Indeed, \(I\) kills
the simples by Proposition~\ref{gen} and the counit action above,
while \(X/IX\) is semisimple since \(H/I\cong S_0\).
Iterating on the regular module and using the linear model for
\(P_0\), we get, as \(D\)-modules in \(H=\Lambda\mathbf e_0\),
\[
 I^m=J^m\mathbf e_0,\qquad
 I^m/I^{m+1}\cong(J^m/J^{m+1})\mathbf e_0\quad(m\ge0).
\]
By \eqref{eq:radical-layers}, \(\alpha\) acts on \(J^m/J^{m+1}\)
by \(t^{-m}\). Since \(\beta=\alpha^{-1}|_{\Lambda\mathbf e_0}\),
\[
 (\beta-t^m\id)I^m\subseteq I^{m+1}.
\]
Choose \(d\) with \(J^{d+1}=0\). In
Proposition~\ref{prop:tensor-retraction} we needed the fixed space.
Here we split every layer by the same argument
(\locpage{split-filtration}). Writing
\(H_j=\ker(\beta-t^j\id)\), we obtain
\[
 I^m=\bigoplus_{j\ge m}H_j,\qquad
 H_m\xrightarrow{\sim}I^m/I^{m+1}.
\]
This is a Hopf grading of \(H\). Indeed, the eigenvalues multiply
under tensor product and \(\beta\) commutes with all the structure
maps. The counit identifies \(H_0\) with \(S_0\), with inverse
\(u_H\). In degree one the only possible bidegrees of the coproduct
are \((1,0)\) and \((0,1)\), so the two counit identities make
\(H_1\) primitive.

\passage{action-first-layer}We can now recover the extension classes
that split under \(F\). By \eqref{eq:cover-pairing},
\[
 \Hom_\PP(S_a,H_1)
 \cong\mathbf e_a(J/J^2)\mathbf e_0
 \cong\operatorname{Ext}^1_\B(S_0,S_a)^* .
\]
Take the basis dual to the classes \([E_i]\) with \(g_i=a\)
in Lemma~\ref{screeningextbasis}. Evaluation identifies
\(\bigoplus_i S_{g_i}\) with \(H_1\), with one summand for each node.

To see this duality in the action, take
\(\xi:0\to S_a\to E\to S_0\to0\) with \(a\ne0\).
Identify the endpoints under \(F\) by evaluation. There is a unique
section \(w:S_0\to F(E)\) since \(\Hom_\PP(S_0,S_a)=0\).
Its adjoint lifts \(p_0\) to \(E\), as the unit
\(S_0\to F(P_0)\) takes \(\eta_0\) to \(\mathbf e_0\).
In the two module categories the same lift is given by
\[
 \Lambda\mathbf e_0\longrightarrow E,\quad
 z\longmapsto z\,w(\eta_0),\qquad
 H\xrightarrow{\ \id_H\otimes w\ }H\otimes F(E)
   \xrightarrow{\ \mathrm{act}\ } F(E).
\]
Restrict to \(H_1\). Since \(I\) kills both endpoints, the action
from the quotient to the subobject is precisely the functional
\(\ell_{[\xi]}\) on \locpage{extension-functional}.

Thus on \(F(E_i)\) only the \(i\)-th generator acts nontrivially,
by the right unit constraint \(S_{g_i}\otimes S_0\to S_{g_i}\)
from the quotient to the subobject. In type \(B_2\) at \(p=2\)
the two extensions with the same label give the two coordinate
projections.

To see that \(H_1\) generates \(H\), consider the epimorphisms
\[
 H_1^{\otimes m}\cong(I/I^2)^{\otimes m}
   \twoheadrightarrow I^m/I^{m+1}\cong H_m \qquad(m\ge1).
\]
Indeed, a product with one factor in \(I^2\) and the others in
\(I\) lies in \(I^{m+1}\). Since multiplication respects degrees,
these maps are the restrictions of multiplication in \(H\).

\leavevmode\pdfbookmark[3]{The Nichols ideal}{nichols-ideal}%
We therefore have graded Hopf epimorphisms
\[
 T(H_1)\twoheadrightarrow H\xrightarrow{\ \nu\ }N .
\]
Here the first map is defined degreewise by the primitive generators.
Its kernel is a homogeneous Hopf ideal vanishing in degrees zero
and one, hence is contained in the Nichols ideal of
Section~\ref{sec:tensor-local}. This gives the second epimorphism,
so \(N_m=0\) for \(m>d\) and \(K=\ker\nu\subseteq I^2\).

To prove \(K=0\), we need only test it on modules of length
at most two, by generation in \(\B\) (\locpage{short-generators}).
On any such module \(I^2\) acts by zero, since \(I\) kills the simples.
In particular,
\[
 IE_i\subseteq j_i(S_{g_i}),\qquad KE_i\subseteq I^2E_i=0 .
\]
The modules killed by \(K\) are closed under finite sums and
subquotients. Their actions factor through \(N\) by exactness
of tensoring. Hence they are also closed under tensor products,
since \(\nu\) preserves the coproduct. By
the proof of Proposition~\ref{gen}, the regular module is a
subquotient of a finite sum of tensor products of modules of
length at most two. Thus \(K\) kills \(H\), and evaluating on
the unit gives \(K=0\).

Now \(N\) inherits the invertible antipode of \(H\) and its
module category is rigid \cite[Remarks~5.5--5.6]{BLVHopf}.
Transport along \(\nu\) preserves counit actions and gives \(G\)
with the comparisons of \(F\), taking \(P_0\) to the regular
\(N\)-module.
The formula for the marked crossing follows from
Proposition~\ref{prop:tensor-retraction}.
\end{proof}

\Needspace{10\baselineskip}
\section{The ribbon equivalence with the small quantum group}

\subsection{The Frobenius fiber and Borel restriction}\label{sec:frobenius-borel}

To use \eqref{eq:lattice-center} we must associate to a quantum module
an object of \(\B\) with a half-braiding centralizing the marking.
By Proposition~\ref{borelresult} we need an action of the Nichols
algebra. Restriction to the negative Borel will give the action,
and the positive half will enter through the \(R\)-matrix.

On \(\Gamma=Q^*/pQ\) the self-braiding and monodromy use the
diagonal and the square of \(\sigma_q(x,y)=q^{(x,y)}\).
The \(R\)-matrix needs \(\sigma_q\) itself, and
\[
 \sigma_q(x+pu,y)=(-1)^{(u,y)}\sigma_q(x,y)\quad
 (x,y\in Q^*,\ u\in Q).
\]
We therefore make the restriction in a finer grading and then
pass to \(\Gamma\). Throughout this section we use the numbering
of arXiv v1 of \cite{NQ}.

The character lattice of the simply connected datum of \(\Phi^\vee\)
is \(Q^*\). For \(\gamma=\alpha^\vee\) we have
\[
 (\gamma,\gamma)=2d_\alpha,\qquad
 \operatorname{ord}\sigma_q(\gamma,\gamma)=p/d_\alpha=N_\alpha .
\]
The roots of order greater than one are precisely \(R^\vee\).
Moreover, duality of lattices and \(pQ\subseteq Q_R^\vee\) give
\[
 \operatorname{rad}(\sigma_q)=2pQ,\qquad
 \operatorname{rad}(\sigma_q^2)=pQ .
\]
The first radical lies in \(\Z\Phi^\vee\), so the parameter is
maximally nondegenerate in the sense of \cite[Definition~7.8]{NQ}.
Each simple-root parameter \(q^{d_{\alpha_i}}\) has even order
\(2N_{\alpha_i}\). By \cite[Lemma~9.1]{NQ}, the Tannakian lattice
satisfies
\[
 pQ=\sum_i\Z N_{\alpha_i}\alpha_i^\vee
 \subseteq X^{\rm Tan}\subseteq\operatorname{rad}(\sigma_q^2)=pQ .
\]

For the Frobenius embedding we need an alternating bicharacter
\(\kappa\) on \(pQ\) with \(\kappa^2=\sigma_q|_{pQ\times pQ}\).
We choose it to extend to \(Q^*/L_\kappa\), where
\(L_\kappa=2pQ\cap\operatorname{rad}(\kappa)\)
\cite[Sections~9.4 and~14.1]{NQ}.

Indeed, for \(z\in pQ\) and \(u\in Q\),
\[
 \sigma_q(z,pu)=(-1)^{(z,u)}.
\]
On \(pQ\) this pairing is alternating by evenness of \(\sqrt p\,Q\),
and the sign formula shows that it factors through the image of
\(pQ\) in \(Q^*/2Q^*\). Extend it to this \(\mathbb F_2\)-space by
putting a complement in the radical. On a lattice basis
of \(Q^*\) take square roots of the resulting signs above the
diagonal, their inverses below it and ones on the diagonal.
This defines an alternating bicharacter \(\psi\) on \(Q^*\) with
\(\psi^4=1\). Its restriction \(\kappa\) to \(pQ\) has the required square.

Now \(\kappa(2z,pu)=\sigma_q(z,pu)\) for the same \(z,u\), so
\(2z\in\operatorname{rad}(\kappa)\) precisely when \(z\in2Q^*\).
Hence
\[
 L_\kappa=2(pQ\cap2Q^*)=2pQ\cap4Q^* .
\]
Thus \(\psi^4=1\) gives descent in both variables.
As \(4pQ\subseteq L_\kappa\), we have an exact sequence of finite groups
\[
 0\longrightarrow pQ/L_\kappa\longrightarrow
 \widetilde\Gamma=Q^*/L_\kappa\xrightarrow{\ \pi\ }
 \Gamma=Q^*/pQ\longrightarrow0,\qquad
 \widetilde\lambda=\lambda+L_\kappa\longmapsto[\lambda].
\]
The form \(\sigma_q\) descends to \(\widetilde\Gamma\), and its
diagonal descends further to the self-braiding in \eqref{forms}.

Let \(U=u_{q,\kappa}\) be the intermediate Hopf algebra of
\cite[Section~11.3]{NQ}, and set \(\mathcal C=\rep(U)\).
The toral idempotents \(1_x\in\C^{\widetilde\Gamma}\) give the fine
grading \(V=\bigoplus_x V_x\), \(V_x=1_x V\).
By \cite[(16) and Proposition~12.6]{NQ}, the toral factor of the
universal \(R\)-matrix \(\mathcal R\) is
\[
 \Omega=\sum_{x,y\in\widetilde\Gamma}
              \sigma_q(x,y)^{-1}\,1_x\otimes1_y .
\]

\passage{frobenius-lines}Passing to the Frobenius fiber trivializes the
lines of degrees in \(\ker\pi\). To keep track of their products,
put \(\Sigma=\Hom(\ker\pi,\C^\times)\). Under the Frobenius embedding
\(i_\kappa:\rep(\Sigma)\to\mathcal C\) of
\cite[(21), (29)--(32)]{NQ}, the character given by evaluation
at \(k\in\ker\pi\) goes to the line \(\ell_k\) of weight \(k\)
killed by the root generators. Only \(\Omega\) contributes to a
crossing with \(\ell_k\). Hence the monodromy with weight \(x\) is
\(\sigma_q(k,x)^{-2}=1\). The tensor comparison on \(k,k'\) is
multiplication by \(\kappa(k,k')\), which gives a braided functor since
\(\kappa(k',k)\sigma_q(k,k')^{-1}=\kappa(k,k')\).

In the regular algebra \(\mathcal O(\Sigma)\) of functions with
left translation, \(f_k(\chi)=\chi(k)^{-1}\) has character \(k\).
Hence the transparent commutative algebra
\(A_\Sigma=i_\kappa(\mathcal O(\Sigma))\) has the description
\[
 A_\Sigma=\bigoplus_{k\in\ker\pi}\ell_k,\qquad
 m_{A_\Sigma}(f_k\otimes f_{k'})=\kappa(k,k') f_{k+k'} .
\]
By \cite[Lemma~13.4 and Theorem~14.6]{NQ}, the category of left
\(A_\Sigma\)-modules in \(\mathcal C\) is the quantum Frobenius
fiber and we have a braided equivalence
\begin{equation}\label{eq:quantum-fiber}
 \mathcal F_q=\rep(u_{q,\kappa})_{A_\Sigma}\simeq_{\br}\rep(u_q(\mathfrak g)).
\end{equation}
The fiber is a finite nondegenerate tensor category by
\cite[Theorems~13.1--13.2]{NQ}, in view of the parameter checks
above. Under \eqref{eq:quantum-fiber}, free induction \(F_{A_\Sigma}\)
corresponds to restriction from \(U\) to \(u_q(\mathfrak g)\)
\cite[proof of Lemma~15.1]{NQ}. Every module is local by transparency,
and
\(c^{\rm rev}_{M,A_\Sigma}=c_{A_\Sigma,M}^{-1}=c_{M,A_\Sigma}\).
Thus reversing the braiding leaves the induced right action
\(m_M c_{M,A_\Sigma}\) and the coequalizer of
Section~\ref{sec:tensor-local} unchanged. It reverses the induced
braiding, giving
\((\mathcal C^{\rm rev})_{A_\Sigma}=\mathcal F_q^{\rm rev}\).

\proofheading{3}{negative-borel}{The negative Borel}
Let \(\mathcal V_{\rm f}\) be the category of finite-dimensional
\(\widetilde\Gamma\)-graded spaces with braiding
\[
 c^{\rm f}(v_x\otimes w_y)=\sigma_q(x,y)\,w_y\otimes v_x .
\]
Let \(U^+,U^-\) be the two root halves of \(U\). For
\(\gamma=\delta_i^\vee\), \(\delta_i\in\Delta_R\), we want
\(F_\gamma\) to act as a primitive of degree \(-\widetilde\gamma\)
in \(\mathcal V_{\rm f}\). Thus we need
\[
 F_\gamma(v_x\otimes w)
    =F_\gamma v_x\otimes w
      +\sigma_q(-\widetilde\gamma,x)v_x\otimes F_\gamma w .
\]
In the second term \(F_\gamma\) crosses \(v_x\) before acting on
\(w\). Thus \(K_{-\gamma}\) must act on the first factor, where
\(K_y=\sum_x\sigma_q(y,x)1_x\) for \(y\in\widetilde\Gamma\) and
\(K_\lambda=K_{\widetilde\lambda}\) for \(\lambda\in Q^*\).
This calls for the opposite coproduct on the negative Borel.
More precisely, we claim
\begin{equation}\label{eq:root-coproducts}
 \Delta E_\gamma=E_\gamma\otimes1+K_\gamma\otimes E_\gamma,\qquad
 \Delta^{\rm cop} F_\gamma=F_\gamma\otimes1+K_{-\gamma}\otimes F_\gamma .
\end{equation}
For \(p>s\) this is the usual formula \cite[(8)]{NSt}.
At \(p=s>1\), \(\gamma\) need not be simple in \(\Phi^\vee\).
In type \(B_2\), for instance, \(2\alpha+\beta\) is the sum of
the simple roots \(2\alpha,\beta\) of \(\Phi^\vee\). But the root
\(2\alpha\) has order one. We shall read off the coproducts from
the \(R\)-matrix, in which only simplicity in \(R^\vee\) matters.

In passing from Lusztig's finite-dimensional subalgebra to \(U\)
the torus changes, while the two halves retain their root gradings
\cite[Sections~11.2--11.3]{NQ}. Multiplication gives
\[
 U^+\otimes\C^{\widetilde\Gamma}\otimes U^-
       \xrightarrow{\sim} U .
\]
The Poincar\'e--Birkhoff--Witt (PBW) exponents in each half satisfy \(0\le n_{\alpha^\vee}<N_\alpha\)
\cite[Theorem~5.2]{LenF}, \cite[Proposition~6.2, (10)]{NSt}.
Thus precisely the positive roots of \(R^\vee\) occur.

The same bounds appear in \(\mathcal R^+=\mathcal R\Omega^{-1}\).
With \(I^\pm=\ker(\varepsilon|_{U^\pm})\) we have
\begin{equation}\label{finermat}
 \mathcal R\Omega^{-1}-1\otimes1\in I^+\otimes I^- .
\end{equation}
Indeed, for \(n=n_{\alpha^\vee}\) the coefficient of the product
of divided powers in \cite[(16) and Proposition~12.6]{NQ}
contains the factor
\[
 (q^{d_\alpha}-q^{-d_\alpha})^n [n]_{q^{d_\alpha}}! .
\]
If \(N_\alpha=1\), the first factor vanishes for \(n>0\).
If \(N_\alpha>1\), the factorial vanishes for \(n\ge N_\alpha\).
In the remaining range the divided powers are scalar multiples
of ordinary powers and all coefficients are nonzero.

In the root grading, before reduction modulo \(L_\kappa\), each
bidegree of \(\mathcal R^+\) is \((\nu,-\nu)\) for a sum \(\nu\)
of positive roots of \(R^\vee\). Since \(\gamma\) is simple there,
the term of bidegree \((\gamma,-\gamma)\) is \(c_\gamma E_\gamma\otimes F_\gamma\),
\(c_\gamma\ne0\), and cannot arise as a product of two nonconstant
terms.

For the toral factor we need only the fine grading. If \(z\)
has fine degree \(y\), then \(K_xzK_{-x}=\sigma_q(x,y)z\) and
\[
 \Omega(1\otimes z)\Omega^{-1}=K_{-y}\otimes z,\qquad
 \Omega(z\otimes1)\Omega^{-1}=z\otimes K_{-y} .
\]
Since \(\Omega\) comes from a bicharacter, the two \(R\)-matrix
identities give
\[
 \begin{aligned}
 (\Delta\otimes\id)\mathcal R^+
    &=\mathcal R^+_{13}\,\Omega_{13}\mathcal R^+_{23}\Omega_{13}^{-1},\\
 (\id\otimes\Delta)\mathcal R^+
    &=\mathcal R^+_{13}\,\Omega_{13}\mathcal R^+_{12}\Omega_{13}^{-1}.
 \end{aligned}
\]

In the first identity the third leg lies in \(U^-\).
Take root degree \(-\gamma\) there. Comparing coefficients of \(c_\gamma F_\gamma\)
gives \(E_\gamma\otimes1\) from \(\mathcal R^+_{13}\) and
\(K_\gamma\otimes E_\gamma\) from the conjugated factor.
In the second identity take root degree \(\gamma\) in the first
leg, in \(U^+\). The coefficient of \(c_\gamma E_\gamma\) is now
\(\Delta F_\gamma=1\otimes F_\gamma+F_\gamma\otimes K_{-\gamma}\).
This proves \eqref{eq:root-coproducts}.

The spaces of these degrees in the two halves are one-dimensional, so up to
normalization these are the skew primitives of
\cite[Proposition~6.2]{NSt}. The order parameter there is
\(\operatorname{ord}(q^2)\) by \cite[(3)]{NSt}. Thus at the
\(F_4\) endpoint it is two, while \(q\) has order four.
The exceptional \(G_2\) case at order four is excluded by \(3\mid p\).

We have \(\deg F_\gamma=-\widetilde\gamma\) in \(\widetilde\Gamma\), so
\(1_z F_\gamma=F_\gamma 1_{z+\widetilde\gamma}\) and
\(\pi(-\widetilde\gamma)=g_i\). Put
\[
 V_{\rm f}=\bigoplus_i\C F_{\delta_i^\vee},\qquad
 N_{\rm f}=\mathfrak B_{\mathcal V_{\rm f}}(V_{\rm f}).
\]
We claim that the negative Borel
\(B_{\rm f}=U^-\C^{\widetilde\Gamma}\) in \(U^{\rm cop}\)
is the bosonization \(N_{\rm f}\mathbin{\#}\C^{\widetilde\Gamma}\).

Let \(B^-\subseteq U^-\) be generated by the \(F_{\delta_i^\vee}\).
For homogeneous \(z,w\in B^-\) the map
\[
 z\otimes w\longmapsto zK_{\deg w}\otimes w
\]
embeds the braided tensor square of \(B^-\) in
\(B_{\rm f}\otimes B_{\rm f}\). Indeed, the triangular decomposition
gives injectivity, and commuting \(K_{\deg w}\) past the next
factor gives precisely \(c^{\rm f}\) in the product.
By \eqref{eq:root-coproducts} the image contains
\(\Delta^{\rm cop}(B^-)\). The resulting braided coproduct makes
the generators primitive, so coassociativity and the counit laws
hold on generators and hence throughout.
Height in the basis \(-\delta_i^\vee\) gives a connected grading.
Thus the kernel of \(T(V_{\rm f})\to B^-\) is a homogeneous bi-ideal
in degrees at least two. It is a Hopf ideal since a connected
graded bialgebra has an antipode by recursion on degree. Hence
\(B^-\twoheadrightarrow N_{\rm f}\).

Lentner identifies \(U^+\) with the Nichols algebra on the
\(E_{\delta_i^\vee}\) \cite[Definition~5.3 and Theorem~5.4]{LenF}.
The braiding matrix is unchanged on negating both degrees.
Thus the PBW bases give
\[
 \dim N_{\rm f}=\dim U^+=\prod_{\alpha\in\Phi^+}N_\alpha
     =\dim U^-\ge\dim B^-\ge\dim N_{\rm f}.
\]
Hence \(B^-=U^-\) and \(U^-\xrightarrow{\sim}N_{\rm f}\) as
braided Hopf algebras. In particular the elements in
\eqref{eq:root-coproducts} together with the torus generate \(U\).
The description of \(B_{\rm f}\) now follows. Its representations
are \(N_{\rm f}\)-modules in \(\mathcal V_{\rm f}\). The idempotents
give the grading, a homogeneous element of degree \(y\) sends
\(Y_x\) into \(Y_{x+y}\), and the coproduct calculation identifies
the tensor actions.

\proofheading{3}{fine-crossing}{The crossing in the fine grading}
For \(X\in\rep(U^{\rm cop})\) we need a crossing with every
\(Y\in\rep(B_{\rm f})\). Here the opposite coproduct serves a
second purpose. For \(\Delta\), the reversed braiding uses
\(\mathcal R_{21}^{-1}\) before the flip, which would require positive
root vectors to act on \(Y\). For \(\Delta^{\rm cop}\) we may use
\(\mathcal R^{-1}\), with positive root vectors acting on \(X\).

Indeed, \eqref{finermat} gives \(\mathcal R\in U\otimes B_{\rm f}\).
As \(I^-\) is nilpotent by the height grading,
\[
 \mathcal R^{-1}
    =\Omega^{-1}\sum_{j\ge0}(1\otimes1-\mathcal R^+)^j
       \in U\otimes B_{\rm f}
\]
with only finitely many nonzero terms. Writing \(\rho_X,\rho_Y\)
for the actions and \(\tau\) for the flip, put
\[
 \widetilde h^X_Y=\tau_{X,Y}(\rho_X\otimes\rho_Y)(\mathcal R^{-1}):
      X\otimes Y\longrightarrow Y\otimes X .
\]
Its inverse is \(\tau_{Y,X}(\rho_Y\otimes\rho_X)(\mathcal R_{21})\).
The identity
\(\mathcal R^{-1}\Delta^{\rm cop}(b)=\Delta(b)\mathcal R^{-1}\)
for \(b\in B_{\rm f}\) gives \(B_{\rm f}\)-linearity.
Invert the \(R\)-matrix identities and interchange the
coproduct legs to obtain
\[
 (\id\otimes\Delta^{\rm cop})\mathcal R^{-1}
    =\mathcal R_{13}^{-1}\mathcal R_{12}^{-1},\qquad
 (\Delta^{\rm cop}\otimes\id)\mathcal R^{-1}
    =\mathcal R_{13}^{-1}\mathcal R_{23}^{-1}.
\]
Thus for \(W\in\rep(B_{\rm f})\) and \(Z\in\rep(U^{\rm cop})\),
\[
 \begin{aligned}
 \widetilde h^X_{Y\otimes W}
   &=(\id_Y\otimes\widetilde h^X_W)
     (\widetilde h^X_Y\otimes\id_W),\\
 \widetilde h^{X\otimes Z}_Y
   &=(\widetilde h^X_Y\otimes\id_Z)(\id_X\otimes\widetilde h^Z_Y).
 \end{aligned}
\]
The counit gives the unit identities. Thus \(\widetilde h^X\)
is a left half-braiding, natural and monoidal in \(X\).

\proofheading{3}{lattice-grading}{Passage to the lattice grading}
The form \(\sigma_q\) need not descend to \(\Gamma\). We use its
diagonal to give a tensor comparison to the exact functor
\[
 \pi_*:\mathcal V_{\rm f}\longrightarrow\PP,\qquad
 Y\longmapsto\bigoplus_{a\in\Gamma}
     \Bigl(\bigoplus_{\pi(x)=a}Y_x\Bigr)\otimes_\C S_a .
\]
Recall the products
\(\mu_{a,b}:S_a\otimes_A S_b\to S_{a+b}\) chosen before
Lemma~\ref{screeningextbasis}, normalized by the unit constraints.
Write
\[
 \begin{aligned}
 \mu_{a,b+c}(\id\otimes_A\mu_{b,c})a^\PP_{S_a,S_b,S_c}
 &=\omega_\PP(a,b,c)\,\mu_{a+b,c}(\mu_{a,b}\otimes_A\id),\\
 \mu_{b,a}c^\PP_{S_a,S_b}&=b_\PP(a,b)\mu_{a,b}.
 \end{aligned}
\]
These scalars form a normalized abelian three-cocycle. Since
\(b_\PP(\pi x,\pi x)=\sigma_q(x,x)\) by \eqref{forms}, \(\pi\)
and the identity on scalars preserve the quadratic forms on lines.
By the Eilenberg--Mac Lane classification in the categorical form
of Joyal and Street \cite{EM}, \cite[Theorems~2.4 and~9.2]{Braun},
they are induced by a braided monoidal functor on the groupoids
of lines. Normalize the unit comparison to be the identity and
write the tensor comparison as \(j(x,y)\mu_{\pi x,\pi y}\).
The associativity, braiding and unit diagrams give
\[
 \begin{aligned}
 j(x+y,z)j(x,y)
 &=\omega_\PP(\pi x,\pi y,\pi z)\,j(x,y+z)j(y,z),\\
 \sigma_q(x,y)j(x,y)&=b_\PP(\pi x,\pi y)j(y,x),\qquad
 j(0,x)=j(x,0)=1 .
 \end{aligned}
\]
Use these comparisons on lines and the canonical identifications
on multiplicity spaces. This makes \(\pi_*\) braided strong monoidal,
with comparisons
\(J_{Y,Z}:\pi_*Y\otimes_A\pi_*Z\xrightarrow{\sim}\pi_*(Y\otimes Z)\).

The generators become
\[
 \pi_*V_{\rm f}=
 \bigoplus_{a\in\Gamma}
   \Bigl(\bigoplus_{i:g_i=a}\C F_{\delta_i^\vee}\Bigr)\otimes_\C S_a
 \xrightarrow{\sim}\bigoplus_i S_{g_i},
\]
using the indicated vector in each indexed line. In particular,
the two generators of the \(B_2\) example in
Lemma~\ref{screeningextbasis} remain independent.
This identification induces a Hopf isomorphism
\(\varphi:\pi_*N_{\rm f}\xrightarrow{\sim}N\). Indeed,
\(\pi_*N_{\rm f}\) is generated by its primitive degree one.
In higher degrees the primitives are the kernel of the reduced
coproduct, so their vanishing is preserved by exactness and \(J\).
This characterizes the Nichols algebra, since any higher primitive
subobject generates a Hopf ideal in degrees at least two, and
the first nonzero component of such a homogeneous ideal is primitive.
Equivalently, the iterated comparisons intertwine the braid generators
and hence the quantum symmetrizers
\cite{Rosso}, \cite[Definition~2.3]{LenScreen}, as in the regrading
preceding \cite[Lemma~6.9]{GLO}.

We use \(\pi_*\) also on modules. The action on \(\pi_*Y\) is
\[
 m_{\pi_*Y}=\pi_*(m_Y^{\rm f})J_{N_{\rm f},Y}
                   (\varphi^{-1}\otimes_A\id_{\pi_*Y}).
\]
The same \(J\) intertwines the tensor actions, since \(\pi_*\)
is braided and \(\varphi\) respects the coproduct.

\proofheading{3}{half-braiding}{The half-braiding on arbitrary modules}
For a \(U^{\rm cop}\)-module \(X\) put
\(M_X=\pi_*(X|_{B_{\rm f}})\). So far we can cross \(M_X\)
with any \(\pi_*W\), by regrading \(\widetilde h^X_W\).
Every object of \(\PP\) has a fine lift since \(\pi\) is onto.
An action of \(N\) need not lift.

In type \(B_2\) at \(p=2\) put
\(g=[-\beta]=[-(2\alpha+\beta)]\). An extension with coordinates
\((a_1,a_2)\) in the basis of Lemma~\ref{screeningextbasis}
has underlying object \(Y=S_g\oplus S_0\). By the calculation of the
\(H_1\)-action on \locpage{action-first-layer}, generator \(i\) kills \(S_g\)
and acts on the other summand by
\(a_i r^\PP_{S_g}:S_g\otimes_A S_0\to S_g\).

For this \(\varphi\) the module lifts if and only if \(a_1a_2=0\).
Indeed, each summand has multiplicity one, hence a single fine
degree in any lift. If both generators acted nontrivially, they
would have the same degree. But their degrees differ by the class
of \(2\alpha\), nonzero since \(L_\kappa\subseteq4Q\) and
\(\alpha\) is primitive in \(Q\).
Conversely, if only \(a_i\) can be nonzero, give \(S_0\) degree
zero and \(S_g\) the degree of generator \(i\). The scalar remains
\(a_i\) since \(j(x,0)=1\), and the Nichols relations hold since
all products of two generators act by zero.

Thus the Baer sum \((1,1)\) does not lift. One can change the
identification on \(S_g^{\oplus2}\), since every change of basis
extends to the Nichols algebra. If the columns of \(P\in\mathrm{GL}_2(\C)\)
are the new images of the fine generators in the old basis, the row
of coefficients becomes \((a_1,a_2)P\). This makes it possible
to lift any given class, but for each fixed \(P\) the classes that
lift still form the union of two lines.

For an arbitrary \(N\)-module \(Y\) choose \(V\in\mathcal V_{\rm f}\)
with \(\pi_*V\cong U_NY\). Give \(U_NY\) and \(V\) the counit
actions and denote the resulting modules by \(Y_\varepsilon\) and
\(V_\varepsilon\). By the counit law \(N\otimes_A Y_\varepsilon\)
is free on \(U_NY\), so we have
\[
 \pi_*(N_{\rm f}\otimes V_\varepsilon)\cong N\otimes_A Y_\varepsilon
   \xrightarrow{\ q_Y=m_Y\ }Y .
\]
Naturality at this module epimorphism requires
\[
 h^{M_X}_Y(\id_{M_X}\otimes_A q_Y)
    =(q_Y\otimes_A\id_{M_X})h^{M_X}_{N\otimes_A Y_\varepsilon}.
\]
Hence the crossing is unique if it exists. To compute it, insert
the unit of \(N\) before \(Y\). This splits \(q_Y\) in \(\PP\).
The half-braiding identity now calls for the crossing with the
regular module at its unit, followed by the one with \(Y_\varepsilon\).

Compute both in the fine grading, as in the inverse construction
of \cite[Proposition~2.13]{BVDoubles}. Put
\[
 \delta_X=\widetilde h^X_{N_{\rm f}}(\id_X\otimes u_{\rm f}):
              X\longrightarrow N_{\rm f}\otimes X ,
\]
where \(u_{\rm f}\) is the unit of \(N_{\rm f}\). This is a coaction.
Indeed, the coproduct and counit are module maps from the
regular module to its tensor square and to the unit. Naturality
at these maps, evaluated at \(u_{\rm f}\), gives coassociativity
and counitality by the half-braiding and unit identities.
Since \(I^-\) kills \(W_\varepsilon\), only \(\Omega^{-1}\)
contributes and
\[
 \widetilde h^X_{W_\varepsilon}(v_x\otimes w_y)
     =\sigma_q(x,y)w_y\otimes v_x=c^{\rm f}_{X,W}(v_x\otimes w_y).
\]
Applying the preceding naturality argument to
\(m_W^{\rm f}:N_{\rm f}\otimes W_\varepsilon\to W\) gives
\[
 \widetilde h^X_W=(m_W^{\rm f}\otimes\id_X)
         (\id_{N_{\rm f}}\otimes c^{\rm f}_{X,W})(\delta_X\otimes\id_W).
\]

Transport the coaction by
\[
 \bar\delta_X=(\varphi\otimes_A\id_{M_X})J_{N_{\rm f},X}^{-1}\pi_*(\delta_X):
   M_X\longrightarrow N\otimes_A M_X .
\]
Suppressing \(U_N\), we now define for every \(N\)-module \(Y\)
\begin{equation}\label{eq:regular-crossing}
 h^{M_X}_Y=(m_Y\otimes_A\id_{M_X})
 (\id_N\otimes_A c^\PP_{M_X,Y})(\bar\delta_X\otimes_A\id_Y):
 M_X\otimes_A Y\longrightarrow Y\otimes_A M_X .
\end{equation}
This formula is independent of the lift of \(U_NY\). It is natural
for every \(N\)-linear map, by naturality of \(c^\PP\) and compatibility
with the actions. On \(\pi_*W\) it recovers the original crossing,
since \(\pi_*\) is braided monoidal. In particular, it gives an
\(N\)-linear isomorphism on the free module above.

Apply naturality to \(q_Y\). Since the right-hand side is an
\(N\)-linear epimorphism, \(h^{M_X}_Y\) is epic. It is also
\(N\)-linear, by cancelling
\(\id_N\otimes_A\id_{M_X}\otimes_A q_Y\) in the action diagram.
Its source and target have the same length in \(\PP\) by the
braiding, so it is invertible.

For the half-braiding identity precompose with
\(\id_{M_X}\otimes_A q_Y\otimes_A q_Z\). This reduces it to the
identity on free modules, which holds before regrading.
The unit already lifts. Naturality in \(X\) and compatibility with
\(J_{X,Z}\) follow in the same way using just \(q_Y\).
Thus in the notation of \cite[Proposition~2.13]{BVDoubles},
\(M_X\) has half-braiding \(c^\PP_{M_X,-}\) on \(\PP\)
and Yetter--Drinfeld coaction \(\bar\delta_X\).

On a counit line \(S_a\), \eqref{eq:regular-crossing} reduces to
\(c^\PP_{M_X,S_a}\) by the coaction counit law. By Proposition~\ref{borelresult} the marking
crosses back by its inverse. Hence, via
the equivalence of centers induced by \(G\), the lift takes values
in \(\mathcal E_c\).

\Needspace{7\baselineskip}
For another \(U^{\rm cop}\)-module \(Z\), we have
\[
 h^{M_X}_{M_Z}=J_{Z,X}^{-1}\pi_*(\widetilde h^X_Z)J_{X,Z}.
\]
Thus the lift is braided for \((U^{\rm cop},\mathcal R^{-1})\)
by the formula for \(\widetilde h^X_Z\) on \locpage{fine-crossing.3}.
To return to the original coproduct with the braiding reversed,
use the braided equivalence
\[
 \mathsf T:\rep(U)^{\rm rev}\longrightarrow
       \rep(U^{\rm cop},\mathcal R^{-1}),\qquad
 J^{\mathsf T}_{X,Z}=(\rho_X\otimes\rho_Z)(\mathcal R^{-1}).
\]
It is the identity on modules and maps. The comparison is linear
over \(U\) since \(\mathcal R^{-1}\Delta^{\rm cop}(b)=\Delta(b)\mathcal R^{-1}\).
The two associativity composites act by
\(\mathcal R_{23}^{-1}\mathcal R_{13}^{-1}\mathcal R_{12}^{-1}\)
and \(\mathcal R_{12}^{-1}\mathcal R_{13}^{-1}\mathcal R_{23}^{-1}\),
equal by Yang--Baxter. The counit gives the unit diagrams.
Suppressing the actions, the braiding diagram reads
\[
 J^{\mathsf T}_{Z,X}\tau_{X,Z}\mathcal R^{-1}
   =\tau_{X,Z}\mathcal R_{21}^{-1}\mathcal R^{-1}
   =\mathsf T(c^{\rm rev}_{X,Z})J^{\mathsf T}_{X,Z}.
\]
\passage{quantum-induction}Composing with the lift gives a braided strong monoidal functor
\[
 \mathsf P:\rep(U)^{\rm rev}\longrightarrow\mathcal E_c,\qquad
 G(U_{\rm cen}\mathsf P(X))\cong
 M_{\mathsf T X}=\pi_*\bigl((\mathsf T X)|_{B_{\rm f}}\bigr)
 \quad\text{in }N\text{-}\mathrm{mod}(\PP).
\]

\Needspace{20\baselineskip}
\subsection{The equivalence and its ribbon structure}\label{sec:quantum-equivalence}

Write \(\mathsf E_q:\mathcal F_q\xrightarrow{\sim}\rep(u_q(\mathfrak g))\)
for \eqref{eq:quantum-fiber}.

\Needspace{11\baselineskip}
\phantomsection\label{proof:equivalence}%
\pdfbookmark[3]{Proof of Theorem \getrefnumber{thm:main}\getrefnumber{part:equivalence}}{equivalence-bookmark}%
\begin{proof}[Proof of Theorem~\ref{thm:main}\ref{part:equivalence}]
Proposition~\ref{socleprop} and Theorem~\ref{sparsevacuumquotient}
give simplicity, \(C_2\)-cofiniteness and self-contragredience of
\(W(p)\).

\proofheading{4}{descent}{Descent to the fiber}
The half-braiding of \(\mathsf P(X)\) is now defined on all of
\(\B\). We still have to descend in \(X\) along \(F_{A_\Sigma}\).
\[
 \begin{tikzpicture}[baseline=(current bounding box.center),>=Stealth]
  \node (c) at (0,0) {\(\mathcal C^{\rm rev}\)};
  \node (e) at (4,0) {\(\mathcal E_c\)};
  \node (f) at (0,-1.45) {\(\mathcal F_q^{\rm rev}\)};
  \node (d) at (4,-1.45) {\(\D\)};
  \draw[->] (c) -- node[above] {\(\mathsf P\)} (e);
  \draw[->] (c) -- node[left] {\(F_{A_\Sigma}\)} (f);
  \draw[->] (d) -- node[right] {\(\widehat F_{V_L}\)} node[left] {\(\sim\)} (e);
  \draw[->,dashed] (f) -- node[below] {\(\Theta_{\rm fib}\)} (d);
 \end{tikzpicture}
\]
Choose a braided quasi-inverse in \eqref{eq:lattice-center} and
put \(\widetilde\Theta=\widehat F_{V_L}^{-1}\mathsf P\).
For the dashed arrow to satisfy
\(\Theta_{\rm fib} F_{A_\Sigma}\cong\widetilde\Theta\)
we need a tensor trivialization of \(\widetilde\Theta\) on
\(\rep(\Sigma)\). Indeed, multiplication identifies
\(F_{A_\Sigma}(\ell_k)\) with \(A_\Sigma\) for every Frobenius
line \(\ell_k\) (\locpage{frobenius-lines}), sending each
\(\ell_d\otimes\ell_k\) isomorphically onto \(\ell_{d+k}\).

For \(k\in\ker\pi\), \(I^-\) kills \(\ell_k\), so the restricted
action is the counit action. Since \(I^+\) also kills \(\ell_k\),
only \(\Omega^{-1}\) contributes in the inverse \(R\)-matrix by
\eqref{finermat}. Hence
\[
 \widetilde h^{\mathsf T\ell_k}_{N_{\rm f}}(w\otimes n_y)
       =\sigma_q(k,y)n_y\otimes w,\qquad
 \delta_{\mathsf T\ell_k}(w)=u_{\rm f}(1)\otimes w .
\]
Regrading gives \(S_0\) with counit action and unit coaction.
By \eqref{eq:regular-crossing}, the half-braiding on every module
is then that of the unit. Thus
\(\widetilde\Theta(\ell_k)\cong\one_\D\).

To choose the isomorphisms compatibly with all products, consider
\[
 R_\Sigma=\widetilde\Theta(A_\Sigma)=\bigoplus_{k\in\ker\pi} R_k,
 \qquad R_k=\widetilde\Theta(\ell_k).
\]
Identify finite sums of \(\one_\D\) with vector spaces by
\(\Hom_\D(\one_\D,-)\). Since \(\widetilde\Theta\) is braided,
\(R_\Sigma\) is an ordinary commutative algebra. Its product
\(R_k\otimes R_d\xrightarrow{\sim}R_{k+d}\) includes the factor
\(\kappa(k,d)\) as well as the tensor comparison of \(\widetilde\Theta\).
It is precisely the comparison of \(\widetilde\Theta i_\kappa\)
in the bases \(f_k,f_d,f_{k+d}\), with \(i_\kappa\) still braided
into \(\mathcal C^{\rm rev}\) by transparency.

Choose an algebra character \(\epsilon:R_\Sigma\to\C\), which
exists since \(R_\Sigma\) is nonzero and finite dimensional over
\(\C\). It is nonzero on each line, since \(R_kR_{-k}=\C\one\).
Thus
\[
 R_\Sigma\xrightarrow{\sim}\mathcal O(\Sigma)_{\rm vec}
                 \otimes_\C\one_\D,\qquad
 r\longmapsto\epsilon(r)f_k\quad(r\in R_k)
\]
is an algebra isomorphism, and \(\epsilon\) becomes evaluation at
the identity \(e\in\Sigma\). By the product formula these same
maps on the character summands give a monoidal natural isomorphism
\[
 \widetilde\Theta i_\kappa(V)\xrightarrow{\sim}
                   V_{\rm vec}\otimes_\C\one_\D .
\]

For descent we also need exactness of \(\widetilde\Theta\).
By \eqref{eq:lattice-center} and Proposition~\ref{borelresult},
\[
 F F_{V_L}\widetilde\Theta(X)
   \cong U_N G U_{\rm cen}\mathsf P(X)
   \cong\bigoplus_{a\in\Gamma}
       \Bigl(\bigoplus_{\pi(y)=a}X_y\Bigr)\otimes_\C S_a .
\]
The weight projections are exact.
Both \(F\) and \(F_{V_L}\) are exact and faithful. Indeed, for
induction use exactness of tensor products in \(\D\) and the natural
monomorphism \(M\hookrightarrow V_L\boxtimes_{W(p)}M\) induced by
\(W(p)\hookrightarrow V_L\). This proves the required exactness.

For an \(A_\Sigma\)-module \(M\) let \(W_M\) be the image of its
underlying object under \(\widetilde\Theta\), with the transported
\(R_\Sigma\)-action. Denote by \(W_M[\chi]\) the summand cut out by
the characteristic function of \(\chi\in\Sigma\). The descent of
\cite[Appendix~B, Lemma~B.6]{GN} takes the form
\[
 \Theta_{\rm fib}:\mathcal F_q^{\rm rev}\longrightarrow\D,\qquad
 M\longmapsto\one_\D\otimes_{R_\Sigma}W_M=W_M[e].
\]
Taking an idempotent summand is exact. Moreover,
\(\widetilde\Theta\) preserves the coequalizer defining the relative
tensor product by exactness, and the induced right action by
braidedness. Balancing over the characteristic functions kills
precisely the summands with different indices. Thus
\[
 W_{M\otimes_{A_\Sigma}Y}
   \cong\bigoplus_{\chi\in\Sigma}W_M[\chi]\otimes W_Y[\chi].
\]
The associator and braiding act componentwise, and the unit has
one copy of \(\one_\D\) at each index. Projection to \(e\) is
therefore braided strong monoidal. On free modules the projection
of \(R_\Sigma\otimes\widetilde\Theta(X)\) is
\(\epsilon\otimes\id\). Multiplicativity of \(\epsilon\)
gives monoidal isomorphisms
\[
 \Theta_{\rm fib}F_{A_\Sigma}\cong\widetilde\Theta,\qquad
 \widehat F_{V_L}\Theta_{\rm fib}F_{A_\Sigma}\cong\mathsf P .
\]

The source of \(\Theta_{\rm fib}\) is nondegenerate by
Section~\ref{sec:frobenius-borel}, since reversal inverts the monodromy
and leaves the transparent objects unchanged. Both categories are
finite by the same section and Proposition~\ref{prop:lattice-extension}.
Thus the braided tensor functor \(\Theta_{\rm fib}\) is fully faithful
by \cite[Lemma~5.11]{SY}.

\proofheading{4}{surjectivity}{Essential surjectivity}
We compare Frobenius--Perron dimensions. Put \(d_{\rm f}=\dim_\C N_{\rm f}\).
All simples in \(\B\) and in \(\PP\) are invertible lattice lines by
Propositions~\ref{prop:lattice-extension} and~\ref{gen}. Thus object
dimensions in both categories are composition lengths. The exact
functor \(F\) preserves length, since it sends each simple to the
same line. The description of the regular module in the proof
of Proposition~\ref{borelresult} (\locpage{regular-cover}) gives
\(F(P_0)\cong N\), and regrading preserves the sum of the
multiplicities. Hence
\[
 \operatorname{FPdim}_\B(P_0)
    =\operatorname{FPdim}_\PP(\pi_*N_{\rm f})=d_{\rm f}.
\]
Tensoring with \(S_a\) is an equivalence carrying \(P_0\) to
\(P_a\). Summing the dimensions of the projective covers with their
simple dimensions as coefficients \cite[Definition~6.1.7]{EGNO} gives
\[
 \operatorname{FPdim}(\B)=|\Gamma|d_{\rm f},\qquad
 \operatorname{FPdim}(\PP)=|\Gamma|.
\]

Recall the equivalence
\(\Xi:\PP^{\rm rev}\boxtimes\D\to\mathcal Z^l(\B)\)
from the proof of Proposition~\ref{prop:lattice-extension}
(\locpage{center-product}).
For each simple \(X\) of \(\D\) with projective cover \(P_X\),
the product category has the simples \(S_a\boxtimes X\) with
covers \(S_a\boxtimes P_X\), one for each \(a\in\Gamma\).
Their dimensions are those of \(X\) and \(P_X\), respectively,
since each \(S_a\) is invertible. By the dimension
formula for the center \cite[Theorem~7.16.6]{EGNO},
\[
 |\Gamma|\operatorname{FPdim}(\D)
 =\operatorname{FPdim}\mathcal Z^l(\B)
 =\operatorname{FPdim}(\B)^2
 =|\Gamma|^2d_{\rm f}^2 .
\]
In particular \(\operatorname{FPdim}(\D)=|\Gamma|d_{\rm f}^2\)
and \(\operatorname{FPdim}_\D(V_L)=d_{\rm f}\), the latter by
\cite[Lemma~5.15]{SY} applied in \(\D^{\rm rev}\).

On the quantum side the PBW calculation in
Section~\ref{sec:frobenius-borel} gives
\(\dim_\C U=|\widetilde\Gamma|d_{\rm f}^2\), with
\(d_{\rm f}=\prod_{\alpha\in\Phi^+}N_\alpha\).
The fiber formula \cite[Theorem~13.1 and its proof]{NQ} gives
\[
 \operatorname{FPdim}(\mathcal F_q^{\rm rev})
   =\frac{\dim_\C U}{|\Sigma|}
   =\frac{|\widetilde\Gamma|}{|\ker\pi|}d_{\rm f}^2
   =|\Gamma|d_{\rm f}^2 .
\]
Here \(|\Gamma|=[Q^*:\Z\Phi^\vee]\prod_i N_{\alpha_i}\), since
\(p\alpha_i=N_{\alpha_i}\alpha_i^\vee\). The fully faithful functor
\(\Theta_{\rm fib}\) is therefore a braided equivalence by
\cite[Proposition~6.3.3]{EGNO}.

\Needspace{7\baselineskip}
\proofheading{4}{maps-into-lattice}{Maps into a lattice module}
To find the socle of \(S_a|_{W(p)}\) we use the free
\(A_\Sigma\)-modules. For any \(U\)-module \(Z\) put
\(M=M_{\mathsf T Z}\), with underlying object \(\pi_*Z\).
We have, naturally in \(Z\),
\[
 \begin{aligned}
 \Hom_\D(\Theta_{\rm fib}F_{A_\Sigma}(Z),S_a|_{W(p)})
   &\cong\Hom_\B(F_{V_L}\Theta_{\rm fib}F_{A_\Sigma}(Z),\iota S_a)\\
   &\cong\Hom_{N\text{-}\mathrm{mod}(\PP)}(M,G(\iota S_a))\\
   &\cong\Hom_\PP(\pi_*(Z/I^-Z),S_a).
 \end{aligned}
\]

Adjunction (\locpage{lattice-adjunction}) gives the first isomorphism.
For the second, read the square on \locpage{descent.4} along its
upper side. By \eqref{eq:lattice-center} and the end of
Section~\hyperlink{quantum-induction}{\ref*{sec:frobenius-borel}},
\[
 G(F_{V_L}\Theta_{\rm fib}F_{A_\Sigma}(Z))
       \cong G(U_{\rm cen}\mathsf P(Z))\cong M .
\]
By Proposition~\ref{borelresult}, \(G(\iota S_a)\) has the counit action.
Since the unit splits the counit, a map \(\pi_*Z\to S_a\) is
\(N\)-linear precisely when it kills \((\ker\varepsilon_N)M=\pi_*(I^-Z)\).
Indeed, \(\mathsf T\) leaves the action unchanged, \(\varphi\)
identifies \(\pi_*I^-\) with \(\ker\varepsilon_N\), and \(J\)
restricts to the comparison on \(I^-\otimes Z\) by naturality.
Exactness of \(\pi_*\) now gives the last isomorphism.

\proofheading{4}{simple-labels}{Highest weights and simple modules}
For simple \(Z\), projection gives an isomorphism
\[
 \{w\in Z:I^+w=0\}\xrightarrow{\sim} Z/I^-Z .
\]
Distinct weights can coincide modulo \(L_\kappa\), so we use
nilpotence of \(I^\pm\) in place of an ordering of the fine weights.

We need the triangular decomposition in the other order.
By \eqref{eq:root-coproducts} the antipode takes
\(E_{\delta_i^\vee}\) and \(F_{\delta_i^\vee}\) to toral multiples
of themselves up to sign. Since these elements and the torus
generate \(U\), the antipode is onto, hence bijective. Apply it
to the PBW basis and move the toral factors to the middle. Thus
multiplication also identifies \(U^-\otimes\C^{\widetilde\Gamma}
\otimes U^+\) with \(U\).

For \(Z\) simple, the space killed by \(I^+\) is graded and
nonzero by homogeneity and nilpotence. Each nonzero homogeneous
vector \(z\) in it generates \(Z\), so \(Z=U^-z\).
Then \(Z/I^-Z=\C\overline z\), with \(\overline z\ne0\) since
\(Z=I^-Z\) would imply \(Z=0\). Thus no nonzero homogeneous
vector lies in the kernel of the displayed map. Since the kernel is
graded, this proves the claim.

Now induce the line of fine weight \(\widetilde x\) from
the positive Borel, with \(I^+\) acting trivially. By the triangular
decomposition the induced module \(V\) is nonzero, and the same
argument with its generator gives \(\dim(V/I^-V)=1\).
If a submodule \(Y\) maps onto this line, then \(V/Y=I^-(V/Y)\),
so \(Y=V\). Thus the sum of all proper submodules lies in \(I^-V\)
and is proper. Denote the unique simple quotient by \(Z_x\) and
the image of the generator by \(z_x\).
By adjunction every simple arises in this way, and its
quotient by \(I^-\) recovers the fine weight. Hence \(Z_x\cong Z_{x'}\) precisely when
\(\widetilde x=\widetilde{x'}\) \cite[Section~11.4]{NQ}.

For the simple \(\widetilde Z_x\) of highest weight \(x\in Q^*\)
over Lusztig's torally extended small quantum group \(\dot u_q\)
the same argument works in the \(Q^*\)-grading
\cite[Section~9.1]{NSt}. Indeed, for any nonzero weight vector \(z\)
killed by \(I^+\), \(Uz=U^-z\) is \(Q^*\)-graded, hence a
\(\dot u_q\)-submodule and therefore all of \(\widetilde Z_x\).
Thus the space killed by \(I^+\) is again the highest line. Every nonzero \(U\)-submodule meets this line by
nilpotence, so restriction preserves simplicity as in
\cite[Section~15.2]{NQ}. Reducing the weights gives
\[
 Z_x\cong\widetilde Z_x|_U,\qquad
 (Z_x)_y\cong\bigoplus_{\widetilde\lambda=y}(\widetilde Z_x)_\lambda .
\]
For \(k=\widetilde\lambda\in\ker\pi\), the module
\(\ell_k\otimes Z_x\) is simple by invertibility of \(\ell_k\)
and has highest fine weight \(k+\widetilde x\) by
\eqref{eq:root-coproducts}. Hence
\[
 F_{A_\Sigma}(Z_x)=\bigoplus_{k\in\ker\pi}\ell_k\otimes Z_x,
 \qquad \ell_k\otimes Z_x\cong Z_{x+\lambda}
 \quad\text{as \(U\)-modules}.
\]
The summands are pairwise nonisomorphic. A nonzero
\(A_\Sigma\)-submodule contains one of them and hence all, since
multiplication by \(\ell_d\) translates the index by \(d\) with
a nonzero coefficient. Thus \(F_{A_\Sigma}(Z_x)\) is simple in the fiber.

\Needspace{8\baselineskip}
Conversely, let \(L\) be simple in the fiber. Any simple
\(U\)-submodule \(Z_y\) of \(L\) gives by adjunction a nonzero map
\(F_{A_\Sigma}(Z_y)\to L\), necessarily an isomorphism.
The same adjunction gives
\[
 \dim\Hom_{\mathcal F_q}(F_{A_\Sigma}(Z_y),F_{A_\Sigma}(Z_x))
   =\sum_{k\in\ker\pi}\delta_{\widetilde y,\widetilde x+k}
   =\delta_{[y],[x]} .
\]
Write \(L_{[x]}\) for the simple represented by \(F_{A_\Sigma}(Z_x)\).
As \eqref{eq:quantum-fiber} identifies free induction with restriction,
\(\mathsf E_q(L_{[x]})\) has highest-weight class \([x]\)
\cite[Lemmas~15.1 and~15.5]{NQ}.

\Needspace{6\baselineskip}
\proofheading{4}{socle}{The socle of a lattice module}
Taking \(Z=Z_x\) in the adjunction formula on
\locpage{maps-into-lattice.4}, we obtain
\[
 \Hom_\D(\Theta_{\rm fib}L_{[x]},S_a|_{W(p)})
  \cong\Hom_\PP(\pi_*(\C\overline z_x),S_a)
  \cong\Hom_\PP(S_{[x]},S_a).
\]
The dimension is \(\delta_{[x],a}\). Since the
\(\Theta_{\rm fib}L_b\) exhaust the simples, the only simple
submodule is the image of the monomorphism
\(j_a:\Theta_{\rm fib}L_a\hookrightarrow S_a|_{W(p)}\),
unique up to scalar. Thus
\[
 \operatorname{soc}_{W(p)}(S_a|_{W(p)})=\operatorname{im}j_a
        \cong\Theta_{\rm fib}L_a .
\]

\proofheading{4}{twist}{The twist for the reversed braiding}
By the inclusion \(j_{[x]}\) and \eqref{forms}, the twist on
\(L_{[x]}\) must act by \(q^{(x,x)-2(\eta,x)}\). The quadratic term will
come from the Drinfeld element. For the linear term, the background
charge occurs in the top PBW weight. Indeed,
\[
 2\eta=2p\rho-2\rho^\vee
      =\sum_{\alpha\in\Phi^+}(N_\alpha-1)\alpha^\vee\in\Z\Phi^\vee
\]
is the weight of the top positive PBW monomial, the weight \(\nu_0\)
in the proof of \cite[Theorem~6.1]{LenOhr}. For every active simple
\(\gamma=\delta_i^\vee\) we have
\[
 (2\eta,\gamma)=2(p-d_{\delta_i})=2p-(\gamma,\gamma).
\]

Let \(S\) be the antipode of \(U\) for the original coproduct
\(\Delta\). By \eqref{eq:root-coproducts},
\(S(E_\gamma)=-K_{-\gamma}E_\gamma\) and
\(S(F_\gamma)=-F_\gamma K_\gamma\). Hence
\[
 \begin{aligned}
 S^2(E_\gamma)&=q^{-(\gamma,\gamma)}E_\gamma
                  =K_{2\eta}E_\gamma K_{-2\eta},\\
 S^2(F_\gamma)&=q^{(\gamma,\gamma)}F_\gamma
                  =K_{2\eta}F_\gamma K_{-2\eta}.
 \end{aligned}
\]
Since \(S(1_y)=1_{-y}\), the same conjugation implements \(S^2\)
on the torus and therefore on \(U\). The Drinfeld element
\(u_{\rm Dr}\) also implements \(S^2\)
\cite[Proposition~8.9.5(ii)--(iv)]{EGNO}. Thus
\begin{equation}\label{eq:fiber-twist}
 v=K_{-2\eta}u_{\rm Dr}
   =K_{-2\eta}\sum S(\mathcal R^{(2)})\mathcal R^{(1)}
\end{equation}
is central and invertible. As \(K_{-2\eta}\) is grouplike, part~(v)
of the same proposition gives
\[
 \Delta(v)=(v\otimes v)(\mathcal R_{21}\mathcal R)^{-1},
 \qquad\varepsilon(v)=1 .
\]
The inverse monodromy here is the monodromy of \(c^{\rm rev}\).
Consequently the action \(v_X\) defines a balancing on
\(\mathcal C^{\rm rev}\).

On the highest vector \(z_x\) only the toral part \(\Omega\)
contributes to \(u_{\rm Dr}\), since \(I^+z_x=0\) and the first
factor of each nonconstant term in \eqref{finermat} lies in \(I^+\).
In the toral sum \(S(1_y)1_{y'}z_x\) vanishes unless
\(y'=\widetilde x=-y\). Thus
\[
 u_{\rm Dr}z_x=\sigma_q(\widetilde x,-\widetilde x)^{-1}z_x
             =q^{(x,x)}z_x,\qquad
 v_{Z_x}=q^{(x,x)-2(\eta,x)}\id_{Z_x}=\theta_{[x]}\id_{Z_x},
\]
where we used centrality and \eqref{forms}. In particular the factor
\(K_{-2p\rho}\) in \(K_{-2\eta}=K_{-2p\rho}K_{2\rho^\vee}\)
contributes the sign in
\[
 \theta_{[x]}=(-1)^{(2\rho,x)}q^{(x,x)+2(\rho^\vee,x)} .
\]
The sign is well defined since \(2\rho\in Q\) and
\((\rho,p\alpha_i)=N_{\alpha_i}\). It matters already in type
\(A_1\). At the fundamental weight \(x=\alpha/2\) we have
\((2\rho,x)=1\), so the required scalar is \(-q^{3/2}\).

As \(\theta_0=1\), \(v\) acts trivially on each \(\ell_k\),
\(k\in\ker\pi\), and hence on \(A_\Sigma\). By transparency all
\(A_\Sigma\)-modules are local. The balancing identity used in
Proposition~\ref{gen}, now in \(\mathcal C^{\rm rev}\), makes
\(v_M\) an \(A_\Sigma\)-module map. By Section~\ref{sec:tensor-local}
these maps give a balancing \(\vartheta^q\) on
\(\mathcal F_q^{\rm rev}\). On free modules
\[
 \vartheta^q_{F_{A_\Sigma}(X)}
 =v_{A_\Sigma\otimes X}=\id_{A_\Sigma}\otimes v_X=F_{A_\Sigma}(v_X).
\]
Thus \(\vartheta^q_{L_a}=\theta_a\id_{L_a}\).

\Needspace{10\baselineskip}
\proofheading{4}{twists-all}{Comparison on all objects}
On the vertex algebra side, Theorem~2.12 of \cite{ALSW} gives
the dualizing object \(W(p)'\cong\one_\D\), where we use
Theorem~\ref{sparsevacuumquotient}. By rigidity,
\[
 \Hom_\D(Y,M')\cong\Hom_\D(Y\otimes M,W(p)')
                   \cong\Hom_\D(Y,M^*)
\]
naturally in \(Y,M\). Thus the contragredient is naturally the
left dual. Since \(L_{M'}(0)\) is the transpose of \(L_M(0)\)
on each generalized weight space, the balancing
\(\vartheta^{\rm VOA}\) given by conformal rotation commutes with
duality and is ribbon.

Write \(T=\Theta_{\rm fib}\). On simples we have
\[
 j_a\vartheta^{\rm VOA}_{T L_a}=\theta_a j_a
                              =j_a T(\vartheta^q_{L_a}).
\]
Agreement on simples alone does not detect a unipotent part.
For instance, restrict \eqref{extseq} to \(W(p)\). Rotation is
trivial on both ends, hence on every simple constituent of \(E_i\),
yet on \(E_i\) itself it is \(\id+2\pi i\,j_iQ_i\pi_i\ne\id\).

The ratio
\[
 g_X=\vartheta^{\rm VOA}_{TX}\,T(\vartheta^q_X)^{-1}
\]
is a \emph{monoidal} natural automorphism of \(T\). Indeed, \(T\)
is braided, so the monodromies in the two balancing identities
cancel under the tensor comparison.

Let \(P_q\) be a projective generator of \(\mathcal F_q\) and put
\(D_X=g_X-\id_{TX}\). For a composition series
\(0=X_0\subset\cdots\subset X_m=P_q\), exactness and naturality
give \(D_{P_q}(TX_i)\subseteq TX_{i-1}\), since \(g\) acts
trivially on each simple quotient. Thus \(D_{P_q}^m=0\).
Let \(d\) be the largest integer with \(D_{P_q}^d\ne0\).
For any \(X\) take an epimorphism \(p_X:P_q^{\oplus\ell}\to X\).
Then \(D_X^{d+1}T(p_X)=T(p_X)(D_{P_q}^{d+1})^{\oplus\ell}=0\),
so \(D_X^{d+1}=0\). Hence
\[
 g_X^n=\sum_{j=0}^d\binom nj D_X^j\qquad(n\ge0)
\]
has degree at most \(d\), with equality for \(P_q\).

Apply this bound to \(P_q\otimes P_q\). Under the tensor comparison
\[
 g_{P_q\otimes P_q}^n=g_{P_q}^n\otimes g_{P_q}^n .
\]
The coefficient of \(n^{2d}\) on the right is \(f\otimes f\) for
\(f=D_{P_q}^d/d!\). It is nonzero. Indeed, by exactness its image
is \(Y\otimes Y\) for \(Y=\operatorname{im}f\ne0\). Tensoring
the coevaluation \(\one\hookrightarrow Y\otimes Y^*\) on the left
by \(Y\) gives \(Y\hookrightarrow Y\otimes Y\otimes Y^*\).
Thus \(2d\le d\), so \(d=0\) and \(g_X=\id_{TX}\) for every \(X\).

Alternatively, Shimizu's finiteness theorem
\cite[arXiv version, Corollary~1.2]{ShNat} gives \(g\) finite
order since \(T\) is exact with finite source. A unipotent map
of finite order is the identity.

It follows that \(T\) preserves the balancing. Hence \(\vartheta^q\)
is ribbon since the braided equivalence \(T\) identifies the duality
maps and reflects equality of morphisms.

Transport \(\vartheta^q\) along \(\mathsf E_q^{\rm rev}\).
On \(\mathsf E_q(F_{A_\Sigma}(X))\) this twist acts by
\(\mathsf E_q(F_{A_\Sigma}(v_X))\) with \(v\) as in
\eqref{eq:fiber-twist}. Its inverse is our twist for the original
braiding. The required ribbon equivalence is
\[
 \Theta=\Theta_{\rm fib}\circ(\mathsf E_q^{\rm rev})^{-1},\qquad
 \Theta(\mathsf E_q(L_a))\cong\operatorname{soc}_{W(p)}(S_a|_{W(p)}).
 \qedhere
\]
\end{proof}

\Needspace{5\baselineskip}
\subsection*{AI methodology}
The author used ChatGPT (OpenAI) for mathematical exploration,
literature searches, drafting and proof checking. OpenAI Codex
(GPT-6) assisted in developing and comparing proofs, checking
calculations and references, revising the exposition and typesetting
the manuscript in \LaTeX. The author takes full responsibility for
the mathematical arguments, references and final text.

\end{document}